\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb,amsmath,amsthm}
\usepackage[margin=1.15in]{geometry}
\usepackage{booktabs}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning}
\usepackage[colorlinks,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{question}[theorem]{Question}
\numberwithin{equation}{section}
\newcommand{\C}{\mathbb C}
\newcommand{\PP}{\mathbb P}
\newcommand{\Th}{\Theta}
\newcommand{\cE}{\mathcal E}
\newcommand{\cO}{\mathcal O}
\newcommand{\cI}{\mathcal I}
\newcommand{\cN}{\mathcal N}
\newcommand{\G}{\Gamma_{00}}
\newcommand{\eps}{\epsilon}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\tr}{tr}

\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\Sing}{Sing}
\DeclareMathOperator{\Bs}{Bs}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\Sp}{Sp}
\DeclareMathOperator{\Sym}{Sym}
\newcommand{\UA}{\textup{(S)}}

\begin{document}
\title[Signed Gauss differentials and the Schottky problem]{Signed Gauss differentials and the Schottky problem: canonical curves, secant planes and cubic threefolds}
\author{Ryo Nishimura}
\date{28 December 2026}

\begin{abstract}
We characterize Jacobians among indecomposable principally polarized
abelian varieties of dimension $g\ge4$ by the Gauss map of the theta
divisor. Over the hyperplanes through a tangent direction, choose signs
on the inverse branches of the Gauss map; the direction is admitted if
the signed sum of the branches has nonzero transverse differential and
a linear system on their differentials is solvable. The admitted
directions are infinite exactly for Jacobians, and their closure is the
canonical curve; for nonhyperelliptic Jacobians a splitting of the
conormal variety of the theta divisor suffices. Nine known
characterizations, from curve summands and trisecants to the Tannaka
group and the $\Gamma_{00}$ conjecture, pass through this criterion.
Signed sums which are projections with respect to one branch give the
secant planes of the canonical curve, and in dimension five, in least
rank two, exactly the intermediate Jacobians of smooth cubic
threefolds, whose Fano surface is reconstructed from a surface summand
of the theta divisor.
\end{abstract}
\maketitle

\section*{Statement on the use of AI}

This manuscript was generated by artificial intelligence: the
mathematical ideas, the statements, the proofs and the text were
produced by large language models (ChatGPT, OpenAI; Claude, Anthropic)
under the direction of the author. It continues the manuscript
\cite{N}. The work began with the signed trace relation of
\cite[Proposition~22.1]{N}, which the author asked to be developed into
a common principle for several characterizations of Jacobians.

The arguments have undergone repeated AI-assisted checks. Results quoted
from the literature, in particular from recent preprints, are used as
stated there. Nothing has been verified independently by a
mathematician. The author claims no credit for the results and makes
no priority claim; the manuscript is made available so that it can be
examined. To help readers assess the proofs, a one-page guide follows
the table of contents.

\clearpage
\setcounter{tocdepth}{1}
\tableofcontents
\newpage

\section*{A guide to the proofs}

The paper has four parts. Figure~\ref{fig:map} on page~\pageref{fig:map}
shows how the first three fit together: Part~\ref{part:principle} is
the passage between $\cE$ and Jacobians, and Parts~\ref{part:summand}
and~\ref{part:base} are its upper and lower parts.
Part~\ref{part:planes} adds a second test.

\emph{Part~\ref{part:principle}: from $\cE$ to the curve}
(Sections~\ref{sec:curve}--\ref{sec:transfer}). An infinite $\cE$ gives
a curve $Y\subset\PP(W)$ and a morphism $S$ to $A$ with tangent
directions on $Y$ (Section~\ref{sec:curve}). The differentials of the
main sheets span an irreducible representation of the monodromy group;
those of $S$ at a hyperplane section of $Y$, grouped by points, give
blocks whose sums all vanish or are all nonzero (Section~\ref{sec:rep}).
If they vanish, the second condition of \ref{eq:UA} and one determinant
give $\deg Y=N$, the case of a double cover (Section~\ref{sec:det}). In
both cases a sheet is a sum of $N$ points of one curve, and $\Th$ is a
symmetric product, birationally (Section~\ref{sec:integration}).
Sections~\ref{sec:jacobians} and~\ref{sec:transfer} compute $\cE$ on a
Jacobian and prove the signed trace criterion.

\emph{Part~\ref{part:summand}: a summand of rank one}
(Sections~\ref{sec:summand}--\ref{sec:johnson}). For a curve $C$ with
$\Th=C+Y$, a monodromy invariant inner product on differentials shows
that a sheet has exactly $N$ presentations as a
point of $C$ plus a point of $Y$; the signed trace follows
(Section~\ref{sec:summand}). A curve of
minimal class, a family of trisecants and a single trisecant, through
a construction of Debarre or a formal wave function, give such a curve
(Section~\ref{sec:minimal}). For the Tannaka group a label of rank one
is found by exterior power identities (Section~\ref{sec:tannaka}); for
the Johnson graph and the quartic zero it is taken from \cite{N}
(Section~\ref{sec:johnson}).

\emph{Part~\ref{part:base}: base points}
(Sections~\ref{sec:basecurve}--\ref{sec:proofs}). For a base locus of
positive dimension of $\G$ the construction of Grushevsky and Shatsila
\cite{GS} gives a curve summand, and Part~\ref{part:summand} applies
(Section~\ref{sec:basecurve}). A singular locus of
dimension $g-3$, and a singular point as in Theorem~\ref{thm:further}(9), produce base
points (Sections~\ref{sec:maximal}--\ref{sec:four});
Section~\ref{sec:fourJ} finishes the case of the Johnson graph in
dimension four.

\emph{Part~\ref{part:planes}: signed projections}
(Sections~\ref{sec:projections}--\ref{sec:coherent}). A signed
projection writes $\Th=S+T$; in rank one Theorem~\ref{thm:summand}
applies (Section~\ref{sec:projections}). On a Jacobian their images are
the secant planes of the canonical curve (Section~\ref{sec:arithmetic}).
If $g=5$ and $\Th$ is a sum of two surfaces without a curve summand, the tangent planes
of one summand sweep out a smooth cubic threefold $V$, and $A=J(V)$
(Section~\ref{sec:surfaces}). Section~\ref{sec:cubic} treats cubic
threefolds; Section~\ref{sec:coherent} relates the two tests and proves
Theorem~\ref{thm:split-intro}.

\emph{Dependences.} Part~\ref{part:principle} enters later only through
Theorem~\ref{thm:main} and Proposition~\ref{prop:transfer-intro}; each
later section needs only those named in the table of
Section~\ref{subsec:nine}.
Sections~\ref{sec:projections}--\ref{sec:cubic} use from the other parts
Section~\ref{subsec:monodromy}, Section~\ref{sec:jacobians} and
Theorem~\ref{thm:summand}; Section~\ref{sec:coherent} uses also
Theorem~\ref{thm:main} and Sections~\ref{sec:curve}, \ref{sec:rep}
and~\ref{sec:integration}.

\emph{Short routes.} The curve summand theorem
(Theorem~\ref{thm:summand}) needs only Section~\ref{sec:summand}, the
last paragraph of Section~\ref{sec:integration} and
Lemma~\ref{lem:descent}, and for its statement on $\cE$
Section~\ref{sec:transfer}. The principle (Theorem~\ref{thm:main})
is Sections~\ref{sec:curve}--\ref{sec:jacobians}; its central computation is
Proposition~\ref{prop:mN}.

\emph{What is new.} New are the principle and the reconstruction of
the canonical curve from $\cE$ (Theorem~\ref{thm:main}), the splitting
criterion for nonhyperelliptic Jacobians (Theorem~\ref{thm:split-intro}),
and the signed projections, with the secant planes on Jacobians and the
reconstruction of the cubic threefold from a surface summand
(Theorems~\ref{thm:projections}, \ref{thm:surfaces-intro}). The nine
hypotheses of Section~\ref{subsec:nine} were known to give Jacobians;
new there are the signs constructed before the abelian variety is
identified, and: a proof of the theorem of Schreieder by differentials
(Theorem~\ref{thm:summand}); Krichever's argument for a single trisecant
without the spectral curve (Theorem~\ref{thm:single}), and Debarre's
theorem with Welters' criterion replaced by Theorem~\ref{thm:summand}
(Theorem~\ref{thm:debarre}); and hypothesis (8) without the
classification of Chen \cite{Ch} (Theorem~\ref{thm:maximal}).
\newpage

\section{Introduction}

Let $(A,\Th)$ be an indecomposable complex principally polarized
abelian variety of dimension $g=N+1\ge4$, with $\Th$ symmetric. Put
$W=T_0A$. The Gauss map
\[
\gamma\colon\Th_{\mathrm{sm}}\longrightarrow\PP(W^*),\qquad
\zeta\longmapsto[d\theta_\zeta],
\]
records the tangent hyperplanes of the theta divisor, where $\theta$ is
a local defining function. On a Jacobian these hyperplanes cut
canonical divisors on a curve, and the points of a fibre of $\gamma$
are the ways of choosing half of such a divisor.

The theme of this paper is that the geometry behind $(A,\Th)$ can be
read off from signed sums
\[
L_\eps=\sum_\zeta\eps_\zeta\,d\zeta
\]
of the differentials of the inverse branches $\zeta$ of $\gamma$ over a
hyperplane, by asking that $L_\eps$ have low rank and be compatible
with the branches:
\begin{center}
\begin{tabular}{lll}
\toprule
signed sum & tested on & recovers\\
\midrule
rank one, moving & all branches & the canonical curve, Theorem~\ref{thm:main}\\
rank $r$, Jacobian & one branch & its secant $(r-1)$-planes, Theorem~\ref{thm:projections}\\
rank two, $g=5$ & one branch & a cubic threefold, Theorem~\ref{thm:surfaces-intro}\\
\bottomrule
\end{tabular}
\end{center}
In each case the object is constructed before the abelian variety is
identified. For nonhyperelliptic Jacobians a splitting of the conormal
variety of $\Th$ already suffices (Theorem~\ref{thm:split-intro}). As
an application, nine known characterizations of Jacobians are shown to
pass through the first test (Section~\ref{subsec:nine}).

\subsection{The principle}
The first test consists of three steps, of which only the first
depends on the hypothesis at hand.
\begin{enumerate}
\item[(I)] \emph{Signs.} A hypothesis of Schottky type provides, for
the hyperplanes through a moving direction $[u]\in\PP(W)$, a choice of
signs on the inverse branches of $\gamma$, that is, a way of saying
which branches ``contain'' a point which is not yet there.
\item[(II)] \emph{A curve.} The signed sum of the branches does not
depend on the hyperplane through $[u]$, because a projective space has
no nonconstant map to an abelian variety. It is therefore a function of
$[u]$ alone, and if it moves, it traces a curve in $A$ whose tangent
direction is $[u]$.
\item[(III)] \emph{Reconstruction.} The monodromy of the hyperplane
sections of this curve, together with one determinant identity,
identifies the branches of $\gamma$ with the subsets, or the choices of
sheets of a double cover, of these sections. The theta divisor is then
a sum of $N$ copies of a curve, and $A$ is its Jacobian.
\end{enumerate}
Steps (II) and (III) are Theorem~\ref{thm:main} below. Step (I) is
carried out for all nine hypotheses of
Theorems~\ref{thm:summand-intro}--\ref{thm:further}; for (7)--(9) it
goes through base points of $\G$ and a curve summand constructed by Grushevsky
and Shatsila \cite{GS}, and then through hypothesis (1). The signed trace relation of
\cite[Proposition~22.1 and (22.1)]{N} is the origin of this point of
view: there the signs were found for one hypothesis and used once. Here
the two conditions on the signs are separated, and they are shown to
suffice; the second is needed only for hyperelliptic curves
(Theorem~\ref{thm:split-intro}). The arguments producing the signs
differ from case to case, and in some cases, such as (1), they identify
the Jacobian on their own (Remark~\ref{rem:summand}); the reconstruction
does not depend on their origin.

\subsection{The direction criterion}
The map $\gamma$ is dominant and generically finite, since $\Th$ is
an irreducible ample divisor; see \cite{CGS}. Let $U\subset\PP(W^*)$ be the largest open subset
over which $\gamma$ is finite \'etale of its generic degree $d$. At
$[\xi]\in U$ put $H=\ker\xi$. An inverse branch $\zeta$ of $\gamma$
near $[\xi]$ is called a main sheet. Its differential, for a local lift
of $\xi$, is a map
\[
D_\zeta=d\zeta\colon H^*\longrightarrow H ,
\]
where the tangent space of $\PP(W^*)$ at $[\xi]$ is identified with
$H^*$ by evaluating a tangent map $\C\xi\to W^*/\C\xi$ on $\xi$. The
maps $D_\zeta$ are symmetric and invertible; symmetry follows by
differentiating the gradient (Lemma~\ref{lem:descent}(3)). Ranks and
solvability below do not depend on the lift.

\begin{definition}\label{def:E}
For $[u]\in\PP(W)$ put $U_u=U\cap\PP(u^\perp)$, the hyperplanes of $U$
which contain $u$. The set $\cE\subset\PP(W)$ consists of the $[u]$
such that $U_u$ is nonempty and there are signs $\eps_\zeta=\pm1$ on
the fibre of $\gamma$, invariant under continuation in $U_u$, with the
following two properties at a general $[\xi]\in U_u$:
\begin{equation}\tag*{\UA}\label{eq:UA}
L_\eps=\sum_\zeta\eps_\zeta D_\zeta\ne0,
\qquad
\langle D_\zeta^{-1}u,h\rangle=\eps_\zeta\ \text{ for all }\zeta,
\ \text{ for some }h\in H .
\end{equation}
\end{definition}

The same $h$ is to work for all sheets of the fibre; it may vary with
$\xi$. For fixed signs the second condition is a linear system in $h$
with $d$ equations and $N$ unknowns. The first condition concerns the
differential of the signed sum in all directions of $\PP(W^*)$,
including the direction normal to $U_u$; along $U_u$ itself the signed
sum is constant.

On a Jacobian, for $[u]$ a point $p$ of the canonical curve, the sign
of a sheet says whether the corresponding half of the canonical divisor
contains $p$, the signed sum is a multiple of the Abel image of $p$,
and $h$ is a multiple of $u$ (Section~\ref{sec:jacobians}).

\begin{theorem}[The principle]\label{thm:main}
The set $\cE$ is constructible. It is infinite if and only if
$(A,\Th)$ is a Jacobian. On a Jacobian its closure is the canonical
image of the curve, the rational normal curve in the hyperelliptic
case. Every integral curve whose general point lies in $\cE$ is this
canonical image.
\end{theorem}

In most applications the signs come from a summand of rank one. We
record this as a separate statement, proved in
Section~\ref{sec:transfer}.

\begin{proposition}[Signed trace criterion]\label{prop:transfer-intro}
Suppose that on a finite cover of $\PP(W^*)$ which splits the main
sheets there is a conormal morphism $y$ to $A$ (one whose differential
takes values in $H$, \cite[Definition~2.2]{N}) whose differential has
rank one, and that for some positive integer $l$ the map $M=dy/l$
satisfies
\[
\tr(D_\zeta^{-1}M)=\pm1\qquad\text{for every main sheet }\zeta .
\]
Then $\cE$ is infinite, and $(A,\Th)$ is a Jacobian.
\end{proposition}

Let $\cN\subset A\times\PP(W^*)$ be the conormal variety of $\Th$, the
closure of the graph of $\gamma$, with the involution
$\iota(\zeta,[\xi])=(-\zeta,[\xi])$. Over the hyperplanes through a general
$[u]$ it is irreducible, by Bertini's theorem; the linear system in
\ref{eq:UA} can be replaced by a splitting of $\cN$, except for
hyperelliptic curves (Theorem~\ref{thm:untwisted}).

\begin{theorem}[Splitting]\label{thm:split-intro}
Let $Y\subset\PP(W)$ be an integral curve. Suppose that over the general
hyperplanes through the points of $Y$ the variety $\cN$ is the union
of two halves exchanged by $\iota$, each a union of components and
the two not interchanged along $Y$, and that the difference of the
sums of the two halves is not constant. Then $(A,\Th)$ is the Jacobian
of a nonhyperelliptic curve, and $Y$ is its canonical image.
\end{theorem}

\subsection{Nine hypotheses}\label{subsec:nine}
We group the hypotheses by the kind of data in which the curve is
hidden. For $x\in A$ let $\mathsf K(x)=(\Th+x)+(\Th-x)\in|2\Th|$; the
image of $\mathsf K$ is the Kummer variety. Write
$\G=H^0(A,\cI_0^4\otimes\cO_A(2\Th))$, and let $B_4\subset\PP(W)$ be
the set of common zeros of the terms of degree four at the origin of
its sections. Base loci are considered as sets. For a general fibre $\Xi$
of $\gamma$ join distinct $x,y\in\Xi$ if
\[
\#\{(a,b)\in\Xi^2:\ a-b=x-y\}=\binom{2N-2}{N-1}.
\]
This is the difference graph of \cite[Definition~1.5]{N}. In the
Johnson graph $J(2N,N)$ the vertices are the $N$-subsets of a set of
$2N$ elements, and an edge exchanges one element.

\begin{theorem}[Curves in $A$]\label{thm:summand-intro}
Each of the following conditions implies that $\cE$ is infinite, hence
that $(A,\Th)$ is a Jacobian.
\begin{enumerate}
\item $\Th=C+Y$ for an integral curve $C$ and an integral subvariety
$Y$ of dimension $g-2$.
\item There is an integral curve $C\subset A$ with cohomology class
$\theta^{g-1}/(g-1)!$, where $\theta$ is the class of $\Th$.
\item The Kummer variety has a trisecant line: there are $x,y,w\in A$
such that $\mathsf K(x)$, $\mathsf K(y)$, $\mathsf K(w)$ are three
distinct points on a line in $|2\Th|$.
\end{enumerate}
Conditions {\rm(2)} and {\rm(3)} imply {\rm(1)}. Under {\rm(1)} the
points of $C$ whose tangent direction lies in a general hyperplane
satisfy the hypothesis of Proposition~\ref{prop:transfer-intro};
moreover $C$ is smooth, $(A,\Th)$ is its Jacobian, and $Y$ is a
translate of $W_{g-2}(C)$.
\end{theorem}

For a one-dimensional family of trisecants, of tangent lines or of
flexes of the Kummer variety, the reduction to (1) is elementary
(Theorem~\ref{thm:trisecant}). For a single trisecant whose differences generate $A$ the same holds
by a construction of Debarre (Theorem~\ref{thm:debarre}); in general we
use in addition the formal wave function of Krichever
(Theorem~\ref{thm:single}).

\begin{theorem}[The Gauss map and second order theta functions]\label{thm:four}
Each of the following conditions implies that $\cE$ is infinite, hence
that $(A,\Th)$ is a Jacobian.
\begin{enumerate}
\item[(4)] For a symmetric translate of $\Th$, the Tannaka group of its
intersection complex is connected and semisimple, and its universal
cover with the pulled back representation is one of
\[
\Bigl(\SL_{2N},\ {\textstyle\bigwedge^{N}}\C^{2N}\Bigr),\qquad
\Bigl(\Sp_{2N},\ {\textstyle\bigwedge^{N}_{0}}\C^{2N}\Bigr),
\]
where the subscript denotes the primitive part.
\item[(5)] The difference graph of a general fibre of $\gamma$ is
$J(2N,N)$.
\item[(6)] $B_4\ne\varnothing$.
\item[(7)] $\dim\Bs(\G)\ge1$.
\end{enumerate}
Under {\rm(5)} the curve is nonhyperelliptic.
\end{theorem}

\begin{theorem}[Singularities of $\Th$]\label{thm:further}
Each of the following conditions implies $\dim\Bs(\G)\ge2$, hence that
$\cE$ is infinite and that $(A,\Th)$ is a Jacobian.
\begin{enumerate}
\item[(8)] $\dim\Sing\Th=g-3$. In this case $(A,\Th)$ is the Jacobian
of a hyperelliptic curve.
\item[(9)] $g=4$, and $\Th$ has a singular point $s$ with $2s\ne0$, or
a singular point $s$ with $2s=0$ at which the Hessian of the theta
function is degenerate.
\end{enumerate}
\end{theorem}

Figure~\ref{fig:map} shows how the nine hypotheses reach the set
$\cE$. In (1)--(6) a summand of rank one of the differentials of the
sheets is found, and the signs say whether a sheet contains it;
Proposition~\ref{prop:transfer-intro} then applies. Hypotheses (8) and
(9) produce base points of $\G$, and a curve of base points gives a
curve summand by the first part of the proof of Grushevsky and Shatsila
\cite{GS}; so (7)--(9) reach $\cE$ through (1).

\begin{figure}[!ht]
\centering
\small
\begin{tikzpicture}[
  hyp/.style={draw,rounded corners=2pt,align=left,inner sep=4pt,
              text width=4.55cm,minimum height=1.02cm},
  mid/.style={draw,thick,align=center,inner sep=5pt,text width=3.1cm,
              minimum height=1.15cm},
  ar/.style={-{Stealth[length=5pt]},shorten >=1pt,shorten <=1pt},
  lab/.style={font=\scriptsize,fill=white,inner sep=1.2pt}]
\node[hyp] (h4) at (0,0)
  {(4) Tannaka group of $\Th$\\ {\scriptsize\itshape a group and a representation}};
\node[hyp,above=2.2mm of h4] (h1)
  {(1) $\Th=C+Y$, $C$ a curve\\ {\scriptsize\itshape a curve in $A$}};
\node[hyp,above=5mm of h1] (h23)
  {(2) a curve of minimal class\\ (3) a trisecant\\ {\scriptsize\itshape also: rank one signed projections}};
\draw[ar] (h23.south) -- node[lab,right,fill=none] {\S\S\ref{sec:minimal}, \ref{sec:projections}} (h1.north);
\node[hyp,below=2.2mm of h4] (h5)
  {(5) difference graph $J(2N,N)$\\ {\scriptsize\itshape combinatorics of a fibre of $\gamma$}};
\node[hyp,below=2.2mm of h5] (h6)
  {(6) $B_4\ne\varnothing$\\ {\scriptsize\itshape terms of degree four at the origin}};
\node[hyp,below=7mm of h6] (h8)
  {(8) $\dim\Sing\Th=g-3$\\ {\scriptsize\itshape singularities of $\Th$}};
\node[hyp,below=2.2mm of h8] (h9)
  {(9) $g=4$, a singular point\\ {\scriptsize\itshape singularities of $\Th$}};
\node[mid] (tr) at (6.0,-1.24)
  {signed trace\\ $\tr(D_\zeta^{-1}M)=\pm1$\\ {\scriptsize Proposition~\ref{prop:transfer-intro}}};
\node[mid] (h7) at (6.0,-5.35)
  {(7) $\dim\Bs(\G)\ge1$\\ {\scriptsize\itshape sections of $\cO_A(2\Th)$}};
\node[mid,text width=2.3cm] (E) at (10.3,-2.9)
  {$\cE$ infinite\\ {\scriptsize condition \ref{eq:UA}}};
\node[mid,text width=2.3cm] (J) at (10.3,-5.35)
  {$(A,\Th)$ is\\ a Jacobian};
\draw[ar] (h1.east) -- node[lab,pos=.45] {\S\ref{sec:summand}} (tr.west);
\draw[ar] (h4.east) -- node[lab,pos=.45] {\S\ref{sec:tannaka}} (tr.west);
\draw[ar] (h5.east) -- node[lab,pos=.45] {\S\ref{sec:johnson}} (tr.west);
\draw[ar] (h6.east) -- node[lab,pos=.45] {\S\ref{sec:johnson}} (tr.west);
\draw[ar] (h8.east) -- node[lab,pos=.45] {\S\ref{sec:maximal}} (h7.west);
\draw[ar] (h9.east) -- node[lab,pos=.45] {\S\ref{sec:four}} (h7.west);
\draw[ar] (tr.east) -| node[lab,pos=.25] {\S\ref{sec:transfer}} (E.north);
\draw[ar] (h7.north) -- node[lab,right] {\cite{GS}, \S\ref{sec:summand}} (tr.south);
\draw[ar,dashed] (J.north) -- node[lab] {\S\ref{sec:jacobians}} (E.south);
\draw[ar] (E.south east) to[bend left=35] node[lab,right] {\S\S\ref{sec:curve}--\ref{sec:integration}} (J.north east);
\draw[ar,dashed] (h6.south) -- node[lab] {singular cases} (h8.north);
\end{tikzpicture}
\caption{The nine hypotheses. In the upper part a summand of rank one
and the signed trace lead to $\cE$, and Theorem~\ref{thm:main} then
identifies the Jacobian; this last arrow does not depend on the
hypothesis. In the lower part base points of $\G$ give a curve summand
by the construction of Grushevsky and Shatsila \cite{GS}, which enters
as (1). The dashed arrow from the Jacobian is the converse
(Section~\ref{sec:jacobians}). The other
dashed arrow: for (6), a theta divisor with maximal singular locus, or
a fourfold with a singular point as in (9), is treated by (8) or (9).
For $g=4$, hypothesis (5) also uses Sections~\ref{sec:four}
and~\ref{sec:fourJ}. A signed projection of rank one
(Theorem~\ref{thm:projections}) also enters through (1).}
\label{fig:map}
\end{figure}

The following table says where the signs come from in each case.

\medskip
\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
hypothesis & source of the signs & section\\
\midrule
(1) curve summand & the points of the given curve on a hyperplane & \ref{sec:summand}\\
(2) minimal class & reduction to (1) by the Pontryagin product & \ref{sec:minimal}\\
(3) trisecant & a family of trisecants, then reduction to (1) & \ref{sec:minimal}\\
(4) Tannaka group & weights of the representation; a label of rank one & \ref{sec:tannaka}\\
(5) Johnson graph & additive labels; a label of rank one ($g=4$: base points) & \ref{sec:johnson}, \ref{sec:four}, \ref{sec:fourJ}\\
(6) quartic zero & restricted rank at most one, then a curve in $A$ & \ref{sec:johnson}, \ref{sec:maximal}, \ref{sec:four}\\
(7) base curve of $\G$ & a curve summand by \cite[Section~3]{GS}, then (1) & \ref{sec:basecurve}\\
(8) $\dim\Sing\Th=g-3$ & reduction to (7) by the first Hodge ideal & \ref{sec:maximal}\\
(9) $g=4$, singular point & reduction to (7) by two explicit bases of $\G$ & \ref{sec:four}\\
\bottomrule
\end{tabular}
\end{center}
\medskip

\subsection{Signed projections and surface summands}\label{subsec:projintro}
Part~\ref{part:planes} tests a signed sum against a single sheet
instead of all sheets. Call $(\eps,x,m)$, with signs $\eps$ on the main
sheets, a main sheet $x$ and a positive integer $m$, a \emph{signed
projection of rank $r$} if
\[
\rank L_\eps=r\qquad\text{and}\qquad\rank(mD_x-L_\eps)=N-r ,
\]
that is, if $L_\eps(mD_x)^{-1}$ is an idempotent of rank $r$. Let
$\rho$ be the least $r\le N/2$ for which one exists. Such a projection
writes $\Th$ as a sum $S+T$ of subvarieties of dimensions $r$ and $N-r$
(Lemma~\ref{lem:split}). The direction criterion and the signed
projections are the two extremes of one condition, coherence of a
signed sum with a sheet. The second condition of \ref{eq:UA} is a
condition on the second fundamental form of $\Th$; it holds when the
normal curvatures in the direction $u$ at the points of a Gauss fibre
agree up to sign (Section~\ref{sec:coherent}).

\begin{theorem}[Signed projections]\label{thm:projections}
\begin{enumerate}
\item[(a)] Let $g\ge4$. Then $\rho=1$ if and only if $(A,\Th)$ is a
Jacobian. On the Jacobian of a curve $C$, for $1\le r\le N/2$, the
closure of the set of planes $\im L_\eps$ of signed projections of
rank $r$ is the closure of the family of $(r-1)$-planes spanned by $r$
general points of the canonical image; each such plane occurs, and the
summand of rank $r$ is a translate of $\pm W_r(C)$.
\item[(b)] Let $g=5$. Then $\rho=2$ if and only if $(A,\Th)$ is the
intermediate Jacobian of a smooth cubic threefold $V$, and the planes
$\im L_\eps$ of signed projections of rank two are then dense in the
Fano surface of lines of $V$. The same holds for signed projections of
rank two with a multiplier $m\equiv2\pmod4$, without the condition on
$\rho$; already the planes of signed projections with $m=6$ are dense
in the Fano surface.
\end{enumerate}
\end{theorem}

Part (a) is Theorems~\ref{thm:rankone} and~\ref{thm:secant}, and part (b) is Theorem~\ref{thm:planes}. In (b) a
test with four sheets suffices (Corollary~\ref{cor:four}); this test,
for $g\ge5$, is \cite[Theorem~10.1]{N2}. The key step of (b) is the
following statement without signs, which reconstructs the cubic
threefold as the canonical curve is reconstructed from $\cE$:

\begin{theorem}[Surface summands]\label{thm:surfaces-intro}
Let $g=5$, and let $\Th=S+T$ with irreducible surfaces $S$ and $T$.
Then either $\Th$ has a curve summand, or $\Th=e+S-S$ for a point $e$,
the projectivized tangent cone $V$ of $\Th$ at $e$ is a smooth cubic
threefold, the lines $\PP(T_sS)$ form its Fano surface, and
$(A,\Th)\cong J(V)$.
\end{theorem}

The alternative and the relation $T=-S+c$ are in
\cite[Theorem~10.2]{N2}, where the identification uses the
classification of Casalaina-Martin \cite[Corollary~2.2.4]{CM}. Here
$V$ is constructed from the tangent planes of $S$
(Theorem~\ref{thm:surfaces}): a double six among them extends to the
$27$ lines of a hyperplane section, and singular cubics are excluded by
the irregularity of $S$.

\subsection{Relation to previous work}
The conclusions of the nine hypotheses are known.
Condition (1) is the theorem of Schreieder \cite{Sch}, here for
$g\ge4$. The proof in Section~\ref{sec:summand} does not use
\cite{Sch}: it compares the differentials of the sheets with those of
the points of the curve, and uses no cohomology class. Condition (2)
is the criterion of Matsusaka \cite{Ma}, in the form of Ran \cite{Ra}
for an integral curve; its reduction to (1) is classical. Condition (3)
is the case of three distinct points of the trisecant conjecture of
Welters \cite{We}, proved by Krichever \cite[Theorem~1.2]{Kr}.
One-dimensional families of trisecants were the hypothesis of Gunning
\cite{Gu}, under conditions of nondegeneracy, which Welters removed
\cite[Theorem~0.5]{We}; formal families of flexes were treated by
Welters \cite{We83,We}, and their relation with the
Kadomtsev--Petviashvili hierarchy by Arbarello and De Concini \cite{AD}.
Theorem~\ref{thm:trisecant} gives another proof of these criteria, by
an inclusion between translates of $\Th$ \cite{BDe} and
Theorem~\ref{thm:summand}. For a single trisecant we use the formal
wave function of Krichever \cite[Lemma~5.6]{Kr}, whose global existence
is the analytic heart of \cite{Kr}, together with the reformulation of
Debarre \cite{D92,D97}; the commuting difference operators, the spectral
curve and the flows of the Kadomtsev--Petviashvili hierarchy which
follow it in \cite{Kr} are not needed (Theorem~\ref{thm:single}).
Debarre proved the trisecant conjecture under a condition on
translates of $\Th$ \cite[Theorem~4.1]{D97}; with
Theorem~\ref{thm:summand} in place of the criterion of Welters this
gives Theorem~\ref{thm:debarre}, without the wave function. For degenerate trisecants and flexes see
also \cite{ACP,MP,HJ}.

Condition (4) is the Tannakian Schottky conjecture of Kr\"amer and
Weissauer \cite{KW}, proved by Podelski for $g\le5$ \cite{Po} and in
\cite[Theorem~1.3, Corollary~1.4]{N} for $g\ge5$. Condition (5) is
\cite[Theorem~1.6]{N}, and condition (6) is \cite[Theorem~1.8]{N}; for $g=4$ it is a theorem of Izadi \cite{Iz2}. The parts of \cite{N} used for (4)--(6), its labels of the sheets and
its curve built from a quartic zero, are named in
Sections~\ref{sec:tannaka}, \ref{sec:johnson} and~\ref{sec:fourJ}. In
dimension at least five they do not use the theorems of Schreieder and of Shiota \cite{Sh}, on which
the conclusions of \cite{N} rest; in this respect they extend
\cite[Corollary~22.3]{N}. In dimension four the argument of
Section~\ref{sec:fourJ} replaces the use of Codogni, Grushevsky and
Sernesi \cite{CGS} in \cite[Appendix~A]{N} by Theorem~\ref{thm:fourbases}.

The conclusion of (7), the $\G$ conjecture of van Geemen and van der
Geer \cite{vGvdG} in the form with a base locus of positive dimension,
was proved by Grushevsky and Shatsila \cite[Theorem~1]{GS}. We use
the first part of their proof, which constructs a curve summand, and
replace its last step, the theorem of Schreieder, by
Theorem~\ref{thm:summand}. Condition (8) is the conjecture of Beauville
and Debarre \cite{De88}, proved by Beauville for $g\le5$ \cite{Bea77}
and by Meng and Popa \cite[Theorem~G]{MP} and Huang and Jiang \cite{HJ},
using for $g\ge6$ the classification of Chen \cite{Ch}. Here it follows
from \cite[Theorem~A, Theorem~4.1 and Lemma~9.1]{MP}, \cite{GS}, the
theta duality of Pareschi and Popa \cite{PP} and \cite[Theorem~7.5]{JP},
without \cite{Ch}. In
(9), the case $2s\ne0$ follows from the description of the locus of
fourfolds with a singular theta divisor by Beauville \cite{Bea77}, and
the case of a point of order two with degenerate Hessian is the
conjecture of H.~Farkas \cite{Fa} proved by Grushevsky and Salvati
Manni \cite{GSM}.

On Jacobians and on intermediate
Jacobians of cubic threefolds the decompositions of the theta divisor
were classified by Kr\"amer \cite{Kra}. Under the
assumption that $S$ and $T$ have the minimal cohomology class
$\theta^3/3!$, Theorem~\ref{thm:surfaces-intro} was proved by Casalaina-Martin, Popa and Schreieder
\cite[Theorem~B]{CMPS}, who also identify the summands; such
decompositions are expected only on these two classes \cite{PP,Sch2}.
The construction on cubic threefolds uses
the geometry of the Fano surface by Clemens and Griffiths \cite{CG}
and Beauville \cite{Bea}; from \cite{CM}, Section~\ref{sec:surfaces}
uses only the bound on the multiplicity.

\subsection{Notation}
The following symbols keep their meaning throughout.

\medskip
\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
$W$, $H$ & $T_0A$; the hyperplane $\ker\xi\subset W$ for $[\xi]\in\PP(W^*)$\\
$N$ & $g-1=\dim H$\\
$\zeta$, $D_\zeta$ & a main sheet, i.e.\ an inverse branch of $\gamma$; its differential $H^*\to H$\\
$\eps_\zeta$, $L_\eps$ & a choice of signs on the main sheets; the signed sum $\sum_\zeta\eps_\zeta D_\zeta$\\
$U_u$, $\cE$ & $U\cap\PP(u^\perp)$; the directions satisfying \ref{eq:UA}\\
$Y$, $B$, $T$ & a curve in $\PP(W)$ with general point in $\cE$; its normalization; a finite cover of $B$\\
$S$ & the signed sum of the sheets, a morphism $T\to A$\\
$M$, $M_i$ & differentials of morphisms to $A$, summands of the $D_\zeta$\\
$\mathsf K(x)$, $k_x$ & the divisor $(\Th+x)+(\Th-x)$; the section $\theta(z+x)\theta(z-x)$ of $\cO_A(2\Th)$\\
$\G$, $B_4$ & $H^0(A,\cI_0^4\otimes\cO_A(2\Th))$; the common zeros in $\PP(W)$ of its terms of degree four\\
$X$, $\Pi$ & a Galois splitting model of the main sheets over (an open set of) $\PP(W^*)$; its group\\
$\rho$ & the least rank of a signed projection (Definition~\ref{def:projection})\\
\bottomrule
\end{tabular}
\end{center}
\medskip
Some letters change meaning between parts; the meaning is fixed at the
start of each section. In Parts~\ref{part:summand}
and~\ref{part:planes}, except in Section~\ref{subsec:untwisted}, $Y$,
$S$, $T$ denote summands of $\Th$, and in Section~\ref{sec:tannaka} $S$
is a set of indices. In Part~\ref{part:principle} $m$ is the degree of
$Y$, in Part~\ref{part:planes} the multiplier of a signed projection.
The letter $\iota$ denotes the involution $(\zeta,[\xi])\mapsto(-\zeta,[\xi])$
of the conormal variety $\cN$, or the involution of a double cover.

\clearpage
\part{The principle}\label{part:principle}

\section{From moving signs to a curve}\label{sec:curve}

We show that $\cE$ is constructible and that, when it is infinite, the
signed sum of the sheets is a curve in $A$ whose tangent directions
are the points of $\cE$ in question (Lemma~\ref{lem:constructible}
and \eqref{eq:dS}).

\subsection{Descent on a splitting model}
Take a finite Galois extension of the function field of $\PP(W^*)$
which splits all sheets in question, and a smooth projective
equivariant model $X$ of this extension. A sheet gives a rational map
from $X$ to $A$, which extends to a morphism. The model can always be
enlarged by a finite extension followed by Galois closure and
resolution. A morphism $y\colon X\to A$ is \emph{conormal} if
$\xi(dy)=0$ over $[\xi]$, that is, if its differential takes values in
$H$ \cite[Definition~2.2]{N}; the main sheets are conormal.

\begin{lemma}[Descent]\label{lem:descent}
Let $\Pi$ be the group of $X$ and $1\le p\le g-1$.
\begin{enumerate}
\item A holomorphic $p$-form on $X$ invariant under $\Pi$ vanishes.
\item For a main sheet $\zeta$, a holomorphic $p$-form on $X$
invariant under the stabilizer $\Pi_\zeta$ is $\zeta^*\beta$ for a
unique translation invariant $p$-form $\beta$ on $A$. In particular a
vector of one-forms invariant under $\Pi_\zeta$ is a constant linear
map applied to $d\zeta$.
\item The differential $dy\colon H^*\to H$ of a conormal morphism $y$
is symmetric; so its kernel is the annihilator of its image.
\end{enumerate}
\end{lemma}

This is \cite[Lemmas~2.4--2.8]{N}. We recall the proof, so that
Part~\ref{part:principle} can be read without \cite{N}; elsewhere
Part~\ref{part:principle} refers to \cite{N} only for arguments which
are repeated here.

\begin{proof}
\emph{Galois descent.} Let $\phi\colon X\dashrightarrow X_1$ be a
dominant rational map to a smooth projective variety such that
$\C(X)/\C(X_1)$ is Galois with group $\Pi'$. A $\Pi'$-invariant
holomorphic $p$-form $\eta$ on $X$ is $\phi^*\eta'$ for a rational
$p$-form $\eta'$ on $X_1$, since the rational $p$-forms on $X$ are
$\C(X)\otimes_{\C(X_1)}\Omega^p_{\C(X_1)}$ with $\Pi'$ acting on the
first factor. We may take $\phi$ to be a morphism. If $\eta'$ had a pole
of order $a\ge1$ along a prime divisor of $X_1$, then near a general
point of a divisor of $X$ over it $\phi$ is $z=t^e$, and
$\eta'=z^{-a}(dz\wedge\alpha_1+\alpha_2)$, with $\alpha_1,\alpha_2$
free of $dz$ and not both zero on $z=0$, pulls back to
$e\,t^{-(ea-e+1)}dt\wedge\phi^*\alpha_1+t^{-ea}\phi^*\alpha_2$, which has
a pole. So $\eta'$ is holomorphic.

(1) The fixed field of $\Pi$ is the function field of $\PP(W^*)$,
which has no holomorphic $p$-forms for $p\ge1$.

(2) The fixed field of $\Pi_\zeta$ is the function field of the
closure of the graph of $\gamma$, which projects birationally onto
$\Th$. So $\eta=\zeta^*\beta'$ for a holomorphic $p$-form $\beta'$ on a
resolution $r\colon\widetilde\Th\to\Th$. The restriction
$\bigwedge^pW^*\to H^0(\widetilde\Th,\Omega^p)$ is injective: a constant
form $\beta$ vanishing on $\Th_{\rm sm}$ satisfies $f\wedge\beta=0$ for
the covectors $f$ of the tangent hyperplanes, a dense set since $\gamma$
is dominant, hence for all $f$, and $\beta=0$ as $p<g$. It is
surjective by dimensions: $\Th$ has rational singularities \cite{EL},
so $h^0(\widetilde\Th,\Omega^p)=h^p(\cO_\Th)$, and the sequence
$0\to\cO_A(-\Th)\to\cO_A\to\cO_\Th\to0$ with Kodaira vanishing gives
$h^p(\cO_\Th)=\binom gp$ for $p\le g-2$; for $p=g-1$ the map
$H^g(\cO_A(-\Th))\to H^g(\cO_A)$ is dual to multiplication by $\theta$,
$H^0(\cO_A)\to H^0(\cO_A(\Th))$, an isomorphism. Hence $\beta'$ is the
restriction of a unique constant form $\beta$, and $\eta=\zeta^*\beta$.

(3) On the cone over an open set of $\PP(W^*)$ write $y$ as a function
of $\xi\in W^*$. Conormality says $\sum_i\xi_i\,dy_i=0$; its exterior
derivative is $\sum_id\xi_i\wedge dy_i=0$, which says that the matrix
$(\partial y_i/\partial\xi_j)$ is symmetric. Its restriction to the
tangent space $H^*$ is $dy$.
\end{proof}

The descent identifies, in particular, the one-forms of a resolution
of $\Th$: there are exactly $g$ of them, the restrictions of the
constant ones. The group acts on $X$, hence on $W$-valued forms on $X$
by pullback; identities between differentials are identities between
such forms, and the group acts on them in this way, not by a linear
action on the matrices at one fibre.

\subsection{A moving choice of signs gives a differential of rank one}
The assignments of signs to the points of the fibres form a finite
\'etale cover of $U$, with fibre the $2^d$ assignments. Pull this
cover back to the incidence of $[u]$ and $[\xi]\in U_u$. The two
conditions in \ref{eq:UA} cut out a constructible subset there, by
ranks of matrices. For a fixed $u$, an invariant choice of signs is a
component of degree one over $U_u$, that is, a section, and we require
this component to meet the constructible subset in a dense set.

\begin{lemma}\label{lem:constructible}
The set $\cE$ is constructible. If it is infinite, there are an
integral curve $Y\subset\PP(W)$ whose general point lies in $\cE$, a
smooth projective connected curve $T$ with a finite morphism onto the
normalization $B$ of $Y$, and a single algebraic choice of signs over
the general point of the incidence
$\{(t,[\xi]):\ \xi(u(t))=0\}$, satisfying \ref{eq:UA}.
\end{lemma}

\begin{proof}
Over the geometric generic point of an irreducible stratum of
parameters $[u]$ with $U_u\ne\varnothing$, the finitely many connected
components of the cover of sign assignments are defined after a finite
extension of the function field. After shrinking the stratum and
making the corresponding finite surjective base change, these open and
closed pieces spread out: one spreads out their idempotents and
discards the image of the locus where this fails, which is
constructible and misses the generic point. After further shrinking the
pieces have geometrically irreducible fibres, since geometric
irreducibility is a constructible condition and the generic components
are smooth and connected; their degrees are constant. Density of the
rank conditions on a piece is constructible by the dimension of the
fibres \cite[Section~9]{EGA4}. Taking images and using Noetherian
induction proves that $\cE$ is constructible. An infinite constructible set contains a dense open
subset of an integral curve $Y$, and the choice of signs over the
general point of the incidence becomes algebraic after a finite cover
$T\to B$.
\end{proof}

Write $m=\deg Y$. The sum
\[
S=\sum_\zeta\eps_\zeta\,\zeta
\]
is a rational map from the incidence to $A$. It is constant on the
general fibre over $T$, which is an open subset of the projective
space of the hyperplanes through $[u(t)]$, since a rational map from a
projective space to an abelian variety is constant. It therefore comes
from a morphism $S\colon T\to A$. The incidence is generically finite
and dominant over $\PP(W^*)$: a general hyperplane cuts $Y$
transversely. Hence
\begin{equation}\label{eq:dS}
dS=L_\eps,\qquad\rank L_\eps=1,\qquad\im L_\eps=\C u .
\end{equation}
Indeed $L_\eps$ kills the tangent space of $U_u$, it is symmetric, and
it is nonzero by \ref{eq:UA}. In particular $[u]$ is the tangent
direction of the curve $S(T)$ at the point in question. This is the
reason why the first condition of \ref{eq:UA} must involve the
derivative transverse to $U_u$.

For later use, let $t$ be a local parameter on $T$ and $u(t)$ a lift of
the direction. Multiplying the solution $h$ of \ref{eq:UA} by
$\xi(u')\ne0$ gives a vector, again denoted by $h$, with
\begin{equation}\label{eq:U1}
\langle D_\zeta^{-1}u,h\rangle=\eps_\zeta\,\xi(u').
\end{equation}
All linear relations between differentials below are identities on a
common smooth splitting model, except where they are evaluated at a
fixed general fibre.

\section{The representation of the Gauss sheets}\label{sec:rep}

This section compares two families of differentials: those of the main
sheets and those of the curve $S$ of Section~\ref{sec:curve}. The
outcome is an alternative. Either the sums of the differentials of $S$
over the blocks of a hyperplane section are nonzero, and the sheets
are labelled by subsets \eqref{eq:subset}; or these sums vanish, and
the representation decomposes as in Lemma~\ref{lem:direct}.

Let $\Pi$ be the monodromy group of the splitting model and
$\mathsf Q$ the complex span of the differentials $D_\zeta$ of the main
sheets, a representation of $\Pi$.

\begin{lemma}\label{lem:irreducible}
The representation $\mathsf Q$ is irreducible and occurs exactly once
in the permutation representation on the main sheets. The stabilizer of
$D_\zeta$ in $\Pi$ is the stabilizer of the sheet $\zeta$, and its
space of invariants in $\mathsf Q$ is the line spanned by $D_\zeta$.
\end{lemma}

\begin{proof}
Let $q\in\mathsf Q$ be invariant under the stabilizer of $\zeta$. Write
$q=\sum_{\zeta'}c_{\zeta'}D_{\zeta'}$; averaging the coefficients over
the stabilizer, we may take them invariant. By Lemma~\ref{lem:descent}(2),
$q=\Phi D_\zeta$ for a constant endomorphism $\Phi$ of $W$; since
$\Phi H\subset H$ for every general hyperplane $H$, the map $\Phi$ is a
scalar. Hence the invariants of the stabilizer of $\zeta$ in
$\mathsf Q$ form the line $\C D_\zeta$. By Frobenius reciprocity their
dimension is $\sum_V\mu_V\nu_V$, where $V$ runs over the irreducible
representations, $\mu_V$ is the multiplicity of $V$ in the permutation
representation and $\nu_V$ its multiplicity in $\mathsf Q$. Every $V$
with $\nu_V>0$ has $\mu_V>0$, since $\mathsf Q$ is a quotient of the
permutation representation. So the sum equals one only if a single $V$
occurs in $\mathsf Q$, once, and occurs once in the permutation
representation. Distinct main sheets have distinct differentials,
since a constant difference would be a translation stabilizing $\Th$;
so the stabilizer of $D_\zeta$ is that of $\zeta$.
\end{proof}

The conjugates of the nonzero differential $dS$ therefore span
$\mathsf Q$. Their image lines are the points of $Y$ on $H$. As $H$
varies these lines span $W$, so $Y$ is nondegenerate, $m\ge N$, and
$S(T)$ generates $A$. The lifts in $T$ of the $m$ points of a
hyperplane section of $Y$ form $m$ blocks.

\subsection{Monodromy of the marked hyperplane section}\label{subsec:monodromy}
Let $K$ be the monodromy group of $T\to B$ on a geometric fibre. We
work on a dense open subset of $\PP(W^*)$ over which all covers are
\'etale; removing proper closed subsets does not decrease the image of
the fundamental group of a smooth complex variety in a finite
permutation group.

The hyperplane section of $Y$ has the full symmetric group as
monodromy and is in linear general position; this is the uniform
position principle \cite[Chapter~III, Section~1]{ACGH}. Indeed the incidence of
two ordered distinct smooth points of $Y$ and a hyperplane through them
is an open subset of a projective bundle over an open subset of $B^2$,
hence irreducible; this gives double transitivity. A general simple
tangency gives a transposition, by biduality in characteristic zero
\cite{Kl}, as in the proof of \cite[Proposition~22.1]{N}. The section spans the
hyperplane: another hyperplane containing the reduced section would cut
the same divisor on $B$, so its equation would be proportional to the
first on the complete curve, against nondegeneracy. Hence some
$N$ points of the section are independent, and then all are, by the
symmetric monodromy.

\begin{lemma}\label{lem:lifts}
The stabilizer of two ordered blocks acts on them through the full
product $K\times K$. For every $a\in K$ and every pair of blocks, the
monodromy contains an element acting by $(a,a^{-1})$ on these two
blocks and trivially on the others, after an identification of the
blocks along paths. For $m\ge3$ it contains, on every single block,
the commutator subgroup $K'$ acting on that block alone.
\end{lemma}

\begin{proof}
On the incidence of two points and a hyperplane, require the points to
avoid the branch values of $T\to B$ and to have different images.
Before open conditions are imposed on the hyperplane this is a
projective bundle with connected fibre $\PP^{N-2}$. Its fundamental
group maps onto that of the base, and the base maps onto the product of
the two punctured curves, by removal of proper closed subsets. After
the open conditions the same surjections hold. This proves the first
assertion. A small loop around a simple tangency, away from the finite
exceptional set, exchanges two blocks by mutually inverse
identifications and fixes every lift in every other block, the cover
being trivial over the disc of tangency. Conjugation by the stabilizer
of the two blocks changes the identification by arbitrary elements of
$K$ on either side. Identify the fibres along a spanning tree of such
exchanges; each identification is parallel transport along a path. The
exchanges of the tree are then ordinary permutations of blocks, and
the product of a modified exchange with an ordinary one is
$(a,a^{-1})$ on the two blocks. Commutators of two such elements on
pairs with exactly one common index give all generators of $K'$ on
that index alone; here $m\ge N\ge3$ is used. Two identifications of
the same pair of blocks along different paths differ by an element of
$K$, which does not affect these statements.
\end{proof}

The kernel of the action on the lifts fixes all conjugates of $dS$,
hence $\mathsf Q$, hence every main sheet. Moreover a loop which fixes
a lift preserves the signs attached to it: the signs form a section
over the incidence after the base change to $T$, and not merely
separate choices on unrelated hyperplanes. This will be used in the
determinant argument.

\subsection{Block sums}\label{subsec:blocks}
Suppose that the sum of $dS$ over a block is nonzero. These sums span
$\mathsf Q$, and they are the differentials of the trace map
$b\colon B\to A$ of $S$ at the points of the hyperplane section. Their
total is zero, by descent to the projective space. Thus $\mathsf Q$ is
the standard representation of the symmetric group $\mathfrak S_m$.
Write $D_\zeta$ with coefficients of sum zero in these $m$ generators.
The image of its stabilizer in $\mathfrak S_m$ lies in the subgroup
permuting positions with equal coefficients, so the dimension of the
space of invariants is at least the number of distinct coefficients
minus one. It is one by Lemma~\ref{lem:irreducible}, and $D_\zeta\ne0$;
so there are exactly two values. Negation permutes the main sheets, so $m=2k$, the two values
occur $k$ times each, and
\begin{equation}\label{eq:subset}
D_\zeta=\kappa\sum_{i\in I}db_i,\qquad|I|=k,
\end{equation}
each $k$-subset $I$ occurring once; here $b_i=b(y_i)$ for the points
$y_i$ of the hyperplane section on $B$. We determine the genus. For
every holomorphic one-form $\beta$ on $B$ the form
$\sum_{i\in I}y_i^*\beta$ is invariant under the stabilizer of
$\zeta$, hence equal to $\zeta^*\omega$ for an invariant one-form
$\omega$ on $A$, by Lemma~\ref{lem:descent}(2). Subtracting
\eqref{eq:subset} shows that the pullbacks of $\beta-\kappa b^*\omega$
sum to zero over every $k$-subset. They are equal, by exchanging one
index, hence zero. Thus every holomorphic one-form on $B$ comes from
$A$, and $B$ has genus $g$ since $b(B)$ generates $A$: the images of
the $db_i$ are the lines of the hyperplane section, and the $db_i$ span
$\mathsf Q\ni D_\zeta$, so these lines span $H$. Its tangent
directions are given by the complete canonical system, which is
birational onto $Y$; so $m=2N$ and $k=N$. The main sheet is a rational
function of the $N$ selected points: they determine the hyperplane,
and the subset determines the sheet. They vary freely in $B^N$, by
general position and dimension. This case is finished in
Section~\ref{sec:integration}.

\subsection{Zero block sums}
Suppose now that all block sums vanish. Let $\mathsf U_i$ be the span
of the differentials $dS$ at the lifts in the $i$-th block.

\begin{lemma}\label{lem:direct}
One has $\mathsf Q=\bigoplus_{i=1}^m\mathsf U_i$, and the $\mathsf U_i$
are isomorphic to one nontrivial irreducible representation
$\mathsf U$ of $K$.
\end{lemma}

\begin{proof}
No $\mathsf U_i$ contains the trivial representation of $K$, by the
vanishing of the block sum and transitivity. For fixed $i,j$, choose
for each $a\in K$ an element $g_a$ of $\Pi$ acting by $(a,a^{-1})$ on
the blocks $i,j$ and trivially on the others (Lemma~\ref{lem:lifts}).
The element $\frac1{|K|}\sum_ag_a$ of the group algebra kills
$\mathsf U_i$ and $\mathsf U_j$ and fixes the other spaces. Subtracting
it from the identity gives an operator which selects the blocks $i,j$,
and the product of two such operators with only $i$ in common selects
$i$ alone. This proves that the sum is direct. A proper nonzero
$K$-submodule of one block would give, by transport to all blocks, a
proper submodule of $\mathsf Q$.
\end{proof}

When $\mathsf U$ is a character of order two, the signs come from a
double cover of $B$. This is the source of the hyperelliptic case, and
it is used twice, in Proposition~\ref{prop:mN} and in
Section~\ref{subsec:zero}.

\begin{lemma}\label{lem:doublecover}
Suppose that all block sums vanish and that $K$ acts on $\mathsf U$ by
a character of order two.
\begin{enumerate}
\item The cover $T\to B$ factors as a finite morphism
$q\colon T\to B'$ followed by a connected double cover $B'\to B$ with
involution $\iota$, and $dS=q^*\eta$ for a $W$-valued holomorphic
one-form $\eta$ on $B'$ with $\iota^*\eta=-\eta$. Equivalently, the $g$
one-forms $S^*\omega$, $\omega\in H^0(A,\Omega^1_A)$, descend to
independent anti-invariant holomorphic one-forms on $B'$.
\item If a branch value of $B'\to B$ lies over a smooth point of $Y$,
then for every lift $t_i$ and every position $j\ne i$ the group
$\Pi_i$ contains an element which multiplies the coefficient $c_j$ of
every main sheet by $-1$ and fixes the coefficients at all other
positions.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The stabilizer in $K$ of a lift fixes its nonzero differential
$dS$, so it lies in the kernel of the character, and $T\to B$ factors
through the double cover defined by the character. Over a disc of $B$
the derivatives of $S$ at lifts of the same sign agree and at lifts of
opposite sign are opposite, by the relations on the incidence and the
submersion to the marked curve. So the forms descend and are
anti-invariant; they are regular at the branch points because a pole
of a differential persists under a finite cover, and independent since
$S(T)$ generates $A$.

(2) Take a general hyperplane through the given point, transverse there
and elsewhere and avoiding the other exceptional points. A small loop
around it changes just this one sign and fixes all lifts elsewhere;
this needs only that the other lifts return, even if $T\to B'$ is
ramified over the point. Conjugating by the symmetric group of the
hyperplane section (Section~\ref{subsec:monodromy}) moves the changed
position to any $j\ne i$ with $t_i$ fixed.
\end{proof}

\section{The determinant with one marked position}\label{sec:det}

This section shows that in the case of zero block sums the curve $Y$
has degree $N$ (Proposition~\ref{prop:mN}). Here and in
Section~\ref{subsec:zero} the second condition of \ref{eq:UA} enters
the reconstruction.

We keep the assumption that all block sums vanish. At a general fibre
write
\[
D_\zeta=\sum_{j=1}^mc_j\,u_ju_j^{\,t},\qquad c_ju_ju_j^{\,t}\in\mathsf U_j ,
\]
where membership means evaluation of the component of $D_\zeta$ in
$\mathsf U_j$, as a differential. The scalars $c_j$ depend on the sheet
and on the fibre; for a subset $I$ of the positions write
$c^I=\prod_{j\in I}c_j$ and $a_I=\det(u_j:j\in I)^2$ when $|I|=N$.
By the Cauchy--Binet formula
\begin{equation}\label{eq:detD}
\det D_\zeta=\sum_{|I|=N}a_I\,c^I\ne0 .
\end{equation}

Fix a general point $x$ of the splitting model. The coefficients of
the sheets $\sigma\zeta$, $\sigma\in\Pi$, over the fibre of $x$ are
then functions of $\sigma$, and the group algebra acts on them by
$(\sum_\tau a_\tau\tau)F(\sigma\zeta)=\sum_\tau a_\tau F(\sigma\tau\zeta)$.
The following lemma isolates how this action sees the coefficients.

\begin{lemma}\label{lem:average}
Let $j$ be a position, and for $k\in K'$ let $\tau_k\in\Pi$ act by $k$ on
the block $j$ alone and trivially on the other blocks
(Lemma~\ref{lem:lifts}). Put
$E_jF(\zeta)=F(\zeta)-|K'|^{-1}\sum_kF(\tau_k\zeta)$. If $K'$ has no
nonzero invariants in $\mathsf U$, then for every polynomial $F$ in the
$c_l$, $l\ne j$, one has $E_jF=0$ and $E_j(c_jF)=c_jF$. The operators
$E_j$ for distinct $j$ commute.
\end{lemma}

\begin{proof}
The element $\tau_k$ replaces the component $v_j$ of $D_\zeta$ in
$\mathsf U_j$ by $k\cdot v_j$ and fixes the components in the other
blocks. So $c_l(\tau_k\zeta)=c_l(\zeta)$ for $l\ne j$, and $c_j(\tau_k\zeta)$
is the evaluation at $x$ of $k\cdot v_j$, which is linear in $k\cdot v_j$.
The average of $k\cdot v_j$ over $K'$ is invariant, hence zero, so the
average of $c_j(\tau_k\zeta)$ is zero. This gives both identities. The
elements for distinct blocks commute on $\mathsf Q$, since they act on
different blocks and the kernel of the action on the lifts acts
trivially on $\mathsf Q$ (Section~\ref{subsec:monodromy}).
\end{proof}

\begin{proposition}\label{prop:mN}
In the case of zero block sums, $m=N$.
\end{proposition}

\begin{proof}
\emph{The identity.} Mark a position $i$, choose a lift $t_i$ in the
block $i$, and let $\Pi_i\subset\Pi$ be the subgroup fixing $t_i$. For
$\sigma\in\Pi_i$ the sheet $\sigma\zeta$ satisfies \eqref{eq:U1} at the
fibre of a fixed general point $x$ of the splitting model with the same $h_i$, $u_i$ and $\xi(u_i')$ and with the
same sign, because the signs form a section over the incidence
(Section~\ref{subsec:monodromy}). Put $\lambda_i=\pm1/\xi(u_i')$ with
this sign. Then \eqref{eq:U1} says that $D_{\sigma\zeta}^{-1}u_i$ lies
in the kernel of $D_{\sigma\zeta}-\lambda_iu_ih_i^{\,t}$, so this map is
singular. Writing it as
$(u_1,\dots,u_m,u_i)\diag(c_1,\dots,c_m,-\lambda_i)(u_1,\dots,u_m,h_i)^t$
and applying the Cauchy--Binet formula again gives
\begin{equation}\label{eq:U2}
\sum_{|I|=N}a_I\,c^I=\lambda_i\sum_{|I'|=N-1,\ i\notin I'}b_{I'}\,c^{I'},
\qquad b_{I'}=\det(u_{I'},u_i)\det(u_{I'},h_i),
\end{equation}
at every sheet $\sigma\zeta$, $\sigma\in\Pi_i$. Here the coefficients
$c_j(\sigma\zeta)$ are the evaluations at $x$ of the components of
$\sigma\cdot D_\zeta$ in $\mathsf U_j$, which are linear in the
component; all comparisons are made at one general point of the model,
away from the zeros of the finitely many nonzero component
differentials under consideration. Call a monomial of degree $N$ in
the variables $c_j$, $j\ne i$, \emph{long} and one of degree $N-1$
\emph{short}. The long monomials are the terms of \eqref{eq:U2} with
$i\notin I$; the terms with $i\in I$, and those on the right, are
short monomials times quantities fixed by the groups used below.

Suppose that $m>N$. By \eqref{eq:detD} we may choose $J$ with
$a_Jc^J\ne0$ and then mark a position $i\notin J$.

\smallskip\noindent\emph{Nonabelian action.} If $K'$ acts nontrivially
on $\mathsf U$, its space of invariants is zero, being a proper
$K$-submodule. The operators $E_j$, $j\in J$, of
Lemma~\ref{lem:average} lie in the group algebra of $\Pi_i$, since
$i\notin J$, and they fix $\lambda_i$, the $u_l$ and $h_i$; so they may be
applied to \eqref{eq:U2} as a function of $\sigma$. All monomials in
\eqref{eq:U2} are square-free, and every monomial other than $c^J$ misses
some $c_j$, $j\in J$, the short ones having only $N-1$ variables besides
$c_i$. So $\prod_{j\in J}E_j$ kills all of them except $c^J$, which it
fixes. Hence $a_Jc^J=0$, a contradiction.

\smallskip\noindent\emph{Characters.} Otherwise $\mathsf U$ has
dimension one and is given by a character of order $e\ge2$. The
elements of Lemma~\ref{lem:lifts} acting by $(a,a^{-1})$ on two
unmarked blocks lie in $\Pi_i$; they fix $c_i$ and $\lambda_i$ and
multiply the $c_j$, $j\ne i$, by arbitrary $e$-th roots of unity
$\omega_j$ with $\prod\omega_j=1$. A monomial $c^I$ transforms by the
character $\omega\mapsto\prod_{j\in I}\omega_j$. Two nonempty subsets
$I\ne I'$ of the unmarked positions give the same character exactly
when $1_I-1_{I'}$ is constant modulo $e$. Its entries are $0,\pm1$, and
both values $\pm1$ occur unless one subset contains the other; so a
nonzero constant forces $e=2$ and $I'$ to be the complement of $I$
among the $m-1$ unmarked positions. (The monomials compared below have
degrees $N$ and $N-1$, both positive.) A long and a short monomial are complementary only
if $m-1=2N-1$. Hence, unless $e=2$ and $m=2N$, the characters of the
long monomials differ from those of the short ones, and by the
independence of characters the long part of \eqref{eq:U2} vanishes at
the original sheet:
\[
\sum_{|I|=N,\ i\notin I}a_I\,c^I=0 .
\]
This holds for every position $i$, at the same sheet. Summing over $i$,
each $I$ is counted $m-N$ times, so $(m-N)\det D_\zeta=0$, against
\eqref{eq:detD} and $m>N$.

\smallskip\noindent\emph{The exceptional double cover.} There remains
$e=2$, $m=2N$, and Lemma~\ref{lem:doublecover} applies. No branch value
of $B'\to B$ lies over a smooth point of $Y$: otherwise, by
Lemma~\ref{lem:doublecover}(2), all subsets of the unmarked positions
give different characters, and as above $a_Jc^J=0$.

Now we use the estimate of the genus in
\cite[Proposition~22.1, Step~4]{N}. If $r$ is the number of branch
values, then $r\le2(p_a(Y)-g(B))$, since a singular point with $b$
branches lowers the genus by at least $b-1$, and by at least one if it
is unibranch. By Lemma~\ref{lem:doublecover}(1) and the
Riemann--Hurwitz formula,
\[
g\le g(B')-g(B)=g(B)-1+\frac r2\le p_a(Y)-1\le N .
\]
The last inequality holds because the Hilbert function of the
hyperplane section of a curve of degree $2N$ in linear general position
is at least $\min(2N,\,j(N-1)+1)$ in degree $j\ge1$, which bounds the
arithmetic genus by $N+1$ (Castelnuovo's argument,
\cite[Chapter~III, Section~2]{ACGH}). This contradicts $g=N+1$.
\end{proof}

\section{Integration}\label{sec:integration}

In both cases of Section~\ref{sec:rep} we now write every main sheet
as a sum of $N$ points of one curve $R$, and conclude that $(A,\Th)$
is the Jacobian of $R$.

\subsection{The case of zero block sums}\label{subsec:zero}
By Proposition~\ref{prop:mN}, $m=N$, the $u_i$ form a basis of $H$,
and every $c_i$ is nonzero by \eqref{eq:detD}. If $\ell_i$ is the dual basis, then
\[
h_i^{\,t}D_\zeta^{-1}u_i=\frac{\ell_i(h_i)}{c_i}.
\]
Thus \eqref{eq:U1} leaves exactly two opposite values for $c_i$ over
all sheets at a fixed general fibre; both occur, since negation
permutes the sheets. The ratios are constant signs, as identities of
meromorphic functions on the splitting model. Therefore each
$\mathsf U_i$ has dimension one, the components of the main sheets
spanning it, and $K$ acts by the nontrivial character of order two.
Lemma~\ref{lem:doublecover} gives the double cover $B'\to B$. The
nondegenerate curve $Y$ of degree $N$ in $\PP^N$ is a smooth rational
normal curve, so $B=\PP^1$, and the connected cover $B'$ has a branch
value, over a smooth point of $Y$. By Lemma~\ref{lem:doublecover}(2)
all patterns of signs occur.

Let $\eta$ be the descended form of Lemma~\ref{lem:doublecover}(1).

\begin{lemma}\label{lem:signs}
There is a nonzero constant $\kappa$ such that for every main sheet
$\zeta$ and every position $i$ the component $c_iu_iu_i^{\,t}$ of
$D_\zeta$ in $\mathsf U_i$ equals $\kappa\,\eta(b)$ for one of the two
points $b$ of $B'$ over the point of $B$ of the block $i$.
\end{lemma}

\begin{proof}
Each nonzero component in a given block is determined up to sign: the
components of the main sheets span the block, which has dimension one,
and evaluation at the generic point distinguishes differentials. The
two points of $B'$ over the block give the two opposite values of
$\eta$, which are the differentials of $S$ at the lifts in the block. A
transport between blocks carries one of these unordered pairs to the
other, and the stabilizer of a block acts by the same sign on both.
So the component is a fixed scalar multiple of $\eta(b)$, the choice of
$b$ encoding the sign, and the scalar is the same at every position,
by transporting a reference component to all blocks.
\end{proof}

\subsection{A map from a power of a curve}
Let $R=B'$ in the case of zero block sums and $R=B$ in the case of
nonzero block sums. A general ordered $N$-tuple of points of $R$
determines a main sheet. Its images in $Y$ are $N$ points in linear
general position (Section~\ref{subsec:monodromy}), so they span a
unique hyperplane $H$. In the first case the sheet over $H$ is the one
with the signs given by the points; in the second it is the one with
the subset they form. This is a rational construction. Indeed the field generated by
the ordered tuple contains the function field of $\PP(W^*)$, the tuple
map being dominant and generically finite, and by the Galois
correspondence it is the fixed field of the stabilizer of the tuple,
which fixes the differential and hence the sheet. Reordering the
points does not change the sheet. The resulting symmetric rational map
$R^N\dashrightarrow A$ extends to a morphism, and by the rigidity
lemma for morphisms from products to abelian varieties and by symmetry
it is
\[
(r_1,\dots,r_N)\longmapsto a+\sum_jp(r_j)
\]
for a morphism $p\colon R\to A$. Its image is $\Th$. On the ordered
product the pullback of the differential of the sheet is the sum of
the one-forms on the factors, $\kappa\,db$ in the case of subsets and
$\kappa\,\eta$ in the case of the double cover
(Lemma~\ref{lem:signs}); this can be checked on the splitting model, where it
is the decomposition of the differential. The differential of $p$ has
the prescribed direction at a general point. The map $p$ is birational
onto its image. Indeed if it factored through a map $R\to R_0$ of
degree at least two, two points identified by it would have the same
tangent direction, hence the same image in $Y$, the tangent map of $B$
being birational onto $Y$. In the case of subsets this is impossible
since $R=B$. In the case of the double cover the two points would form
an orbit of the involution $\iota$ of $B'$, so $p\circ\iota=p$ and the
forms $p^*\omega$ would be invariant under $\iota$; but they are
anti-invariant (Lemma~\ref{lem:doublecover}) and not all zero.

For each sheet, subtracting a selected differential lowers the rank by
one, since the remaining $N-1$ summands have rank at most $N-1$ in
total. For an unselected point the opposite sheet selects it: negation
complements the subset, respectively reverses all signs. Hence for
each of these differentials $M$ of rank one, the formula
$\det(D-M)=\det D\,(1-\tr(D^{-1}M))$ gives
\begin{equation}\label{eq:trace-pm}
\tr(D_\zeta^{-1}M)=\pm1 .
\end{equation}
The curve $p(R)$ generates $A$, since its tangent directions span $W$.

Finally $R^{(N)}\to\Th$ is birational. An inverse is defined at a
general point $\zeta$ of $\Th$: the tangent hyperplane $H=\gamma(\zeta)$ is
general, $\zeta$ is a main sheet over $H$, and its label, the subset of
\eqref{eq:subset} or the signs of Lemma~\ref{lem:signs}, selects $N$
points of $R$ over $H\cap Y$, whose sum under $p$ is $\zeta-a$. The label
is unique, because distinct main sheets have distinct differentials.
Here a general point of $\Th$ has no preimage on
the diagonal of $R^{(N)}$, nor, in the case of the double cover, on the
locus of divisors containing two points of an orbit of $\iota$, since
these loci have dimension at most $N-1$; and every preimage lies in the
domain of the construction above, whose complement also has dimension
at most $N-1$. Hence $g(R)=g$, by the count of one-forms after
Lemma~\ref{lem:descent} and the description of the one-forms on a
symmetric product \cite{Mac}. The induced isogeny $J(R)\to A$, of
degree $n$ say, maps a translate of $W_N(R)$ birationally onto $\Th$.
The inverse image of $\Th$ is the sum of the $n$ distinct translates
of that divisor by the kernel. Taking the top self-intersection gives
$n=n^g$, so $n=1$, as in \cite[Corollary~22.3]{N}. This proves that an
abelian variety with infinite $\cE$ is a Jacobian, and that $Y$ is the
image of $R$ by its tangent directions, that is, the canonical image.

\section{Identification on Jacobians}\label{sec:jacobians}

We verify the description of $\cE$ for any presentation of $(A,\Th)$
as a Jacobian. It suffices to work on dense open subsets of $U_u$:
restriction to a smaller nonempty Zariski open subset of a smooth
connected base does not change the orbits on a finite \'etale cover.

On the Jacobian of a nonhyperelliptic curve, label the sheets by the
$N$-subsets $I$ of the $2N$ simple zeros of a general canonical
divisor, and write $M_i=dp_i$ for the differentials of the Abel images
of the moving zeros. Then
\[
D_I=\sum_{i\in I}M_i,\qquad\sum_{i=1}^{2N}M_i=0 .
\]
On the Jacobian of a hyperelliptic curve choose one lift of each of
the $N$ points of the hyperplane section of the rational normal curve.
Then $D_e=\sum_ie_iM_i$ for all choices of signs $e_i$, the opposite
lift giving $-M_i$. These descriptions follow from the theorem of
Riemann on the theta divisor and the description of its Gauss map
\cite[Chapter~IV]{ACGH}, \cite{An}, by taking the nonspecial effective
divisors of degree $N$ contained in the canonical divisor; in the
hyperelliptic case these contain one point of each pair. See
\cite[Section~10.2]{N} for the nonhyperelliptic case.

Let $[u]$ be a general point of the canonical image, corresponding to
the zero $i$, with a choice of lift in the hyperelliptic case. These
choices persist over $U_u$. Put $\eps_\zeta=+1$ if the subset contains
$i$ and $-1$ otherwise, respectively $\eps_\zeta=e_i$. Then
\[
\tr(D_\zeta^{-1}M_i)=\eps_\zeta,\qquad
L_\eps=
\begin{cases}
2\binom{2N-2}{N-1}M_i&\text{for subsets},\\[2pt]
2^{N}M_i&\text{for the double cover}.
\end{cases}
\]
The trace is \eqref{eq:trace-pm}. For the sum in the first case, the
coefficient of $M_i$ is $\binom{2N-1}{N-1}$ and that of $M_j$,
$j\ne i$, is $\binom{2N-2}{N-2}-\binom{2N-2}{N-1}$; one uses
$\sum_jM_j=0$. Since $M_i$ is a nonzero multiple of $uu^{t}$, a
multiple of $u$ serves as $h$, and \ref{eq:UA} holds. So the general
point of the canonical image lies in $\cE$.

Not every point does. On a hyperelliptic Jacobian let $[u]$ be the
canonical image of a Weierstrass point $w$. If $U_u$ were nonempty, it
would contain a general hyperplane through $[u]$, which cuts a canonical
divisor $2w+\sum_{i<N}(q_i+\iota q_i)$ with distinct points $q_i$. Its
nonspecial subdivisors of degree $N$ are at most $2^{N-1}$, fewer than
the generic degree $2^N$ of the Gauss map. So $U_u=\varnothing$, and
$[u]\notin\cE$. This is why
Theorem~\ref{thm:main} describes the closure of $\cE$.

Conversely let $[u]$ lie outside the canonical image, with
$U_u\ne\varnothing$. The linear system cut on the curve by the
hyperplanes through $[u]$ has no base point. Its incidence with a
marked zero is a projective bundle over the curve, hence irreducible,
and the general zeros are simple. Take a general member of $U_u$. Every
main sheet determines an effective divisor of degree $N$ among the
zeros: at a smooth point of the theta divisor the effective
representative is unique, and the tangent hyperplane cuts its sum with
the residual divisor. For signs invariant under continuation in $U_u$,
the coefficient of each zero in the signed sum of these effective
divisors is the same, by transitivity on the zeros. Hence the signed
sum of the sheets is, near this fibre in the whole of $\PP(W^*)$ and
with the labels transported from this fibre, a constant multiple of
the Abel image of a canonical divisor, which is constant. Its
differential in all directions is zero, against the first condition
of \ref{eq:UA}. Thus $\cE$ is contained in the canonical image, and
Theorem~\ref{thm:main} is proved.

\section{The signed trace criterion}\label{sec:transfer}

We prove Proposition~\ref{prop:transfer-intro}, restated as follows.
It is the entrance to $\cE$ for all nine hypotheses, for (7)--(9)
through (1).

\begin{proposition}\label{prop:transfer}
Suppose that on a finite splitting model there is a conormal morphism
$y$ to $A$ with differential of rank one, and that for a positive
integer $l$ the map $M=dy/l$, which is symmetric by
Lemma~\ref{lem:descent}(3), satisfies
\begin{equation}\label{eq:U3}
\tr(D_\zeta^{-1}M)=\pm1\qquad\text{for every main sheet }\zeta .
\end{equation}
Then the general tangent direction of the image of $y$ belongs to
$\cE$, and $\cE$ is infinite.
\end{proposition}

\begin{proof}
Let $T$ be the normalization of the image of $y$. Its tangent direction
$[u]$ is not constant, since it lies in a general $H$. The map from the
model to the incidence of $T$ and the hyperplanes through its tangent
direction is dominant, by dimension. On this incidence $M$ is the
differential of the marked point divided by $l$, so $M=c\,uu^{t}$, and
\eqref{eq:U3} says $\langle D_\zeta^{-1}u,cu\rangle=\pm1$. The signs
$\eps_\zeta=\tr(D_\zeta^{-1}M)$ are therefore invariant on the general
marked hyperplane, and the second condition of \ref{eq:UA} holds with
$h=cu$.

For the first condition take all conjugates $M_j$, $j=1,\dots,b$, of
$M$, and put $\mathsf B_{\zeta j}=\tr(D_\zeta^{-1}M_j)$, a matrix with
entries $\pm1$. By descent, as in Lemma~\ref{lem:irreducible}, the row
sum $\sum_j\mathsf B_{\zeta j}M_j$ is a scalar multiple of $D_\zeta$,
and taking the trace against $D_\zeta^{-1}$ gives
\[
\mathsf B\,\mathsf M=\frac bN\,\mathsf D ,
\]
where $\mathsf M$ and $\mathsf D$ denote the columns of the $M_j$ and
of the $D_\zeta$. If an entry of $\mathsf B^{t}\mathsf D$, that is,
some $L_\eps$, were identically zero, all would be, by transitivity on
the conjugates. Then $\mathsf B^{t}\mathsf B\,\mathsf M=0$, hence
$\mathsf B\,\mathsf M=0$ because $\mathsf B$ is real, which is
impossible since the entries of $\mathsf D$ are invertible. So
$L_\eps\ne0$, and the tangent directions of the image of $y$ pass
\ref{eq:UA}.
\end{proof}

The matrix $\mathsf B\mathsf B^{t}$ commutes with the action of
$\Pi$ on the sheets, so by Lemma~\ref{lem:irreducible} it acts on the
column $\mathsf D$ by a scalar $\lambda$, which is nonnegative because
$\mathsf B\mathsf B^t$ is positive semidefinite, and nonzero because
$\mathsf B^t\mathsf D\ne0$. The identity
$\mathsf B\mathsf B^{t}\mathsf D=\lambda\mathsf D$ places the column of
differentials in an eigenspace of the Gram matrix of the signs; it does
not determine the differentials by itself.

\part{Hypotheses which give a summand of rank one}\label{part:summand}

\section{A summand of the theta divisor which is a curve}\label{sec:summand}

Here a curve is given, and no moving choice of signs has to be found:
the question is whether the sheets see the points of the curve with
the signs $\pm1$. We prove the part of Theorem~\ref{thm:summand-intro} which concerns
(1), in the following form.

\begin{theorem}\label{thm:summand}
Let $C\subset A$ be an integral curve and $Y\subset A$ an integral
subvariety of dimension $g-2$ with $C+Y=\Th$. Let
$\nu\colon\widetilde C\to A$ be the normalization of $C$.
\begin{enumerate}
\item The tangent direction of $C$ is not constant. For a general
hyperplane $H$ exactly $2N$ points of $\widetilde C$ have their
tangent direction in $H$, and $\widetilde C$ has genus $g$.
\item Every main sheet over $H$ is, up to one constant, the sum of the
images of $N$ of these points, and this presentation is unique. The
opposite sheet is the sum of the other $N$ points. In particular $\Th$
is birational to $\widetilde C^{(N)}$ by the sum map.
\item If $c$ is one of the $2N$ points, considered as a morphism from
the splitting model to $A$, then
$\tr(D_\zeta^{-1}\,d(\nu c))=\pm1$ for every main sheet $\zeta$.
\item The curve $C$ is smooth, the homomorphism from its Jacobian to
$A$ induced by the inclusion is an isomorphism which carries a
translate of $W_{g-1}(C)$ to $\Th$, and $Y$ is a translate of the
image $W_{g-2}(C)$ of the sum of $g-2$ points of $C$.
\end{enumerate}
In particular the general tangent direction of $C$ belongs to $\cE$,
and the set $\cE$ is infinite.
\end{theorem}

\subsection{The points of the curve on a hyperplane}
As in Part~\ref{part:principle}, linear relations between
differentials are identities on a common splitting model, which is
enlarged when needed; a relation of this kind, or the membership of an
index in one of the sets defined below, holds identically as soon as
it holds at a general point. The addition map $\widetilde C\times Y\to\Th$ is surjective, hence
generically finite; let $e$ be its degree. Fix a general
$[\xi]\in\PP(W^*)$, with $H=\ker\xi$. A main sheet $\zeta$ over $[\xi]$
is a general point of $\Th$, so it has exactly $e$ presentations
$\zeta=\nu(c)+y$, at each of which the addition map is \'etale and
$y$ is a smooth point of $Y$. For each of them
$H=T_cC\oplus T_yY$. Let $\tau\colon\widetilde C\to\PP(W)$ be the
tangent direction, where it is defined. It is not constant: at a
presentation over a general $H$ the tangent line of $C$ lies in $H$,
and a fixed line does not lie in a general hyperplane. The points $c$ with
$\tau(c)\in H$ depend algebraically on $\xi$; we index them by a
finite set $\mathsf I$ and write $c_i$, $i\in\mathsf I$, for the
corresponding morphisms from the splitting model, enlarged if
necessary, to $\widetilde C$. Put
\[
M_i=d(\nu c_i),\qquad
\mathsf P(\zeta)=\{i\in\mathsf I:\ \zeta-\nu c_i\in Y\}.
\]
Thus $\mathsf P(\zeta)$ has $e$ elements, and it is carried to
$\mathsf P(\zeta')$ by an element of the monodromy group carrying
$\zeta$ to $\zeta'$. The differential $M_i$ is not zero, since $c_i$ is
not constant; its image is the tangent line of $C$, and it kills the
covectors vanishing on that line, since the hyperplanes through a
fixed tangent line do not move the point. Hence, if $u$ spans the
tangent line,
\begin{equation}\label{eq:Mi}
M_i=a_i\,u\,u^{t},\qquad a_i\ne0,
\end{equation}
that is, $M_i(\eta)=a_i\,\eta(u)\,u$. The monodromy group permutes the
$c_i$ transitively, because the incidence of a point of
$\widetilde C$ and a hyperplane through its tangent direction is
irreducible.

\begin{lemma}\label{lem:sumP}
\begin{enumerate}
\item $\sum_{i\in\mathsf I}M_i=0$, and
$\sum_{i\in\mathsf P(\zeta)}M_i=n\,D_\zeta$ with $n=e/N$, for every
main sheet $\zeta$.
\item For $i\in\mathsf P(\zeta)$ the map $D_\zeta-M_i$ has rank $N-1$,
its image is $T_yY$ for $y=\zeta-\nu c_i$, and
$\tr(D_\zeta^{-1}M_i)=1$. For $i\in\mathsf P(-\zeta)$ one has
$\tr(D_\zeta^{-1}M_i)=-1$. The sets $\mathsf P(\zeta)$ and
$\mathsf P(-\zeta)$ are disjoint.
\end{enumerate}
\end{lemma}

\begin{proof}
(2) The map $\zeta-\nu c_i$ takes values in $Y$, so its differential
$D_\zeta-M_i$ has rank at most $N-1$; the rank is $N-1$ because $M_i$
has rank one, and the image is the tangent space of $Y$ by dimension.
By the formula $\det(D-M)=\det D\,(1-\tr(D^{-1}M))$ for $M$ of rank
one, the trace is $1$. The second statement follows from
$D_{-\zeta}=-D_\zeta$, and the third from the first two.

(1) The first sum is the differential of a
morphism invariant under the whole group, which is constant. The
second is the differential of
a morphism invariant under the stabilizer of $\zeta$. By
Lemma~\ref{lem:descent}(2), as in the proof of Lemma~\ref{lem:irreducible},
it equals $\Phi D_\zeta$ for a constant endomorphism $\Phi$ of $W$
which preserves every general hyperplane, that is, for a scalar. The
scalar is found by taking the trace against $D_\zeta^{-1}$ and using
(2).
\end{proof}

\subsection{The degree of the addition map}
We show $e=N$ by an argument of \cite[Proposition~11.1]{N2}, here in
the case of a curve summand. Fix a main sheet $\zeta$ and write its
presentations as $\zeta=\nu c_i+y_i$, $i\in\mathsf P(\zeta)$, with
morphisms $y_i$ to $Y$. Let $P_i=\im M_i$, the tangent line of $C$ at
$c_i$, and $Q_i=\im dy_i=T_{y_i}Y$; then $P_i\oplus Q_i=H$. Let $E_i$
be the projection of $H$ onto $P_i$ along $Q_i$. Since
$D_\zeta=M_i+dy_i$,
\begin{equation}\label{eq:EiCurve}
M_i=E_i\,D_\zeta .
\end{equation}
The maps $c_i$, $y_i$ and $\zeta$ are conormal, so by
Lemma~\ref{lem:descent}(3) their differentials are symmetric and their kernels
are the annihilators of their images.

Enlarging $X$ once so that it splits the presentations, fix a Hermitian
inner product on the finite-dimensional space
$H^0(X,\Omega^1_X)\otimes W$ which is invariant under $\Pi$, and write
$\langle y,y'\rangle=\langle dy,dy'\rangle$ for morphisms $X\to A$. All
main sheets have the same norm, being conjugate, and $\|y\|=0$ only for
constant $y$. The stabilizer of $\zeta$ permutes $\mathsf P(\zeta)$
transitively, because $\widetilde C\times Y$ is irreducible.

\begin{lemma}\label{lem:crossCurve}
For $i\ne j$ in $\mathsf P(\zeta)$ one has $P_i\subset Q_j$.
\end{lemma}

\begin{proof}
Otherwise $P_i\oplus Q_j=H$, so $\ker M_i\cap\ker dy_j=(P_i+Q_j)^\perp=0$
and $(c_i,y_j)$ dominates $\widetilde C\times Y$. Then
$\zeta'=\nu c_i+y_j$ is a general point of $\Th$ whose tangent
hyperplane contains $P_i+Q_j=H$, that is, a main sheet, and
$\|\zeta'\|=\|\zeta\|$. Since $\zeta'=\zeta+\nu c_i-\nu c_j$ and
$\langle\zeta,\nu c_i\rangle=\langle\zeta,\nu c_j\rangle$,
\[
\|\zeta'\|^2=\|\zeta\|^2+\|\nu c_i-\nu c_j\|^2 .
\]
Hence $\nu c_i-\nu c_j$ is a constant $t$. Then $C+t=C$, so
$\Th+t=\Th$ and $t=0$; as $\nu$ is birational, $c_i=c_j$ and $i=j$.
\end{proof}

\begin{proposition}\label{prop:eN}
$e=N$, that is, $n=1$ in Lemma~\ref{lem:sumP}.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:sumP}(1) and \eqref{eq:EiCurve},
$\sum_{i\in\mathsf P(\zeta)}E_i=n$. Let $p\ne0$ span $P_1$. Then
$E_1p=p$, and $E_ip=0$ for $i\ne1$ because $p\in Q_i$ by
Lemma~\ref{lem:crossCurve}. Hence $p=np$ and $n=1$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:summand}}
By Proposition~\ref{prop:eN} and Lemma~\ref{lem:sumP}(1),
$D_\zeta=\sum_{i\in\mathsf P(\zeta)}M_i$ with
$\#\mathsf P(\zeta)=N$. Hence $\zeta$ is the sum of the points
$\nu c_i$, $i\in\mathsf P(\zeta)$, up to a constant, which does not
depend on the sheet; the presentation is unique because the sum map
$\widetilde C^{(N)}\to\Th$ is birational, as we now show. The rational map from $\Th$ to
$\widetilde C^{(N)}$ sending $\zeta$ to $\mathsf P(\zeta)$ is a section
of the sum map, since $\zeta$ is the sum of the points of
$\mathsf P(\zeta)$ up to a constant; it is therefore generically injective, hence dominant, and its inverse is
the sum map. By the count of one-forms after Lemma~\ref{lem:descent}
and the description of the one-forms on a symmetric product \cite{Mac}, $\widetilde C$ has genus $g$. Since
$\nu(\widetilde C)$ generates $A$, the pullbacks of the constant
one-forms are all holomorphic one-forms of $\widetilde C$. So $\tau$
is the canonical map, the canonical system has no base point, and
$\#\mathsf I=2g-2=2N$. The disjoint sets $\mathsf P(\zeta)$ and
$\mathsf P(-\zeta)$ have $N$ elements each and exhaust $\mathsf I$.
This proves (1) and (2), and (3) follows from
Lemma~\ref{lem:sumP}(2). Proposition~\ref{prop:transfer}, applied to
$y=\nu c_i$ and $l=1$, shows that the general tangent direction of
$C$ belongs to $\cE$, and Theorem~\ref{thm:main} applies.

For (4), the last paragraph of Section~\ref{sec:integration}, applied
to $R=\widetilde C$, shows that the homomorphism
$J(\widetilde C)\to A$ induced by $\nu$ is an isomorphism carrying
a translate of $W_N(\widetilde C)$ to $\Th$. Hence $\nu$ is an Abel
map followed by this isomorphism and a translation. It is an
embedding, so $C$ is smooth. Finally, for a general sheet $\zeta$ and
$i\in\mathsf P(\zeta)$, the point $\zeta-\nu c_i$ of $Y$ is the sum
of the $N-1$ points $\nu c_j$, $j\in\mathsf P(\zeta)$, $j\ne i$, up
to the same constant. So a dense subset of $Y$ lies in a translate of
$W_{N-1}(C)$, and both are integral of dimension $g-2$.

\begin{remark}\label{rem:summand}
Statement (2) also gives the conclusion directly, by the last
paragraph of Section~\ref{sec:integration}. The argument above uses
neither the cohomology class of $C$ nor a criterion for Jacobians
other than Theorem~\ref{thm:main}; besides differentials it uses the
descent of holomorphic forms (Lemma~\ref{lem:descent}) and the count of
self-intersections in Section~\ref{sec:integration}. Where \cite{N}
concludes by the theorem of
Schreieder, Theorem~\ref{thm:summand} can be used instead when
$g\ge4$. For $g\le3$ every indecomposable principally polarized
abelian variety is a Jacobian \cite{OU}, and the standing assumption $g\ge4$ is
no restriction for the Schottky problem.
\end{remark}

\section{Curves of minimal class and trisecants}\label{sec:minimal}

We reduce hypotheses (2) and (3) to (1). For a curve of minimal class
the reduction is the first step of Matsusaka's proof \cite{Ma}. For
trisecants it follows from an inclusion between translates of $\Th$,
as in the work of Welters and of Beauville--Debarre
\cite{We,BDe}: first for one-dimensional families, whose
characterization of Jacobians is the criterion of Welters
\cite[Theorem~0.5]{We}, and then for a single trisecant, by a
construction of Debarre when the differences of its points generate $A$
and with the formal wave function of \cite{Kr} in general. The results of this section are
known; what is new is that they pass through
Theorem~\ref{thm:summand}, and hence through $\cE$.

\subsection{Curves of minimal class}

\begin{theorem}\label{thm:minimal}
Let $C\subset A$ be an integral curve with cohomology class
$\theta^{g-1}/(g-1)!$, where $\theta$ is the class of $\Th$. Then a
translate of $\Th$ is the sum of $N$ copies of $C$. In particular
hypothesis {\rm(1)} holds, with $Y$ a translate of the sum of $N-1$
copies of $C$.
\end{theorem}

\begin{proof}
Let $\widetilde C$ be the normalization and
$s\colon\widetilde C^{N}\to A$ the sum map. The image of the
fundamental class is the $N$-fold Pontryagin power of the class of
$C$, which is $N!\,\theta$ by \cite[Lemma~1.9(a)]{DELV}, applied to
$\theta$ and using $\theta^g=g!$. Hence the image $D$ of $s$ is a
divisor, and $\deg(s)\,[D]=N!\,\theta$. Since $s$ factors through the
symmetric product, $\deg(s)=N!\,\delta$ and $\delta[D]=\theta$. The
class of a principal polarization is not divisible, so $\delta=1$. An
effective divisor with the class of $\Th$ is a translate of $\Th$.
Finally the sum of $N-1$ copies of $C$ is integral, and it has
dimension $g-2$ because its sum with $C$ is a divisor.
\end{proof}

By Theorem~\ref{thm:summand}(4) the curve $C$ is then smooth and
$(A,\Th)$ is its Jacobian.

\subsection{Families of trisecants}
For $x\in A$ write $\Th_x=\Th+x$ and
\[
k_x(z)=\theta(z+x)\,\theta(z-x),
\]
a section of $\cO_A(2\Th)$ with divisor
$\mathsf K(x)=\Th_x+\Th_{-x}$; the image of $\mathsf K$ in $|2\Th|$ is
the Kummer variety. For a constant vector field $v$ on $A$ the
derivative $\partial_vk_x$ with respect to $x$ is again a section of
$\cO_A(2\Th)$, because the multipliers of $k_x$ in $z$ do not depend
on $x$. Three points $\mathsf K(x)$, $\mathsf K(y)$, $\mathsf K(w)$
are collinear when $k_x$, $k_y$, $k_w$ are linearly dependent. A line
is tangent to the Kummer variety at $\mathsf K(x)$ in the direction
$v$ and passes through $\mathsf K(w)$ when $k_x$, $\partial_vk_x$,
$k_w$ are dependent, and it is a flex when $k_x$, $\partial_vk_x$,
$(\tfrac12\partial_v^2+\partial_{v'})k_x$ are dependent for some
$v'$. These are statements about the sections, not about the image
curve: where $2x=0$ the map $x\mapsto k_x$ is even about $x$, the derivative
$\partial_vk_x$ is proportional to $k_x$ and the Kummer map is ramified, so there the dependence is not a tangency. The
arguments below take place at general points, where $2x\ne0$.

\begin{lemma}\label{lem:moving}
Let $\Gamma_1\subset A$ be an integral curve and let $Z,Z'\subset\Th$
be closed subsets of dimension at most $g-2$ such that
\begin{equation}\label{eq:tris}
\Th\cap\Th_p\subset Z\cup(Z'+p)
\qquad\text{for general }p\in\Gamma_1 .
\end{equation}
Then $\Th=\Gamma_1+Y$ for an irreducible component $Y$ of $Z'$ of
dimension $g-2$.
\end{lemma}

\begin{proof}
\emph{The intersections move.} Let $Z_0\subset\Th$ be a proper closed
subset. We claim that $\Th\cap\Th_p\subset Z_0$ for only finitely many
$p$. The theta divisor is normal \cite[Theorem~1]{EL}. If
$\Th\cap\Th_p\subset Z_0$, the divisor $\Th_p|_\Th$ is a combination,
with nonnegative coefficients, of the finitely many components of
dimension $g-2$ of $Z_0$, and its degree with respect to the ample
class is $g!$. There are finitely many such combinations. If two
different points $p,p'$ gave the same one, $\cO_\Th(\Th_p-\Th_{p'})$
would be trivial. But a nontrivial $P\in\operatorname{Pic}^0(A)$ has no
section on $\Th$, because $H^0(A,P)=0$ and $H^1(A,P(-\Th))=0$.

\emph{A moving component.} Let $Y_1,\dots,Y_k$ be the irreducible
components of dimension $g-2$ of $Z'$. For general $p$ let $T_0$ be an
irreducible component of $\Th\cap\Th_p$ which is not contained in $Z$.
By \eqref{eq:tris} it lies in $Z'+p$, and it has dimension $g-2$; so
$T_0=Y_j+p$ for some $j$. By the first step, applied to $Z$ and to the
closure of the union of the $\Th\cap\Th_p$, the points of the sets
$\Th\cap\Th_p\smallsetminus Z$, for general $p\in\Gamma_1$, are dense
in $\Th$. Each of them lies on some $Y_j+p\subset\Th$. If, for a given
$j$, this happens for infinitely many $p$, then $Y_j+p\subset\Th$ for
every $p\in\Gamma_1$. The other indices contribute a proper closed
subset. Therefore $\Th$ is the union of the closed irreducible sets
$Y_j+\Gamma_1$ contained in it, and equals one of them.
\end{proof}

\begin{lemma}\label{lem:immersion}
If $2x\ne0$ and $v\ne0$, the sections $k_x$ and $\partial_vk_x$ are
linearly independent.
\end{lemma}

\begin{proof}
On $\Th_{-x}$ the section $k_x$ vanishes and $\partial_vk_x$ restricts
to $\partial_v\theta(z+x)\,\theta(z-x)$. If the sections were
dependent, this product would vanish on $\Th_{-x}$. Since
$\Th_{-x}\ne\Th_x$, the derivative $\partial_v\theta$ would vanish on
$\Th$. Then $v$ is tangent to $\Th$ at its smooth points, and $\Th$ is
stable under the translations along $v$, which is impossible.
\end{proof}

\begin{theorem}\label{thm:trisecant}
Let $\Gamma\subset A$ be an integral curve, and suppose that one of
the following conditions holds for every $\zeta\in\Gamma$.
\begin{enumerate}
\item[(a)] For distinct points $\alpha,\beta,\delta\in A$, the sections
$k_{\zeta+\alpha}$, $k_{\zeta+\beta}$, $k_{\zeta+\delta}$ are linearly
dependent.
\item[(b)] For points $\alpha\ne\delta$ and a vector $v\ne0$, the
sections $k_{\zeta+\alpha}$, $\partial_vk_{\zeta+\alpha}$,
$k_{\zeta+\delta}$ are linearly dependent.
\item[(c)] For a point $\alpha$ and vectors $v\ne0$ and $v'$, the
sections $k_{\zeta+\alpha}$, $\partial_vk_{\zeta+\alpha}$,
$(\tfrac12\partial_v^2+\partial_{v'})k_{\zeta+\alpha}$ are linearly
dependent.
\end{enumerate}
Let $\Gamma_1$ be the curve of the points $2\zeta+\alpha+\beta$ in case
{\rm(a)} and $2\zeta+2\alpha$ in cases {\rm(b)} and {\rm(c)}. Then
$\Th=\Gamma_1+Y$, where $Y$ is an irreducible component of
$\Th\cap\Th_{\delta-\beta}$, of $\Th\cap\Th_{\delta-\alpha}$, or of
the zero locus of $\partial_v\theta$ on $\Th$, respectively. In
particular hypothesis {\rm(1)} holds, the curve $\Gamma_1$ is smooth,
and $(A,\Th)$ is its Jacobian.
\end{theorem}

\begin{proof}
In each case we verify \eqref{eq:tris}; then
Lemma~\ref{lem:moving} and Theorem~\ref{thm:summand} apply. Put
$x=\zeta+\alpha$, $y=\zeta+\beta$, $w=\zeta+\delta$. Since $\Th$ is
irreducible, $k_x$ and $k_y$ are proportional only for $x=\pm y$, and
$2\zeta$ is not constant on $\Gamma$. So for general $\zeta$ the
points $x,y,w$ and their negatives are distinct and $2x\ne0$.

(a) Any two of the three sections are independent, so in the relation
$\lambda k_x+\mu k_y+\nu k_w=0$ all coefficients are nonzero. On
$\Th_{-x}$ the first term vanishes. Hence
$\Th_{-x}\cap(\Th_{-y}\cup\Th_{y})\subset\Th_{-w}\cup\Th_{w}$. Put
$b=\alpha-\delta$, $c=\beta-\delta$ and $p=2\zeta+\alpha+\beta$. After
translation by $x$,
\[
\Th\cap\Th_p\subset\Th_b\cup\Th_{p-c},
\]
which is \eqref{eq:tris} with $Z=\Th\cap\Th_b$ and
$Z'=\Th\cap\Th_{-c}$.

(b) In the relation
$\lambda k_x+\mu\,\partial_vk_x+\nu k_w=0$ the coefficient $\mu$ is not
zero, since $k_x$ and $k_w$ are independent, and $\nu$ is not zero by
Lemma~\ref{lem:immersion}. On $\Th_{-x}$ it reads
$\mu\,\partial_v\theta(z+x)\,\theta(z-x)+\nu\,k_w(z)=0$. Hence
$\Th_{-x}\cap\Th_{x}\subset\Th_{-w}\cup\Th_{w}$, and with $p=2x$ and
$b=\alpha-\delta$,
\[
\Th\cap\Th_p\subset\Th_b\cup\Th_{p-b}.
\]
This is \eqref{eq:tris} with $Z=\Th\cap\Th_b$ and
$Z'=\Th\cap\Th_{-b}$.

(c) In the relation the coefficient $\nu$ of the third section is not
zero, by Lemma~\ref{lem:immersion}. On $\Th_{-x}$ the three sections
restrict to $0$, to $\partial_v\theta(z+x)\,\theta(z-x)$, and to
\[
\bigl(\tfrac12\partial_v^2+\partial_{v'}\bigr)\theta(z+x)\cdot
\theta(z-x)-\partial_v\theta(z+x)\,\partial_v\theta(z-x).
\]
At the points of $\Th_{-x}\cap\Th_x$ the relation therefore gives
$\partial_v\theta(z+x)\,\partial_v\theta(z-x)=0$. Let $Z$ be the zero
locus of $\partial_v\theta$ on $\Th$; it has dimension $g-2$, since
$\partial_v\theta$ does not vanish on $\Th$. With $p=2x$ we obtain
$\Th\cap\Th_p\subset Z\cup(Z+p)$.
\end{proof}

\begin{remark}\label{rem:trisecant}
Gunning proved that a family of trisecants as in (a) characterizes
Jacobians under conditions of nondegeneracy \cite{Gu}; Welters removed
these conditions \cite[Theorem~0.5]{We}, and also treated formal
families of flexes \cite{We83,We}, of which (c) is a special case.
Theorem~\ref{thm:trisecant} is therefore known in cases (a) and (c);
the proof given here differs in that only the inclusion
\eqref{eq:tris} is taken from the family, the rest being
Theorem~\ref{thm:summand}. For tangent trisecants see also
\cite[Theorem~3.1]{D97}. A single trisecant is treated in
Section~\ref{subsec:single}.
\end{remark}

\subsection{A single trisecant}\label{subsec:single}
We now show that one trisecant with three distinct points of contact,
the case of \cite[Theorem~1.2]{Kr}, already gives a family as in
Theorem~\ref{thm:trisecant}(a). Tangent and flex lines, the other cases
of the conjecture of Welters, are not treated here. The argument has
three steps. The
first turns the trisecant into an identity on $\Th$; the second shows
that a formal solution of a certain functional equation gives a family;
the third produces such a solution from the formal wave function of
Krichever \cite{Kr}. Only the third step uses \cite{Kr}; the
reformulation in the second step is that of Debarre
\cite[(1.4)]{D92}, \cite[Section~2]{D97}. With it, the third step and
the criterion of Welters \cite[Theorem~0.5]{We} already give the
conclusion; the point here is that the commuting difference operators
of \cite{Kr} are not needed.

\begin{theorem}\label{thm:single}
Suppose that $\mathsf K(x)$, $\mathsf K(y)$, $\mathsf K(w)$ are three
distinct points on a line in $|2\Th|$. Then there are distinct points
$\alpha,\beta,\delta\in A$ and an integral curve $\Gamma\subset A$
through $0$ which satisfy condition {\rm(a)} of
Theorem~\ref{thm:trisecant}. In particular hypothesis {\rm(1)} holds,
and $(A,\Th)$ is the Jacobian of a smooth curve.
\end{theorem}

Throughout this subsection, following the notation of \cite{Kr}, we
choose lifts of $x,y,w$ to $\C^g$, use a
Riemann theta function $\theta$, and put
\[
U=y-x,\qquad V=w-x,\qquad d=U-V=y-w,\qquad B=y+w .
\]

\begin{lemma}[The theta identity]\label{lem:thetaidentity}
The classes of $U$, $V$, $d$, $B$, $B-U$ and $B-V$ in $A$ are nonzero,
and
\begin{equation}\label{eq:K118}
\theta(z+U)\,\theta(z-V)\,\theta(z-d)
+\theta(z-U)\,\theta(z+V)\,\theta(z+d)=0
\qquad(z\in\Th).
\end{equation}
\end{lemma}

\begin{proof}
Since $\mathsf K(a)=\mathsf K(a')$ only for $a'=\pm a$, distinctness of
the three points means $x\ne\pm y$, $x\ne\pm w$ and $y\ne\pm w$ in $A$.
This gives the first statement, because $B-U=w+x$ and $B-V=y+x$. As
the three points are distinct and collinear, there is a relation
$a\,k_x+b\,k_y+c\,k_w=0$, and $abc\ne0$ because any two of the three
sections are independent. Evaluate it at
$Z+y+w-x$. Since $(y+w-x)\pm x$, $(y+w-x)\pm y$ and $(y+w-x)\pm w$ are
$B$ and $U+V$, $B+U$ and $V$, $B+V$ and $U$, it reads
\[
a\,\theta(Z+B)\theta(Z+U+V)+b\,\theta(Z+B+U)\theta(Z+V)
+c\,\theta(Z+B+V)\theta(Z+U)=0 .
\]
Let $z\in\Th$. Putting $Z=z-U$ and $Z=z-V$ kills one term each time and
gives
\[
a\,\theta(z+B-U)\theta(z+V)=-b\,\theta(z+B)\theta(z-d),\qquad
a\,\theta(z+B-V)\theta(z+U)=-c\,\theta(z+B)\theta(z+d).
\]
Putting $Z=z-U-V$ gives
$b\,\theta(z+B-V)\theta(z-U)+c\,\theta(z+B-U)\theta(z-V)=0$. Multiply
this by $a\,\theta(z+U)\theta(z+V)$ and insert the two previous
identities. The result is $-bc\,\theta(z+B)$ times the left side of
\eqref{eq:K118}. Since $B\ne0$ and $\Th$ is irreducible without
translation stabilizer, $\theta(z+B)$ does not vanish identically on
$\Th$, and \eqref{eq:K118} follows.
\end{proof}

Identity \eqref{eq:K118} is \cite[(1.18)]{Kr}.

\begin{lemma}[A formal arc suffices]\label{lem:arc}
Suppose that there are $p=p(t)\in t\,\C^g[[t]]$ and
$b=b(t)\in1+t\,\C[[t]]$ such that, identically in $z$,
\begin{equation}\label{eq:arc}
F(z)=\theta(z+p)\theta(z+d)-b\,\theta(z+d+p)\theta(z)
-t\,\theta(z+U)\theta(z-V+p)=0 .
\end{equation}
Then the conclusion of Theorem~\ref{thm:single} holds, with
$\alpha=-d/2$, $\beta=d/2$ and $\delta=-(U+V)/2$.
\end{lemma}

\begin{proof}
\emph{The arc moves.} At $t=0$ the equation holds trivially. On $\Th$
the coefficient of $t$ gives
$\partial_{p'(0)}\theta(z)\,\theta(z+d)=\theta(z+U)\theta(z-V)$. The
right side does not vanish identically on $\Th$, since $U,V\ne0$.
Hence $p'(0)\ne0$.

\emph{The three products are Kummer sections.} Put
$z'=z+(p+d)/2$ and $s=p/2$. Then
\[
\theta(z+p)\theta(z+d)=k_{s+\alpha}(z'),\quad
\theta(z+d+p)\theta(z)=k_{s+\beta}(z'),\quad
\theta(z+U)\theta(z-V+p)=k_{s+\delta}(z'),
\]
using $k_a=k_{-a}$. Thus \eqref{eq:arc} says that the three sections
$k_{s+\alpha}$, $k_{s+\beta}$, $k_{s+\delta}$ are linearly dependent
over $\C[[t]]$ along the formal arc $s(t)=p(t)/2$. The differences
$\beta-\alpha=d$, $\delta-\alpha=-V$ and $\delta-\beta=-U$ are nonzero
in $A$, so $\alpha,\beta,\delta$ are distinct.

\emph{From a formal arc to a curve.} This step is classical
\cite[(1.4)]{D92}, \cite[Section~2]{D97}; we include it for
completeness. Let $L\subset A$ be the closed subscheme
of the $s$ for which $k_{s+\alpha}$, $k_{s+\beta}$, $k_{s+\delta}$ span
at most a plane; it is defined by the $3\times3$ minors in a basis of
$H^0(A,\cO_A(2\Th))$. It contains $0$, because
$k_\alpha=k_{-\alpha}=k_\beta$. The minors vanish along the formal arc,
so the arc defines a local homomorphism from the completed local ring
of $L$ at $0$ to $\C[[t]]$. If $0$ were an isolated point of $L$, this local ring
would be Artinian, every element of its maximal ideal would map to a
nilpotent element of $\C[[t]]$, that is, to $0$, and the arc would be
constant. Since $p'(0)\ne0$, some irreducible component of $L$ through
$0$ has positive dimension. Let $\Gamma$ be an integral curve in it
through $0$.

For general $s\in\Gamma$ the three points are distinct: $k_{s+\alpha}$
and $k_{s+\beta}$ are proportional only if $\alpha=\beta$ or
$2s=-(\alpha+\beta)$, and similarly for the other pairs, while $2s$ is
not constant on $\Gamma$. So condition (a) of
Theorem~\ref{thm:trisecant} holds along $\Gamma$, and that theorem
gives (1) with $\Gamma_1=2\Gamma$, because $\alpha+\beta=0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:single}]
By Lemma~\ref{lem:arc} it suffices to solve \eqref{eq:arc}. Identity
\eqref{eq:K118} is the hypothesis of \cite[Lemma~5.6]{Kr}, which is
stated in the setting of \cite[Section~5]{Kr}; its assumptions
$U,V,U-V\ne0$ hold by Lemma~\ref{lem:thetaidentity}. With $r=k^{-1}$
in its notation, the lemma gives a formal series
$\phi(Z,r)=1+\sum_{s\ge1}\xi_s(Z)\,r^s$ which satisfies
\begin{equation}\label{eq:wave}
\phi(Z+V,r)-\phi(Z+U,r)
=r\,\frac{\theta(Z+U+V)\,\theta(Z)}{\theta(Z+U)\,\theta(Z+V)}\,
\phi(Z,r)
\end{equation}
and has two further properties:
\begin{enumerate}
\item[(i)] $\xi_s=\tau_s/\theta$ with $\tau_s$ holomorphic on $\C^g$;
\item[(ii)] $\phi$ is quasi-periodic with respect to the period lattice
$\Lambda$: for every $\mu\in\Lambda$ there is a scalar series
$\chi_\mu(r)$ with $\phi(Z+\mu,r)=\chi_\mu(r)\,\phi(Z,r)$.
\end{enumerate}
The normalization of the multipliers in \cite[(5.49)]{Kr} and the
uniqueness statement of the lemma are not needed. Since $\phi\equiv1$
modulo $r$, each $\chi_\mu$ lies in $1+r\,\C[[r]]$, and
$\mu\mapsto\chi_\mu$ is a homomorphism.

\emph{The form of $\phi$.} Write $\Lambda=\mathbb Z^g+\Omega\mathbb Z^g$
with standard basis $e_i$. Choose a linear form $\ell$ with
coefficients in $r\,\C[[r]]$ and $\ell(e_i)=\log\chi_{e_i}$, and define
$p\in r\,\C^g[[r]]$ by
$-2\pi i\,p_j=\log\chi_{\Omega e_j}-\ell(\Omega e_j)$. By the
functional equation of $\theta$, the series
$e^{-\ell(Z)}\theta(Z)\phi(Z,r)$ has, for every $\mu\in\Lambda$, the same
multiplier as $\theta(Z+p)$. After the substitution $Z\mapsto Z-p$ its
multipliers are those of $\theta(Z)$, which do not involve $r$. So the
coefficient of each power of $r$ is a holomorphic function with the
multipliers of $\theta$, that is, a section of $\cO_A(\Th)$, and hence a
constant multiple of $\theta$. Therefore
\[
\phi(Z,r)=a(r)\,e^{\ell(Z)}\,\frac{\theta(Z+p)}{\theta(Z)},\qquad
a(0)=1 .
\]

\emph{The equation.} Insert this into \eqref{eq:wave}, multiply by
$\theta(Z+U)\theta(Z+V)/(a\,e^{\ell(Z+V)})$, and put $z=Z+V$. The result
is \eqref{eq:arc} with $b=e^{\ell(d)}$ and $t=r\,e^{-\ell(V)}$. Since
$t=r+O(r^2)$, this change of parameter is invertible.
\end{proof}

\begin{remark}\label{rem:krichever}
In \cite{Kr} the formal wave function is followed by commuting
difference operators, their spectral curve and the flows of the
Kadomtsev--Petviashvili hierarchy. Here these steps are replaced by
Theorems~\ref{thm:trisecant} and~\ref{thm:summand}. What is used from
\cite{Kr} is the global existence of the wave function, which rests on
the emptiness of the singular locus of \cite[Lemma~5.5]{Kr}. For flexes
and degenerate trisecants see the algebro-geometric approach of
Arbarello, Codogni and Pareschi \cite{ACP}, completed in \cite{MP,HJ}.
\end{remark}

\subsection{A single trisecant without the wave function}
In most cases the wave function can be avoided altogether. Debarre
constructed a formal family of trisecants order by order, by
computations with theta functions alone, under a condition on the
translates of $\Th$ \cite[Theorem~4.1]{D97}; he then concluded by the
criterion of Welters. Combining his construction with
Lemma~\ref{lem:arc} and Theorems~\ref{thm:trisecant} and~\ref{thm:summand}
gives a proof which uses neither \cite{Kr} nor \cite[Theorem~0.5]{We}.

\begin{theorem}\label{thm:debarre}
Suppose that $\mathsf K(x)$, $\mathsf K(y)$, $\mathsf K(w)$ are three distinct points on a line
in $|2\Th|$, and that
\[
\operatorname{codim}_A\bigcap_{p+q+r=0}\bigl(\Th+px+qy+rw\bigr)>2 ,
\]
the intersection being over integers $p,q,r$. This holds in particular
when $y-x$ and $w-x$ generate $A$ as an algebraic group. Then
hypothesis~(1) holds, and $(A,\Th)$ is the Jacobian of a smooth curve.
\end{theorem}

\begin{proof}
Let $\mathcal V$ be the closed subscheme of the points $\zeta\in A$ for which
the sections $k_{\zeta+x}$, $k_{\zeta+y}$, $k_{\zeta-w}$ span at most a
plane, defined by the $3\times3$ minors as in Lemma~\ref{lem:arc}. Its
image under multiplication by $2$ is the scheme $V_{a,b,-c}$ of
\cite{D97} for $(a,b,c)=(x,y,w)$. The proof of
\cite[Theorem~4.1]{D97}, through Lemmas~3.12, 4.3--4.5, 4.9 and 4.13
and the induction after (4.7) there, uses identities between theta
functions and the equivalence (4.7), taken from \cite[Lemma~1.8]{D92};
it appeals to the criterion of Welters only at the end. It shows that
$V_{a,b,-c}$ contains a formal curve through $-x-y$ whose first order
term $D_1$ is nonzero. Indeed $D_1=0$ in (4.7) would make $\mathsf K(u)=\mathsf K(v)$ in the notation
there, that is $x=-w$ or $y=-w$, which the distinctness of
$\mathsf K(x)$, $\mathsf K(y)$, $\mathsf K(w)$ excludes. Multiplication by
$2$ is \'etale, so $\mathcal V$ contains a formal curve with nonzero tangent
vector through a point $\zeta_0$ with $2\zeta_0=-x-y$. As in the proof of
Lemma~\ref{lem:arc}, the completed local ring of $\mathcal V$ at $\zeta_0$ is
then not Artinian, and some irreducible
component of $\mathcal V$ through $\zeta_0$ has positive dimension; let $\Gamma$
be an integral curve in it.

The three points $x$, $y$, $-w$ are distinct, since $\mathsf K(x)$,
$\mathsf K(y)$, $\mathsf K(w)$ are. For general $\zeta\in\Gamma$ the sections
$k_{\zeta+x}$, $k_{\zeta+y}$, $k_{\zeta-w}$ are pairwise
nonproportional: $k_{\zeta+x}$ and $k_{\zeta+y}$ are proportional only
if $x=y$ or $2\zeta=-x-y$, and similarly for the other pairs, while
$2\zeta$ is not constant on $\Gamma$. So condition~(a) of
Theorem~\ref{thm:trisecant} holds along $\Gamma$ with $\alpha=x$,
$\beta=y$, $\delta=-w$, and Theorems~\ref{thm:trisecant}
and~\ref{thm:summand} conclude.
\end{proof}

If the condition fails, let $L$ be the subgroup generated by $y-x$ and
$w-x$, and $B$ its Zariski closure, a proper algebraic subgroup of $A$.
Since $px+qy+rw=q(y-x)+r(w-x)$ when $p+q+r=0$, the intersection in the
theorem is the set of $z$ with $z+B\subset\Th$. It lies in $\Th$ and
contains no component of dimension $g-1$, since $\Th$ is not invariant
under $B\ne0$; so it has a component $Z$ of dimension $g-2$, with
$Z+B\subset\Th$. Only in this case does the proof of
Theorem~\ref{thm:single} need the wave function: when the differences
of the three points are torsion, or lie in a proper abelian subvariety
up to torsion, and a subvariety of codimension two of $A$ has all its
$B$-translates in one translate of $\Th$.

\section{Tannakian labels and exterior powers}\label{sec:tannaka}

Assume condition (4) of Theorem~\ref{thm:four}. Call the special
linear case type A and the symplectic case type C. All that is used
from the Tannakian side is the following statement. Let $\delta_\Th$ be
the intersection complex of $\Th$ and $P_{\rm ad}$ the perverse sheaf of
the adjoint representation.

\begin{proposition}[{\cite[Propositions~6.4, 7.4 and Lemma~9.1]{N}}]\label{prop:labels}
After enlarging the splitting model $X$, there are an integer $l$ and
conormal morphisms $y_i\colon X\to A$, with symmetric differentials
$M_i=dy_i/l$, as follows.
\begin{enumerate}
\item[(A)] Type A: $l=2N$, $1\le i\le2N$, $\sum_iM_i=0$ and
$\rank(M_i-M_j)\le2$. The sheets of $\delta_\Th$, counted with
multiplicity, correspond to the $N$-subsets $S$, the sheet $x_S$ having
$l\,x_S=\sum_{i\in S}y_i$ up to a constant; so $dx_S=D_S=\sum_{i\in S}M_i$.
Each element of $\Pi$ permutes the $y_i$ up to constants.
\item[(C)] Type C: $l=2$, $1\le i\le N$, $\rank M_i\le2$ and
$\rank(M_i\pm M_j)\le2$. Every sheet $x$ of $\delta_\Th$ has
$l\,x=\sum_{i\in I}\eps_iy_i$ up to a constant, for a subset $I$ and
signs $\eps_i$.
\end{enumerate}
\end{proposition}

The labels are the weights of the standard representation, written in
the coordinates of a maximal torus; $l$ clears their denominators. The
sheets of $\delta_\Th$ are those of every component of its
characteristic cycle with dominant Gauss map, with multiplicities; the
main sheets are those of the smooth locus of $\Th$. The bounds on the
ranks come from $\dim\operatorname{Supp}P_{\rm ad}\le2$
\cite[Proposition~6.4]{N}, since the differences $y_i-y_j$, respectively
the $y_i$ and $y_i\pm y_j$, are multiples of sheets of $P_{\rm ad}$, and a
sheet of a subvariety $Z$ has rank at most $\dim Z$. These statements
of \cite{N} carry no restriction on the dimension: the restriction
$g\ge5$ there enters only through a rigidity lemma which is not used
here \cite[Remark~9.3]{N}. Lemma~\ref{lem:descent} is used for
$p\le2\le g-1$. For $g\le5$ the conclusion is also a theorem of
Podelski \cite{Po}. In both types the point is to show that every label
has rank one (Sections~\ref{subsec:typeA}--\ref{subsec:typeC});
the conclusion is then the same removal argument
(Section~\ref{subsec:tannakaend}).

\subsection{Type A: uniqueness at full rank}\label{subsec:typeA}
Here $1\le i\le2N$, $\sum_iM_i=0$, $\rank(M_i-M_j)\le2$, and the
multiset of all sheets has one entry $D_S=\sum_{i\in S}M_i$ for each
$N$-subset $S$. An entry of rank $N$ occurs only once as a differential
on the model: a sheet over the singular locus has rank at most $g-3$,
the conormal variety of the smooth locus has multiplicity one in the
characteristic cycle of the intersection complex, and distinct main
sheets have distinct differentials. Uniqueness is needed only at full
rank. Thus every permutation in
\cite[Proposition~7.4, (A4)]{N} carries the subset of a main sheet to
the subset of its transform, and negation carries it to the
complement.

\subsection{Two exterior identities}
Put $C_i=\bigwedge^2M_i$. For a constant two-form $\alpha$ the
pullbacks $l^{-2}y_i^*\alpha$ represent $\alpha\circ C_i$. Their sum
over all indices is an invariant form, hence zero by
Lemma~\ref{lem:descent}(1). Their sum over the
subset of a main sheet $x$ is invariant under its stabilizer, by
uniqueness, hence equal to $x^*\beta$ for a constant two-form $\beta$,
by Lemma~\ref{lem:descent}(2). Continuation from $x$ to $-x$ preserves
$x^*\beta$ and negates the sum, by the first identity. Varying
$\alpha$ gives
\begin{equation}\label{eq:U5}
\sum_iC_i=0,\qquad\sum_{i\in S}C_i=0\quad(D_S\text{ of full rank}).
\end{equation}
Now sum $\bigwedge^3(M_i-M_j)=0$ over $j$ for fixed $i$. The mixed
terms vanish by $\sum_jM_j=0$ and $\sum_jC_j=0$, the terms quadratic in
$M_j$ being linear in $C_j$. Hence
\begin{equation}\label{eq:U6}
2N\,{\textstyle\bigwedge^3}M_i=\sum_j{\textstyle\bigwedge^3}M_j .
\end{equation}
\emph{The common third exterior power vanishes.} Otherwise all $M_i$
have the same image, the exterior cube of a subspace of dimension at
least three determining the subspace; a subset sum of full rank shows
that this image is $H$. For $N\ge4$, isomorphisms with the same third
exterior power are proportional by a cube root of unity, their ratio
preserving every three-plane and hence every line; the bound on the
rank of the differences then forces equality, against $\sum M_i=0$.
For $N=3$ all six maps have the same nonzero determinant. There are
more than two main sheets: otherwise $x^*\alpha$ would be invariant for
every constant two-form $\alpha$, which is impossible by
Lemma~\ref{lem:descent}(2) and full rank. Take two main triples which are
neither equal nor complementary; replacing one by its complement they
have two common elements. Subtracting \eqref{eq:U5} for them, the two
exchanged maps have the same second exterior power and the same
nonzero determinant, hence coincide by the formula for the adjugate.
This contradicts the distinctness of the two main differentials.

\begin{lemma}\label{lem:meetingplanes}
Let $P_1,\dots,P_r$ be planes in a vector space which pairwise meet in
a nonzero vector, and let $w_i\in\bigwedge^2P_i$ be nonzero. Then
$\dim\sum_iP_i\le1+\dim\operatorname{span}\{w_i\}$.
\end{lemma}

\begin{proof}
Lines in a projective space which pairwise meet either all pass
through one point or all lie in one plane. In the first case
$P_i=\C e+\C v_i$ for a common vector $e$, $w_i$ is a multiple of
$e\wedge v_i$, and $\dim\operatorname{span}\{w_i\}=\dim\sum_iP_i-1$.
In the second case all $P_i$ lie in a space $U$ of dimension three; if
they do not contain a common line, three of them have independent
normals in $U^*\cong\bigwedge^2U$, so the $w_i$ span a space of
dimension $3\ge\dim\sum_iP_i$.
\end{proof}

\emph{Rank two does not occur.} All $M_i$ now have rank at most two.
In a main subset $S$ let $r>0$ of them have rank two. Each of the
corresponding $C_i$ is a nonzero multiple of $w_iw_i^{\,t}$ for a
decomposable bivector $w_i$ representing its image plane. By
\eqref{eq:U5}, after absorbing square roots, the matrix
$\mathsf w=(w_i)$ of columns satisfies
$\mathsf w\mathsf w^{t}=0$. Its row space is totally isotropic, so
$\rank\mathsf w\le r/2$. The planes meet pairwise, since two disjoint
images of symmetric maps of rank two give a difference of rank four.
By Lemma~\ref{lem:meetingplanes} the sum of these planes has dimension
at most $1+\rank\mathsf w$. Moreover every image of rank one lies in each plane of
rank two, since otherwise a difference has rank three. Consequently
\[
N=\rank D_S\le1+\frac r2\le1+\frac N2<N .
\]
So every $M_i$ with $i\in S$ has rank one, and the same holds for the
complement of $S$.

\subsection{Type C}\label{subsec:typeC}
We have $N$ symmetric maps $M_i$ of rank at most two with
$\rank(M_i\pm M_j)\le2$, and a signed sum of full rank. In type C we use the adjoint representation.

\begin{lemma}\label{lem:typeCinv}
In type C, $\sum_i\bigwedge^2M_i=0$.
\end{lemma}

\begin{proof}
The roots of the symplectic group are $z_i^{\pm2}$ and
$z_i^{\pm1}z_j^{\pm1}$, $i<j$, in the coordinates $z_i$ of the standard
torus. By the proof of \cite[Proposition~7.4]{N} in type C and
\cite[Lemma~7.1]{N}, the sheets of the perverse sheaf of the adjoint
representation, counted with multiplicity, correspond to the weights of
the adjoint representation; up to constants, the sheets for the roots
have the differentials $\pm2M_i$ and $\pm M_i\pm M_j$, and those for the
$N$ zero weights are constant. The monodromy permutes these sheets.
For a constant two-form $\alpha$, the sum over all of them of the
pullbacks of $\alpha$ is therefore an invariant form, hence zero by
Lemma~\ref{lem:descent}(1). Write $Q(M)=\bigwedge^2M$, a quadratic map with
$Q(M+M')+Q(M-M')=2Q(M)+2Q(M')$. The long roots contribute
$\sum_i(Q(2M_i)+Q(-2M_i))=8\sum_iQ(M_i)$, and the short roots
\[
\sum_{i<j}\ \sum_{\epsilon,\delta=\pm1}Q(\epsilon M_i+\delta M_j)
=4(N-1)\sum_iQ(M_i).
\]
Hence $(4N+4)\sum_iQ(M_i)$ represents zero, and $\sum_i\bigwedge^2M_i=0$.
\end{proof}

If a label has rank two, the argument of type A, applied to all $N$
labels, whose images span $H$, gives the same contradiction. So all
labels have rank one.

\subsection{Conclusion}\label{subsec:tannakaend}
In type A every main sheet is a sum of $N$ of the $2N$ terms, and the
complementary sum is its negative. In type C it uses all $N$ terms
with signs. Removing one term from a sum of rank $N$ of $N$ terms of
rank one lowers the rank by one. The determinant formula, with the
opposite sheet for an unselected index in type A, gives \eqref{eq:U3}
for every $M_i$, and Proposition~\ref{prop:transfer} applies.

\section{Johnson labels and the quartic criterion}\label{sec:johnson}

We verify \eqref{eq:U3} under hypothesis (5), and under hypothesis (6)
when the first Hodge ideal is trivial or the singular locus is small.
The remaining cases of (6) are in Sections~\ref{sec:maximal}
and~\ref{sec:four}.

\subsection{Johnson graphs in dimension at least five}
We use the results
\cite[Proposition~11.2, Lemma~12.1 and Propositions~12.4, 13.8]{N},
which are stated for $N\ge4$. The centred labels have total zero, every
$N$-subset represents a main sheet, and all terms have rank at most
one. The same removal of a summand gives \eqref{eq:U3}. For $g=4$,
hypothesis (5) is treated in Sections~\ref{sec:four}
and~\ref{sec:fourJ}: either a singular point produces base points of
$\G$, or the configuration is excluded. In that case the signs are not
constructed by the method of this section.

\subsection{The quartic criterion}
For $g\ge5$ and $\dim\Sing\Th\le g-4$ we use the conclusion on the
restricted rank of \cite[Theorem~16.1]{N}, followed by
\cite[Proposition~23.1]{N}. The restricted rank is the rank on
$u^\perp$ of the quadratic tensor in the relation between fourth
derivatives \cite[(16.1)]{N}. The output of
\cite[Proposition~23.1]{N} is a curve in $A$ with nonconstant tangent
direction. A sheet of its conormal variety over a general hyperplane
parametrizes a point of the curve whose tangent lies in the
hyperplane, and its differential satisfies \eqref{eq:U3} with $l=1$.
The characterization of Jacobians by the Kadomtsev--Petviashvili
equation is not used. For $g=4$ the same argument applies whenever the
first Hodge ideal is trivial, by \cite[Theorem~16.3 and
Proposition~23.1]{N}; in this dimension the conclusion is also a theorem of Izadi
\cite{Iz2}. The example of restricted rank three in
\cite[Remark~16.2]{N} prevents the same bound for every quartic zero
in dimension four. The bound $\dim\Sing\Th\le g-3$ follows from the
normality of $\Th$ \cite[Theorem~1]{EL}. The case of equality is treated in
Section~\ref{sec:maximal}, without any assumption on a quartic zero,
and the remaining cases in dimension four in Section~\ref{sec:four}.

\part{Hypotheses which give base points}\label{part:base}

\section{Base points of second order theta functions}\label{sec:basecurve}

This section proves Theorem~\ref{thm:four}(7), and records a fact on
$\G$ used in Sections~\ref{sec:maximal} and~\ref{sec:four}.

\begin{lemma}\label{lem:independent}
The evaluation at the origin and the second derivatives at the origin
are linearly independent functionals on $H^0(A,\cO_A(2\Th))$. Hence
$\dim\G=2^g-1-g(g+1)/2$.
\end{lemma}

\begin{proof}
By the addition formula, $\theta(z+w)\theta(z-w)$ is, as a function of
$w$, a section of $\cO_A(2\Th)$ for every $z$, and these sections span
$H^0(A,\cO_A(2\Th))$. A relation
$c\,s(0)+\sum_{a,b}C_{ab}\,\partial_a\partial_bs(0)=0$ for all sections
$s$ gives, applied to these sections,
$c\,\theta(z)^2+2\sum_{a,b}C_{ab}(\theta\theta_{ab}-\theta_a\theta_b)(z)=0$.
On $\Th$ this reads $\sum_{a,b}C_{ab}\theta_a\theta_b=0$, a quadratic
relation on the image of the Gauss map, which is dense; so $C=0$ and
then $c=0$. All sections are even, so the vanishing to order four at
the origin is imposed by these $1+g(g+1)/2$ conditions; see also
\cite{vGvdG}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:four}{\rm(7)}]
Grushevsky and Shatsila prove \cite[Theorem~1]{GS} in two steps. From
an irreducible curve of base points they construct, on a
desingularization of $\Th$, a moving family of divisors whose Gauss
images are hyperplanes \cite[Lemma~7]{GS}, and from it a curve
$C\subset A$ and a subvariety $Z$ of dimension $g-2$ with
\[
\Th=Z+C
\]
\cite[Section~3, proof of Theorem~1]{GS}. Only then do they apply the
theorem of Schreieder. We stop before that step: by
Theorem~\ref{thm:summand}, $(A,\Th)$ is a Jacobian, and the tangent
direction of $C$ lies in $\cE$, which is therefore infinite.
\end{proof}

So (7) passes through hypothesis (1), and the signs are those of
Section~\ref{sec:summand}: for a point $c_i$ of $C$ with tangent in
$H$, a sheet has the sign $+1$ if it is the sum of $c_i$ and a point of
$Z$, and $-1$ otherwise. The first step of \cite{GS} does not use that
$(A,\Th)$ is a Jacobian.

\section{Maximal singular locus}\label{sec:maximal}

Under hypothesis (8) we find a surface of base points of $\G$, which
reduces (8) to (7).

Let $g\ge4$ and $\dim\Sing\Th=g-3$. Let $Z$ be the scheme of zeros of
the first Hodge ideal $I_1(\Th)$. We use \cite[Theorem~A,
Theorem~4.1 and Lemma~9.1]{MP} and \cite[Section~19.1]{N}: the scheme
$Z$ is integral, geometrically nondegenerate, symmetric, contained in
$\Sing\Th$, of dimension $g-3$; the sheaf $\cI_Z(\Th)$ has the generic
vanishing property; and $\cI_Z(2\Th)$ has no higher cohomology. These
statements do not use the classification of Chen \cite{Ch}, which
enters the proof of \cite[Theorem~G]{MP} for $g\ge6$.

\begin{theorem}\label{thm:maximal}
In this situation, with $P_z(x)=\theta(z+x)\theta(z-x)$,
\[
\G=\operatorname{span}\{P_z:\ z\in Z\},\qquad
\Bs(\G)_{\mathrm{red}}=V(Z)_{\mathrm{red}},\qquad
V(Z)=\{x:\ Z+x\subset\Th\} .
\]
The base locus has dimension two. In particular $\cE$ is infinite,
$(A,\Th)$ is a Jacobian, and the curve is hyperelliptic.
\end{theorem}

\begin{proof}
By the Hilbert polynomial of a geometrically nondegenerate subscheme
with the generic vanishing property \cite[Theorem~7.5]{JP},
\[
\chi(\cO_Z(2\Th))=\sum_{j=0}^{g-3}\binom gj,\qquad
h^0(\cI_Z(2\Th))=2^g-\sum_{j=0}^{g-3}\binom gj=1+\frac{g(g+1)}2 .
\]
By the addition formula, written in the basis of second order theta
functions, evaluation at $z$ corresponds to $P_z$ up to a nonzero
scalar under a nondegenerate pairing. Since $Z$ is reduced, the span
of the evaluations at the points of $Z$ has dimension
$2^g-h^0(\cI_Z(2\Th))=2^g-1-g(g+1)/2$. Each $P_z$ vanishes to order at
least four at the origin, both factors vanishing to order at least
two. The dimension found is exactly $\dim\G$: evaluation and the
second derivatives at the origin are independent on the sections of
$\cO_A(2\Th)$, by Lemma~\ref{lem:independent}.
This proves the first equality.

A point $x$ is a base point exactly when $\theta(z+x)\theta(z-x)=0$
for every $z\in Z$. Since $Z$ is irreducible, one factor vanishes on
all of $Z$, and since $Z$ and $\Th$ are symmetric the two possibilities
are the same. This is the second equality. The theta-dual $V(Z)$ has
dimension $g-1-\dim Z=2$, by the theta duality of Pareschi and Popa
for geometrically nondegenerate subschemes with the generic vanishing
property \cite{PP}, see \cite[Section~7]{JP}; it agrees with
$\{x:\ Z+x\subset\Th\}$ because $Z$ and $\Th$ are symmetric. By
Theorem~\ref{thm:four}(7), proved in Section~\ref{sec:basecurve},
$(A,\Th)$ is a Jacobian. On a Jacobian the
singular locus of the theta divisor has dimension $g-3$ only for a
hyperelliptic curve, by the theorems of Riemann and Martens
\cite[Chapter~IV, Section~5]{ACGH}.
\end{proof}

The classification of the subschemes of codimension three with the
generic vanishing property \cite{Ch} is not used in this proof; the
construction of Grushevsky and Shatsila is used instead.

\begin{remark}[The quartics]\label{rem:quartic-max}
The term of degree four of $P_z$ at the origin is
$\tfrac14\,(d^2\theta_z(x,x))^2$ in local coordinates. Hence, as sets,
\[
B_4=\bigcap_{z\in Z}\{[u]:\ d^2\theta_z(u,u)=0\} .
\]
\end{remark}

\section{Fourfolds: two bases of five sections}\label{sec:four}

In this section $g=4$ and $P_s(x)=\theta(s+x)\theta(s-x)$. Derivatives
of $P_s$ are taken in the parameter $s$, on the universal cover; the
multipliers in $x$ do not depend on $s$, and a change of the lift of
$s$ changes the jets by a triangular transformation. By Lemma~\ref{lem:independent},
\[
\dim\G=16-1-10=5 .
\]

\begin{theorem}\label{thm:fourbases}
Let $s\in\Sing\Th$.
\begin{enumerate}
\item If $2s\ne0$, then $P_s$ and the four derivatives $\partial_vP_s$,
for $v$ in a basis of $W$, form a basis of $\G$, and the surface
$(\Th-s)\cap(\Th+s)$ lies in $\Bs(\G)$.
\item If $2s=0$ and $0\ne u\in\ker d^2\theta_s$, then $P_s$ and the
four second derivatives $\partial_u\partial_vP_s$ form a basis of
$\G$. With $f(x)=\theta(s+x)$, up to the exponential of an affine
function, the surface $f=f_u=0$ lies in $\Bs(\G)$.
\end{enumerate}
In both cases $\cE$ is infinite by Theorem~\ref{thm:four}(7), and
$(A,\Th)$ is a Jacobian.
\end{theorem}

\begin{proof}
(1) Each derivative vanishes to order at least three in $x$ and is
even, so its order is at least four. Suppose $cP_s+\partial_vP_s=0$.
On the irreducible divisor $\Th-s$ the other factor is generically
nonzero, since $2s\ne0$ and $\Th$ has no translation stabilizer. Thus
$\theta_v$ vanishes on $\Th$, which forces $v=0$ by the dominance of
the Gauss map, and then $c=0$. Both factors vanish on the intersection
in question, so all five sections vanish there; the two divisors are
distinct and ample, and their intersection is nonempty of pure
dimension two.

(2) Translate by the point of order two and use the theta function
$f$ with characteristic, even or odd. The exponential correction
multiplies the product with parameter $s+t$ by a unit which depends
only on $t$; its first derivatives in $t$ at zero vanish for the
normalized product, so the second derivatives give the same span
together with $P_s$. Up to nonzero constants the sections are
\[
f^2,\qquad ff_{uv}-f_uf_v .
\]
Here $f=O(|x|^2)$, $f_u=O(|x|^2)$, $f_v=O(|x|)$ and $f_{uv}=O(|x|)$,
by the assumption on $u$. The products are even, so they belong to
$\G$. A linear relation restricts on $f=0$ to $f_uf_v=0$; by
irreducibility and dominance $v=0$. The common zeros are the points
with $f=f_u=0$, taking $v=u$. On $f=0$ the function $f_u$ is a
nonzero section of an ample line bundle, and its divisor has pure
dimension two.
\end{proof}

Theorem~\ref{thm:further}(9) follows, and
Theorem~\ref{thm:further}(8) is Theorem~\ref{thm:maximal}.

\subsection{The Hessian and the quartics}
At a singular point of order two with degenerate Hessian the kernel of
the Hessian has dimension exactly one. Indeed the expressions
$ff_{ab}-f_af_b$, indexed by a basis of $\Sym^2W$, are independent
modulo $f^2$, by restriction to $f=0$ and dominance; two independent
vectors in the kernel would give $4+4-1=7$ of them in $\G$. In
particular $f$ is even, an odd function having zero Hessian at the
origin.

The quartic zeros can be described directly. Write $\mathsf H=d^2f_0$
and $\mathsf q(w)=\mathsf H(w,w)$ in the translated coordinates. In
case (2) put $\mathsf r(w)=d^4f_0(u,w,w,w)$. On $\mathsf q=0$ the term
of degree four of $ff_{uv}-f_uf_v$ is
$-\mathsf r(w)\mathsf H(v,w)/6$, and $f^2$ gives $\mathsf q^2/4$.
Hence, as sets,
\[
B_4=V(\mathsf q,\mathsf r)\cup\PP(\ker\mathsf H) .
\]
The vertex $[u]$ lies in $V(\mathsf q,\mathsf r)$ exactly when
$d^4f_0(u,u,u,u)=0$. Both cases occur.

\begin{corollary}\label{cor:vertex}
In case~(2) of Theorem~\ref{thm:fourbases}, $(A,\Th)$ is the Jacobian
of a curve $C$ of genus four.
\begin{enumerate}
\item If $C$ is not hyperelliptic, then $d^4f_0(u,u,u,u)\ne0$ and
$B_4=V(\mathsf q,\mathsf r)\sqcup\{[u]\}$; the vertex is an isolated point
of $B_4$.
\item If $C$ is hyperelliptic, then $d^4f_0(u,u,u,u)=0$.
\end{enumerate}
\end{corollary}

\begin{proof}
The first statement is Theorem~\ref{thm:fourbases}. (1) Here $s$ is the
unique singular point of $\Th$, and $C$ has a vanishing theta-null. By
\cite[Corollary~3.6]{CGS}, near $s$ the theta function is, in suitable
local coordinates $x_1,\dots,x_4$, equal to
$x_1^2+x_2^2+x_3^2+x_4^4$, and by a result of Smith and Varley recalled
in \cite[Remark~3.7]{CGS} the coordinates can be chosen odd under
$z\mapsto-z$. The function $f$ differs from this by a unit $e$. As the
coordinates are odd, $x_l(tu)=t\,dx_l(u)+O(t^3)$. The vector $u$ spans the
kernel of the Hessian, so $dx_l(u)=0$ for $l\le3$ and $dx_4(u)=a\ne0$.
Hence $f(tu)=e(0)a^4t^4+O(t^5)$, and $d^4f_0(u,u,u,u)=24\,e(0)a^4\ne0$.

(2) Here $\Sing\Th$ is a smooth curve, a translate of $C$, which
passes through $s$ and is stable under $z\mapsto-z$; so it has a
parametrization $z(t)=tv+t^3w+O(t^5)$ with $v\ne0$. Since $f$ and $df$
vanish on it, $\mathsf H(v,\cdot)=0$, so $v$ spans $\ker\mathsf H=\C u$,
say $v=u$. Then $f(tu)=f(z(t)-t^3w+\dots)=O(t^6)$, because $f$ and $df$
vanish at $z(t)$; so $d^4f_0(u,u,u,u)=0$.
\end{proof} In case (1), with $f(x)=\theta(s+x)$ and
$\mathsf t(w)=d^3f_0(w,w,w)$, the term of degree four of
$\partial_vP_s$ on $\mathsf q=0$ is $-\mathsf t(w)\mathsf H(v,w)/3$,
and $B_4=V(\mathsf q,\mathsf t)\cup\PP(\ker\mathsf H)$.

\subsection{The quartic criterion in dimension four}
Let $B_4\ne\varnothing$. Theorem~\ref{thm:fourbases} treats every
fourfold with a singular point of either kind. Otherwise $\Th$ is
smooth or has only ordinary double points at points of order two.
Then the first Hodge ideal \cite{MuPo} is trivial: by
\cite[Section~16.1]{N}, which uses the criterion of Saito
\cite[Corollary~1]{Sa}, it is trivial when the Hessian has rank at
least four at every singular point, as at an ordinary double point in
four variables. Now the part of \cite[Theorem~16.3 and Proposition~23.1]{N}
concerning the restricted rank, and Proposition~\ref{prop:transfer},
apply. No assumption that the given direction has restricted rank at
most one is needed in the degenerate case.

\section{Fourfolds: the remaining Johnson configuration}\label{sec:fourJ}

This section completes hypothesis (5) for $g=4$, with or without a
complementation character.

Assume that the difference graph is $J(6,3)$. Its twenty vertices
label the sheets by triples, and the monodromy preserves the graph. By
\cite[Lemma~10.1]{N} it acts by permutations of the six indices and
possibly complementation. If Theorem~\ref{thm:fourbases} applies,
$\cE$ is infinite. In the remaining case every singular point is an
ordinary double point at a point of order two.

\emph{The number of double points.} If there are $k$ of them, with
$k=0$ allowed, blowing
them up resolves the Gauss map, the ideal of the gradient at such a
point being the maximal ideal. On the resulting threefold the line
bundle of the Gauss map has class $\pi^*\Th-\sum E_j$, where the $E_j$
are disjoint smooth quadric surfaces with normal bundle
$\cO(-1,-1)$, and the mixed intersections with the pullback vanish.
Thus $20=4!-2k$, and $k=2$; compare \cite[Section~4]{CGS}.

This is the hypothesis of two double points used from Step~1 on in
\cite[Appendix~A]{N}. Steps~1--8 there assume: $g=4$, $\Th$ symmetric,
the Gauss map of degree $20$, the monodromy contained in
$\mathfrak S_6\times\langle c\rangle$ for a labelling of the sheets by
triples \cite[Section~10.3]{N}, and $\Sing\Th$ consisting of exactly
two ordinary double points at points of order two. All of these hold
here; the opening of that appendix, which derives them with the help of
\cite{CGS}, is replaced by Theorem~\ref{thm:fourbases} and the count
above. The obstruction uses the action of the whole
group $\mathfrak S_6\times\langle c\rangle$, not the absence of
complementation. Every element which carries a triple $S$ to its
complement has only cycles of even length on the triples: an odd
power fixing a triple $T$ would give $|T\cap S|=|T\cap S^c|$, which is
impossible. At a double point a power of the inertia has this
property by Step~4, Steps~1--2 exclude contracted divisors, and
Steps~5--8 conclude. So the case left by Section~\ref{sec:four} does
not occur.

\section{Proofs of Theorems~\ref{thm:summand-intro}, \ref{thm:four} and~\ref{thm:further}}\label{sec:proofs}

\begin{proof}[Proof of Theorem~\ref{thm:summand-intro}]
Condition (1) is Theorem~\ref{thm:summand}. Conditions (2) and (3) are
reduced to it by Theorems~\ref{thm:minimal} and~\ref{thm:single}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:four}]
For (4) combine Section~\ref{sec:tannaka} and
Proposition~\ref{prop:transfer}. For (5) use Section~\ref{sec:johnson}
in dimension at least five and Sections~\ref{sec:four}
and~\ref{sec:fourJ} in dimension four; after Theorem~\ref{thm:main},
the number $\binom{2N}{N}>2^N$ of sheets rules out a hyperelliptic
curve, by Section~\ref{sec:jacobians}. For (6), the case of restricted
rank one is in Section~\ref{sec:johnson}, the case of a maximal
singular locus in Section~\ref{sec:maximal}, and the remaining
fourfolds in Section~\ref{sec:four}. Section~\ref{sec:basecurve} gives
(7).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:further}]
Conditions (8) and (9) are Theorems~\ref{thm:maximal}
and~\ref{thm:fourbases}. Whenever a surface of base points is
obtained, an integral curve on it suffices for (7).
\end{proof}

\part{Signed projections}\label{part:planes}

\section{Signed projections and summands of the theta divisor}\label{sec:projections}

In Part~\ref{part:principle} a single direction was tested against all
sheets at once. Here a signed sum is tested against one sheet only. The
test asks that, after division by an integer, the signed sum be a
projection with respect to the differential of that sheet. It produces
a decomposition $\Th=S+T$. In rank one it characterizes Jacobians and
recovers the canonical curve, and on Jacobians we determine the
signed sums $L_\eps$ and the images of all signed projections
(Section~\ref{sec:arithmetic}). In dimension five, signed projections
of least rank two give intermediate Jacobians of smooth cubic threefolds
and their Fano surfaces (Sections~\ref{sec:surfaces}
and~\ref{sec:cubic}). The two tests use the same signed sums but
different conditions: the direction criterion tests all sheets against
one direction, a signed projection tests one sheet.

Throughout this part $X$ is a smooth projective connected Galois
splitting model over $\PP(W^*)$ with group $\Pi$, enlarged whenever
needed; the main sheets and the other maps below are morphisms
$X\to A$. A \emph{sign vector} $\eps$ assigns $\pm1$ to every main
sheet, and $\Pi$ acts on sign vectors. All ranks are taken at a general
point of $X$.

\subsection{The test}
\begin{definition}\label{def:projection}
Let $1\le r\le N/2$. A \emph{signed projection of rank $r$} is a triple
$(\eps,x,m)$ of a sign vector, a main sheet and a positive integer such
that
\begin{equation}\label{eq:projection}
\rank L_\eps=r,\qquad \rank(m\,D_x-L_\eps)=N-r .
\end{equation}
Let $\rho=\rho(A,\Th)$ be the least $r$ for which a signed projection
of rank $r$ exists, with $\rho=\infty$ if there is none. Let
$\mathcal G_r\subset\operatorname{Gr}(r,W)$ be the closure of the set
of the images $\im L_\eps$, for all signed projections of rank $r$ and
general points of $X$, and $\mathcal G_{r,m}$ the same with the
multiplier $m$ fixed.
\end{definition}

The name is explained by the following reformulation.

\begin{lemma}\label{lem:projection}
Condition \eqref{eq:projection} holds if and only if the endomorphism
$E=L_\eps\,(mD_x)^{-1}$ of $H$ is an idempotent of rank $r$. In that
case $m=\tr(L_\eps D_x^{-1})/r$, and $H=\im L_\eps\oplus\im(mD_x-L_\eps)$.
\end{lemma}

In particular $m$ is determined by $\eps$ and $x$, so at a general fibre
only finitely many triples $(\eps,x,m)$ need to be tested.

\begin{proof}
The maps $E$ and $1-E=(mD_x-L_\eps)(mD_x)^{-1}$ have the same images as
$L_\eps$ and $mD_x-L_\eps$. Their images span $H$, since $E+(1-E)=1$. If
the ranks are $r$ and $N-r$, the images are complementary, and then $E$
is the projection onto the first along the second. The converse and the
trace are clear.
\end{proof}

\subsection{A decomposition of the theta divisor}
\begin{lemma}\label{lem:split}
Let $(\eps,x,m)$ be a signed projection of rank $r$. Then
\[
\Th=S+T
\]
for irreducible subvarieties $S,T\subset A$ of dimensions $r$ and
$N-r$, and the planes $\im L_\eps$ at general points of $X$ are
translated tangent spaces of $S$.
\end{lemma}

\begin{proof}
Multiplication by $m$ is an isogeny. After passing to a finite cover of
$X$ we may choose a morphism $s\colon X\to A$ with
$ms=\sum_y\eps_y\,y$, and put $t=x-s$. Then
\[
ds=\tfrac1m L_\eps,\qquad dt=\tfrac1m\,(mD_x-L_\eps),
\]
of ranks $r$ and $N-r$. So the images $S$ of $s$ and $T$ of $t$ are
irreducible of dimensions $r$ and $N-r$. Since $x=s+t$ and $x$
dominates $\Th$, we have $\Th\subset S+T$. The right side is irreducible
of dimension at most $N$, hence equal to $\Th$. The image of $ds$ is the
tangent space of $S$.
\end{proof}

\subsection{Rank one}
\begin{theorem}\label{thm:rankone}
Let $g\ge4$. Then $\rho=1$ if and only if $(A,\Th)$ is a Jacobian. In
this case $\mathcal G_1$ is the canonical image of the curve, and it is
contained in the closure of $\cE$.
\end{theorem}

\begin{proof}
If $\rho=1$, Lemma~\ref{lem:split} gives $\Th=C+Y$ with $C$ a curve.
By Theorem~\ref{thm:summand}, $C$ is smooth, $(A,\Th)$ is its
Jacobian, and $C$ is an Abel curve up to translation. Hence the lines
$\im L_\eps$, which are tangent lines of $C$, lie on the canonical
image.

Conversely let $(A,\Th)$ be a Jacobian, and use the description of
Section~\ref{sec:jacobians}. In the nonhyperelliptic case, with the
signs given by membership of the index $i$,
$L_\eps=2\binom{2N-2}{N-1}M_i$; take $m=2\binom{2N-2}{N-1}$ and a sheet
$x$ whose subset contains $i$. Then $mD_x-L_\eps=m(D_x-M_i)$ is a sum of
$N-1$ terms of rank one with independent images, of rank $N-1$. In the
hyperelliptic case take $\eps_e=e_i$, $m=2^N$ and a sheet with
$e_i=1$. As $[u]$ runs through the canonical image, these lines are
dense in it.
\end{proof}

Theorem~\ref{thm:rankone} is a tenth characterization of Jacobians, of
a different kind from those of Theorems~\ref{thm:summand-intro}--\ref{thm:further}: only one sheet
is tested, and the test is a condition on two ranks. The passage to
$\cE$ goes through Theorem~\ref{thm:summand}, which then gives the
signed trace for all sheets.

\section{Signed projections on Jacobians}\label{sec:arithmetic}

We determine the signed sums $L_\eps$, their images and the summands of
all signed projections on a Jacobian; different sign vectors may give
the same $L_\eps$, and we do not list the sign vectors. We deduce a
congruence for the multipliers; in genus five those of rank two have
$m\equiv0\pmod4$, which is used for Theorem~\ref{thm:planes}(2). We
use the description of Section~\ref{sec:jacobians}. On the Jacobian of
a nonhyperelliptic curve the main sheets correspond to the $N$-subsets
$I$ of the $2N$ points of a general canonical hyperplane section,
$D_I=\sum_{i\in I}M_i$ with $M_i=dp_i$ of rank one, and
$\sum_iM_i=0$; the monodromy acts on the $2N$ points as the full
symmetric group, and any $N$ of them are linearly independent, as in
Section~\ref{sec:rep}.

The following lemma is linear algebra; the hypothesis on all
permutations is supplied by the monodromy.

\begin{lemma}\label{lem:sparse}
Let $M_1,\dots,M_{2N}$ be symmetric maps of rank one with
$\sum_iM_i=0$, whose images are such that any $N$ of them are linearly
independent. Let $1\le r\le N-1$ and $a\in\C^{2N}$. If
$\rank\sum_ia_{\pi(i)}M_i\le r$ for every permutation $\pi$, then at
least $2N-r$ of the numbers $a_i$ are equal.
\end{lemma}

\begin{proof}
Work in the commutative algebra $\bigoplus_k\bigwedge^kH\otimes\bigwedge^kH$,
with the product given by the wedge product in both factors. For $M$ of
the first degree, $M^k=k!\bigwedge^kM$, and a map of rank one squares to
zero. Hence $(M_1+\dots+M_k)^k=k!\,M_1\cdots M_k$, that is,
$M_1\cdots M_k=\bigwedge^k(M_1+\dots+M_k)$, which is nonzero for
$k\le N$. Put $k=r+1$; the hypothesis says
$(\sum_ia_{\pi(i)}M_i)^k=0$ for all $\pi$.

Let $(i_1,j_1),\dots,(i_k,j_k)$ be disjoint pairs of positions, and sum
$(\sum_ia_{\pi\sigma(i)}M_i)^k$ with the sign of $\sigma$ over the $2^k$
permutations $\sigma$ generated by the transpositions $(i_h\,j_h)$. The
result is odd under each of these transpositions and of degree $k$ in
$a$, and comparing coefficients gives
\[
k!\prod_{h=1}^k\bigl(a_{\pi(i_h)}-a_{\pi(j_h)}\bigr)\cdot
\prod_{h=1}^k(M_{i_h}-M_{j_h})=0 .
\]
Suppose that some $k$ disjoint pairs of positions carry unequal
entries of $a$. Any $k$ disjoint pairs can be moved to these by a
permutation $\pi$, so $\prod_h(M_{i_h}-M_{j_h})=0$ for all choices of
disjoint pairs. Take $i_h=h$ and sum over all ordered $k$-tuples of
distinct $j_1,\dots,j_k\in\{k+1,\dots,2N\}$. A term in which the factors
$-M_{j_h}$ are taken for $h$ in a set of $l$ elements contributes
$(-\sum_{j>k}M_j)^l=(\sum_{h\le k}M_h)^l$ times the product of the other
$M_h$, times $(2N-k-l)!/(2N-2k)!$ for the unused indices; since squares
vanish, this is $l!\,(2N-k-l)!/(2N-2k)!\cdot M_1\cdots M_k$. The sum is
a positive multiple of $M_1\cdots M_k\ne0$, a contradiction.

So among any $k$ disjoint pairs some pair has equal entries. Suppose
that at most $2N-k$ of the $a_i$ are equal. Sort the entries so that
equal ones are consecutive, and pair the positions $l$ and $l+N$. A
pair has equal entries only inside a class of more than $N$ equal
entries, and there are at most $N-k$ such pairs; so at least $k$ of the
$N$ pairs have unequal entries, a contradiction.
\end{proof}

On a nonhyperelliptic Jacobian the hypothesis holds as soon as
$\sum_ia_iM_i$ has rank at most $r$ at a general point of $X$: the
monodromy permutes the $M_i$ as the full symmetric group and carries
this identity to $\sum_ia_iM_{\pi(i)}$. For a single coefficient vector
at a single point the conclusion fails; the symmetry is essential.
On Jacobians the conclusion of the lemma also follows from the rank
formula of \cite[Theorem~16.2]{N2}, which computes the generic rank of
$\sum_ic_iM_i$ for all constant $c$; the lemma isolates the linear
algebra under a hypothesis on permutations.

\begin{theorem}[Secant planes]\label{thm:secant}
Let $(A,\Th)$ be the Jacobian of a curve $C$ of genus $g\ge4$, and
$1\le r\le N/2$.
\begin{enumerate}
\item For every signed projection $(\eps,x,m)$ of rank $r$ there is a
set $R$ of $r$ positions with $L_\eps=m\sum_{i\in R}\pm M_i$, the signs
being those of the sheet $x$ (for subsets: $R\subset I$ with the sign
$+$, or $R$ disjoint from $I$ with the sign $-$, where $x=I$).
Hence $\im L_\eps$ is spanned by $r$ points of the canonical image, and
the summand $S$ of Lemma~\ref{lem:split} is a translate of $W_r(C)$ or
of $-W_r(C)$.
\item Conversely, for every set $R$ of $r$ positions there is such a
signed projection, with $m=2\binom{2N-r-1}{N-r}$ in the
nonhyperelliptic and $m=2^{N-r+1}$ in the hyperelliptic case.
\end{enumerate}
In particular $\mathcal G_r$ is the closure of the family of
$(r-1)$-planes spanned by $r$ general points of the canonical image.
\end{theorem}

\begin{proof}
(1) Nonhyperelliptic case. Write $L_\eps=\sum_ia_iM_i$ with
$a_i=\sum_{I\ni i}\eps_I$, and let $x=I_0$, so that
$mD_x-L_\eps=\sum_ib_iM_i$ with $b=m\mathbf 1_{I_0}-a$. By
Lemma~\ref{lem:sparse}, applied to $a$ with rank $r$ and to $b$ with
rank $N-r$ (the hypothesis on permutations holds by the remark after
the lemma), there are $\alpha,\beta$ such that $a-\alpha\mathbf 1$ and
$b-\beta\mathbf 1$ are supported on at most $r$ and $N-r$ positions.
Their sum $m\mathbf 1_{I_0}-(\alpha+\beta)\mathbf 1$ is then supported
on at most $N$ positions, which forces $\alpha+\beta=0$ or $m$; its
support is $I_0$ or its complement, of $N$ elements, with all entries
$m$ or all $-m$. So the two supports are disjoint of sizes $r$ and
$N-r$, and $a-\alpha\mathbf 1=\pm m\mathbf 1_R$ with $R\subset I_0$,
respectively $R$ in the complement. Since $\sum_iM_i=0$,
$L_\eps=\pm m\sum_{i\in R}M_i$.

Hyperelliptic case. Here $L_\eps=\sum_ia_iM_i$ with
$a_i=\sum_e\eps_ee_i$, the images of the $M_i$ form a basis of $H$,
and the rank of $\sum_ic_iM_i$ is the number of nonzero $c_i$. Let $x$
correspond to $e$. Then $a$ has $r$ nonzero entries, and
$mD_x-L_\eps=\sum_i(me_i-a_i)M_i$ is nonzero at the other $N-r$
positions, hence zero at the first $r$; so $a_i=me_i$ there.

In both cases $ds=L_\eps/m$ in the proof of Lemma~\ref{lem:split} is
the differential of $\sum_{i\in R}\pm p_i$, so $s$ differs from this
sum by a constant, and $S$ is a translate of $\pm W_r(C)$.

(2) In the nonhyperelliptic case let $\eps_I=+1$ if $R\subset I$ and
$-1$ otherwise. Then $L_\eps=2\sum_{I\supset R}D_I$, as
$\sum_ID_I=0$. In $\sum_{I\supset R}D_I$ the coefficient of $M_i$ is
$\binom{2N-r}{N-r}$ for $i\in R$ and $\binom{2N-r-1}{N-r-1}$ otherwise,
and with $\sum_iM_i=0$ this gives
$L_\eps=2\binom{2N-r-1}{N-r}\sum_{i\in R}M_i$. For a sheet
$I_0\supset R$, $mD_{I_0}-L_\eps=m\sum_{i\in I_0\setminus R}M_i$ has rank
$N-r$. In the hyperelliptic case let $\eps_e=+1$ if $e_i=1$ for all
$i\in R$ and $-1$ otherwise; then $L_\eps=2^{N-r+1}\sum_{i\in R}M_i$,
and a sheet with $e_i=1$ on $R$ gives rank $N-r$. Finally, $r$ general
points of the canonical image lie on a general hyperplane.
\end{proof}

\begin{remark}\label{rem:kraemer}
Kr\"amer has classified the decompositions of the theta divisor of a
Jacobian: up to translation they are $W_r(C)+W_{N-r}(C)$ and their
negatives \cite[Theorem~1.1]{Kra}. With Lemma~\ref{lem:split}, this
gives the statement on the summand in Theorem~\ref{thm:secant}(1), and
the inclusion of $\mathcal G_r$ in the closure of the secant planes.
What Theorem~\ref{thm:secant} adds is the explicit form
$L_\eps=m\sum_{i\in R}\pm M_i$ of the signed sum, the realization of
every general secant plane, and the arithmetic of the multipliers
below; its proof uses no classification of summands. Conversely, for an
arbitrary decomposition $\Th=S+T$, the differentials $2m\,ds$ and
$2m\,dt$ are integral combinations of the main differentials
\cite[Theorem~11.2]{N2}; applying Lemma~\ref{lem:sparse} to both, as
in the proof above, should give a proof of Kr\"amer's classification on
Jacobians by differentials. We do not pursue this here.
\end{remark}

For $r=1$ this is Theorem~\ref{thm:rankone}. The multipliers satisfy a
congruence, which in genus five separates Jacobians from cubic
threefolds (Theorem~\ref{thm:planes}(2)).

\begin{corollary}\label{cor:mod4}
On the Jacobian of a curve of genus $g=N+1\ge4$ let $(\eps,x,m)$ be a
signed projection of rank $r\le N/2$. In the hyperelliptic case
$4\mid m$. In the nonhyperelliptic case $m$ is even and $2N\mid rm$. In
particular, for $g=5$ and $r=2$, always $m\equiv0\pmod4$.
\end{corollary}

\begin{proof}
In the hyperelliptic case, for $i\ne j$, $e_i-e_j$ is $\pm2$ for exactly
$2^{N-1}$ choices of $e$ and $0$ otherwise, so $a_i\equiv a_j\pmod4$
as $N\ge2$. By Theorem~\ref{thm:secant}, $a$ has entries $\pm m$ at $r$
positions and $0$ at the others; so $4\mid m$. In the nonhyperelliptic
case each $a_i$ is a sum of $\binom{2N-1}{N-1}$ signs, so all $a_i$ have
the same parity, and $\sum_ia_i=N\sum_I\eps_I$ with $\sum_I\eps_I$ a
sum of $\binom{2N}N$ signs, an even number; so $2N\mid\sum_ia_i$. By
Theorem~\ref{thm:secant}, $a=\alpha\mathbf 1\pm m\mathbf 1_R$ with an
integer $\alpha$ and $|R|=r$. Hence $m$ is even and
$\sum_ia_i=2N\alpha\pm rm$, so $2N\mid rm$.
\end{proof}

\section{Surface summands in dimension five}\label{sec:surfaces}

In rank two and dimension five, Lemma~\ref{lem:split} gives a
decomposition of $\Th$ into two surfaces. We show that the cubic
threefold can then be read off from the tangent planes of one summand,
as the canonical curve is read off from $\cE$.

\begin{theorem}\label{thm:surfaces}
Let $g=5$ and $\Th=S+T$ with irreducible surfaces $S$ and $T$. Then
either $\Th$ has a curve summand, and $(A,\Th)$ is a Jacobian by
Theorem~\ref{thm:summand}, or there is a point $e$ with the following
properties.
\begin{enumerate}
\item $T$ is a translate of $-S$, and $\Th=e+S-S$.
\item The projectivized tangent cone $V\subset\PP(W)$ of $\Th$ at $e$
is a smooth cubic threefold, the closure of the union of the lines
$\PP(T_sS)$, $s\in S$ smooth.
\item The map $s\mapsto\PP(T_sS)$ is birational from $S$ onto the Fano
surface $F(V)$ of lines of $V$.
\item $(A,\Th)$ is isomorphic to the intermediate Jacobian $J(V)$.
\end{enumerate}
\end{theorem}

The alternative and statement (1) are in \cite[Theorem~10.2]{N2}, where
the identification with $J(V)$ is obtained from the classification of
Casalaina-Martin \cite[Corollary~2.2.4]{CM}. Here the cubic threefold
is constructed from the tangent planes; of \cite{CM} only the bound on
the multiplicity \cite[Theorem~3]{CM} is used.

\subsection{What is used from \texorpdfstring{\cite{N2}}{[N2]}}
Assume that $\Th$ has no curve summand. We use four facts.
\begin{enumerate}
\item[(N1)] $T=-S+e$ for a point $e$ \cite[Theorem~10.2 and
Section~13]{N2}, so that $\Th=e+S-S$.
\item[(N2)] The addition map $S\times T\to\Th$ has degree $\binom42=6$
\cite[Proposition~11.1]{N2}. For a general main sheet $x$ over $H$
write its six presentations as $x=s_i+t_i$, and put $P_i=T_{s_i}S$,
$Q_i=T_{t_i}T$; then $P_i\oplus Q_i=H$.
\item[(N3)] The lines $\PP(P_i)$ are pairwise skew, the lines
$\PP(Q_i)$ are pairwise skew, and $\PP(P_i)$ meets $\PP(Q_j)$ exactly
when $i\ne j$ \cite[Lemma~12.1]{N2}. Every plane of $H$ other than
these twelve meets, for some $i$, neither $P_i$ nor $Q_i$
\cite[Lemma~12.2]{N2}.
\item[(N4)] No nonzero quadratic form on $W$ vanishes on all the planes
$T_sS$ \cite[Section~14]{N2}.
\end{enumerate}
These facts are proved in \cite{N2} with differentials, the degree of
the addition map and, to exclude a curve summand, the theorem of
Schreieder, which is Theorem~\ref{thm:summand} here. The classification
of Casalaina-Martin \cite[Corollary~2.2.4]{CM} enters \cite{N2} only
after them, and neither \cite{N} nor \cite{N2} uses the present paper,
so there is no circularity.
Since $T=-S+e$, each $Q_i$ is also a tangent plane of $S$, at
$e-t_i$. For a smooth point $s$ of $S$ the surface $e+S-s$ lies in
$\Th$, passes through $e$ and has the tangent plane $T_sS$ there, so
the tangent cone of $\Th$ at $e$ contains every plane $T_sS$. By (N4)
it is neither a hyperplane nor a quadric; so $\operatorname{mult}_e\Th\ge3$,
and $\operatorname{mult}_e\Th=3$ by \cite[Theorem~3]{CM}. Thus $V$ is a
cubic hypersurface in $\PP(W)=\PP^4$, a priori reducible or nonreduced.

Let $\Lambda\subset\operatorname{Gr}(2,W)$ be the closure of the set of
the planes $T_sS$, and for a hyperplane $H$ let $\Lambda_H$ be the set
of planes of $\Lambda$ contained in $H$. Planes of $W$ are identified
with lines of $\PP(W)$.

\subsection{The tangent cone is swept out by the tangent planes}
\begin{lemma}\label{lem:Vunion}
$\Lambda$ is an irreducible surface, and $V$ is a reduced irreducible
cubic hypersurface, the closure of the union of the lines of $\Lambda$.
\end{lemma}

\begin{proof}
$\Lambda$ is irreducible as the closure of an image of $S$. By (N2) a
general hyperplane contains twelve planes of $\Lambda$. The hyperplanes
containing a given plane form a $\PP^2$; so if $\dim\Lambda\le1$, a
general hyperplane contains no plane of $\Lambda$. Hence
$\dim\Lambda=2$. The closure $V_\Lambda$ of the union of the lines of
$\Lambda$ is irreducible. If it were a surface, it would be a plane,
since a surface containing a two-dimensional family of lines is a
plane; then all $T_sS$ would lie in one three-dimensional subspace,
against (N4). So $V_\Lambda$ is an irreducible threefold contained in
$V$. If $V_\Lambda\ne V$ as divisors, $V_\Lambda$ has degree at most
two, and its equation, squared if it is linear, is a nonzero quadratic
form vanishing on all $T_sS$, against (N4).
\end{proof}

\subsection{A general hyperplane section is smooth}
Let $\Sigma=V\cap\PP(H)$ for a general hyperplane $H$. By Bertini's theorem
$\Sigma$ is an irreducible cubic surface, and $\Sing \Sigma=\Sing V\cap\PP(H)$.

We make precise what ``general'' means. The incidence
$\{(\ell,H):\ell\in\Lambda,\ \ell\subset H\}$ is irreducible of
dimension four and maps onto the space $\PP(W^*)$ of hyperplanes.
Likewise let $\mathcal U\subset S\times S$ be the open set of pairs of
smooth points with $T_sS\cap T_{s'}S=0$, and
$\delta\colon\mathcal U\to\PP(W^*)$, $(s,s')\mapsto T_sS+T_{s'}S$;
it is dominant by (N2), between varieties of dimension four, hence
generically finite. Consequently, for any dense open subsets
$\Lambda^\circ\subset\Lambda$ and $\mathcal U^\circ\subset\mathcal U$
fixed in advance there is a dense open set of hyperplanes $H$ for which
every plane of $\Lambda_H$ lies in $\Lambda^\circ$ and
$\delta^{-1}(H)\subset\mathcal U^\circ$: the complements have
incidences, respectively images, of dimension at most three. Below we
impose finitely many such open conditions: that a plane of $\Lambda$ is
a tangent plane $T_sS$ at a point where $s\mapsto T_sS$ is unramified,
that the addition map is \'etale at $(s,e-s')$, and that $s+e-s'$ is a
main sheet with the six presentations of (N2) and the incidences of
(N3). In particular, by (N2) and (N3), $\Lambda_H$ contains twelve
lines $\PP(P_i)$, $\PP(Q_i)$ with the incidences of a double six.

\begin{lemma}\label{lem:Xsmooth}
For a general hyperplane $H$ the cubic surface $\Sigma$ is smooth.
\end{lemma}

\begin{proof}
Suppose first that $\Sigma$ is not normal. Then $\Sigma$ is singular along a line
$L$ \cite[Theorem~9.2.1]{Do}. In coordinates with $L=\{x=y=0\}$ its equation is
$zq_1(x,y)+wq_2(x,y)+r(x,y)$, with binary forms $q_1,q_2$ of degree two
and $r$ of degree three. A line disjoint from $L$ has the form
$\{z=ax+by,\ w=cx+dy\}$, and it lies on $\Sigma$ when
$(ax+by)q_1+(cx+dy)q_2+r=0$. Two such lines give $l_1q_1+l_2q_2=0$ with
linear forms $(l_1,l_2)\ne0$. This is impossible if $q_1$ and $q_2$ are
coprime; otherwise a common factor of $q_1,q_2$ divides $r$, and $\Sigma$ is
reducible. So at most one line of $\Sigma$ misses $L$. Then $L$ is none of
the twelve lines of (N3), each of which misses at least five of them,
and for every $i$ the line $L$ meets $\PP(P_i)$ or $\PP(Q_i)$; this
contradicts (N3).

Suppose now that $\Sigma$ is normal and singular. If $\Sigma$ is a cone, all its
lines pass through the vertex, and $\Sigma$ contains no two skew lines.
Otherwise the singular points of $\Sigma$ are rational double points, there
are at most four of them, and the minimal resolution $\widetilde \Sigma$ is
a weak del Pezzo surface of degree three \cite{BW}, \cite[Section~9.2]{Do}. The six pairwise
skew lines $\PP(P_i)$ cannot all meet $\Sing \Sigma$. Meeting $\Sing V$ is
a closed condition on $\Lambda$; it does not hold for all lines, so,
by the choice of $H$, no line of $\Lambda_H$ meets $\Sing \Sigma$. Their strict
transforms are six disjoint $(-1)$-curves on $\widetilde \Sigma$, and
contracting them gives a smooth rational surface $Y$ with
$K_Y^2=3+6=9$, so $Y\cong\PP^2$. A $(-2)$-curve of $\widetilde \Sigma$ over
a singular point is disjoint from the six curves and survives in $Y$
with self-intersection $-2$, which is impossible on $\PP^2$.
\end{proof}

\subsection{The twenty-seven lines and the degree}
\begin{lemma}\label{lem:27}
For a general hyperplane $H$ the set $\Lambda_H$ consists of the $27$
lines of $\Sigma$, and $s\mapsto T_sS$ is birational from $S$ onto
$\Lambda$.
\end{lemma}

\begin{proof}
Let $\ell,\ell'$ be skew lines of $\Lambda_H$. Then $\ell=T_sS$ and
$\ell'=T_{s'}S$ with $(s,s')\in\delta^{-1}(H)\subset\mathcal U^\circ$, so
$x=s+(e-s')$ is a general point of $\Th$ with tangent hyperplane
$\ell\oplus\ell'=H$, a main sheet over $H$, and $x=s+t$ with $t=e-s'$
is one of its presentations. By (N3) applied to $x$, with $P_1=\ell$
and $Q_1=\ell'$, the set $\Lambda_H$ contains five pairwise skew lines
which are skew to $\ell$ and meet $\ell'$.

By Lemma~\ref{lem:Xsmooth}, the twelve lines of (N3) form a double six
on the smooth cubic surface $\Sigma$. Present $\Sigma$ as the blowing up of
$\PP^2$ in six points, with exceptional lines $E_1,\dots,E_6$, so that
this double six consists of the $E_i$ and the conics
$G_i=2h-\sum_{k\ne i}E_k$; this is possible since the Weyl group of
$E_6$ acts transitively on the double sixes. The lines skew to $E_1$
which meet $E_2$ are $G_1$ and $L_{2j}=h-E_2-E_j$, $3\le j\le6$. By the
first paragraph, with $\ell=E_1$ and $\ell'=E_2$, these five lines lie
in $\Lambda_H$, and by symmetry every $L_{ij}$ does. This gives all
$6+6+15=27$ lines.

Let $k$ be the degree of $s\mapsto T_sS$ onto $\Lambda$, and $d$ the
degree of the Gauss map. Each of the $27\cdot16$ ordered pairs of skew
lines of $\Sigma$ is $(T_sS,T_{s'}S)$ for $k^2$ pairs $(s,s')$, each giving a
main sheet over $H$ with a presentation; and each main sheet over $H$
has six presentations, by (N2). Hence $6d=27\cdot16\cdot k^2$, that is
$d=72k^2$. The Gauss map is given by a linear subsystem of
$|\cO_\Th(\Th)|$, so $d\le\Th^5=5!=120$, and $k=1$.
\end{proof}

\subsection{Smoothness}
\begin{lemma}\label{lem:noplane}
$V$ contains no plane.
\end{lemma}

\begin{proof}
Let $P_0\subset V$ be a plane. For a general $H$ the line
$P_0\cap\PP(H)$ is a line of $\Sigma$, hence lies in $\Lambda$ by
Lemma~\ref{lem:27}. These lines fill the dual plane of $P_0$, which is
irreducible of dimension two; so $\Lambda$ consists of the lines of
$P_0$, and their union is $P_0$, against Lemma~\ref{lem:Vunion}.
\end{proof}

\begin{lemma}\label{lem:Vsmooth}
$V$ is smooth.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:Xsmooth}, $\Sing V$ is finite. Let $p\in\Sing V$, and
choose coordinates $(x_0:x)$, $x=(x_1,\dots,x_4)$, with $p=(1:0)$; the
equation of $V$ is $x_0q(x)+r(x)$ with forms $q,r$ of degrees two and
three. If $q=0$, $V$ is a cone with vertex $p$ over a cubic surface,
which contains a line, and $V$ contains the plane spanned by $p$ and
that line, against Lemma~\ref{lem:noplane}. The forms $q,r$ are coprime
since $V$ is irreducible. Let $Z=\{q=r=0\}\subset\PP^3$, a connected
complete intersection curve of degree six and arithmetic genus four.
For $b\in Z$, the point $(\lambda:b)$ is singular on $V$ exactly when
$\lambda\,dq_b+dr_b=0$, and the whole line through $p$ and $b$ is
singular when $dq_b=dr_b=0$. As $\Sing V$ is finite, the first
happens only for finitely many $b$, and the second never.
Moreover $Z$ contains no line $L_0$, since otherwise $V$ contains the
plane of the points $(t:x)$, $x\in L_0$. If $\rank q\ge2$, $Z$ is
reduced: as a complete intersection it has no embedded points, and at a
general point $b$ of a multiple component $dq_b$ and $dr_b$ would be
dependent with $dq_b\ne0$, because the singular locus of $\{q=0\}$ is
empty, a point or a line, and a line is not contained in $Z$; this gives infinitely many
singular points $(\lambda:b)$.
A general line $\ell$ of $\Lambda$ does not pass through $p$, since a
general hyperplane contains lines of $\Lambda$. Projection from $p$
maps $\ell$ isomorphically onto a line $L\subset\PP^3$, and
$\ell=\{(l(x):x):x\in L\}$ for a linear form $l$ on $L$ with
$l\,q|_L+r|_L=0$. If $q|_L=0$, then $r|_L=0$ and $L\subset Z$, which is
impossible. So $q|_L$ cuts on $L$ a subscheme $Z_L$ of length two contained in
$Z$, and $l=-r|_L/q|_L$ is determined by $L$; the map $\ell\mapsto L$
is injective on an open subset of $\Lambda$.

Let $\rank q\ge2$. If $Z_L=2b$, then $q|_L$ and $r|_L$ vanish to order
two at $b$, that is $dq_b(v)=dr_b(v)=0$ for the direction $v$ of $L$.
At the smooth points of $Z$ this makes $L$ a tangent line; the
remaining points $b$ are finitely many, and through each of them the
condition leaves at most a pencil of lines. So these $L$ form a family
of dimension at most one, and for a general $\ell$ the scheme $Z_L$
consists of two distinct points $b_1,b_2$, with $L=b_1b_2$.
Hence $\ell\mapsto\{b_1,b_2\}$ is an injective rational map from
$\Lambda$ to the symmetric square of $Z_{\rm red}$, and its image, of
dimension two, is a component: $\Lambda$ is birational to
$C_i^{(2)}$ or to $C_i\times C_j$ for the normalizations $C_i,C_j$ of
components of $Z_{\rm red}$. Its irregularity is at most the sum of the
genera of these normalizations, and for the connected reduced curve $Z$
this sum is at most $p_a(Z)=4$.

Let $\rank q=1$, $q=l_0^2$ for a linear form $l_0$, and $P=\{l_0=0\}$. Then $r|_P\ne0$ and
$\Delta=\{r|_P=0\}$ is a plane cubic, irreducible since $Z$ contains no
line. For a general
$\ell$, the line $L$ meets $P$ in one point $b$, $Z_L=2b$, $b\in\Delta$
and $dr_b(v)=0$. Since $dq_b=0$ for every $b\in\Delta$, we have $dr_b\ne0$
everywhere on $\Delta$; otherwise the line through $p$ and $b$ would lie in
$\Sing V$. So
$L$ lies in the pencil of lines through $b$ in the plane $\ker dr_b$.
These pencils form a ruled surface over $\Delta$, into which $\Lambda$
injects; so $\Lambda$ is birational to it, and its irregularity is at
most the genus of the normalization of $\Delta$, at most one.

In all cases the irregularity of a desingularization of $\Lambda$ is at
most four. But $\Lambda$ is birational to $S$ by Lemma~\ref{lem:27},
and $S$ generates $A$, since $S-S=\Th-e$ does; so the Albanese variety
of a desingularization of $S$ maps onto $A$, and its irregularity is
at least five. This is a contradiction.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:surfaces}}
Statement (1) is (N1), and (2) is Lemmas~\ref{lem:Vunion}
and~\ref{lem:Vsmooth}. The lines of $\Lambda$ lie on $V$, and the Fano
surface $F=F(V)$ is irreducible of dimension two \cite{CG}; so
$\Lambda=F$, and (3) is Lemma~\ref{lem:27}. For (4), the Albanese
variety of $F$ is $J(V)$, and $F-F$ is a translate of the theta
divisor $\Th_V$ of $J(V)$ \cite{CG}, \cite{Bea}. The inverse of the
birational map of (3), followed by the inclusion $S\subset A$, is a
rational map from the smooth surface $F$ to $A$, hence a morphism, and
it induces a homomorphism $\phi\colon J(V)\to A$ with $\phi(F)=S$ up to
translation. It is surjective, since $S$ generates $A$, hence an
isogeny. The addition maps $F\times(-F)\to\Th_V$ and $S\times(-S)\to\Th$
both have degree six, by \cite[Proposition~11.1]{N2} applied to
$J(V)$ and to $A$, and $F\times F\to S\times S$ is birational; so
$\phi$ maps $\Th_V$ birationally onto a translate of $\Th$. As $\phi$
is \'etale and $\Th_V$ is not stable under any translation, the
pullback of that translate is the sum of the $n=\deg\phi$ distinct
translates of $\Th_V$ by $\ker\phi$, numerically $n\,\Th_V$. Then
$n\cdot5!=(\phi^*\Th)^5=n^5\cdot5!$, so $n=1$, and $\phi$ is an
isomorphism of principally polarized abelian varieties.
\qed

\section{Cubic threefolds}\label{sec:cubic}

\subsection{The Fano surface}\label{subsec:cubic}
Let $V\subset\PP^4$ be a smooth cubic threefold, $F$ its Fano surface
of lines, and $A=J(V)$. We use the following facts of Clemens and
Griffiths \cite{CG} and Beauville \cite{Bea}. The surface $F$ is smooth
and irreducible, and the Abel--Jacobi map embeds it in $A$; for a line
$\ell$ we write $s_\ell$ for its image. The difference $F-F$ is a
translate of $\Th$. Under an identification $\PP(W)=\PP^4$, the
translated tangent plane of $F$ at $s_\ell$ is the plane whose
projectivization is $\ell$. Finally $F-F$ has a single singular point,
the origin, a triple point whose projective tangent cone is $V$. We
work with the translate $F-F$ of $\Th$; this changes no differential.
The abelian variety $J(V)$ is not a Jacobian \cite{CG}.

For a general hyperplane $\PP(H)$ the cubic surface $V\cap\PP(H)$ is
smooth and contains $27$ lines. The pairs of a line of $V$ and a
hyperplane containing it form a $\PP^2$-bundle over $F$, generically
finite of degree $27$ over the space of hyperplanes. Hence the
monodromy permutes the $27$ lines transitively, and on a common
splitting model the maps $s_i$ of the lines are defined; $ds_i$ has
rank two, with image the plane $P_i$ of the line $\ell_i$.

\begin{lemma}\label{lem:skew}
Let $\ell_i$ and $\ell_j$ be skew lines of $V\cap\PP(H)$. Then
$s_i-s_j$ is a main sheet, with differential $ds_i-ds_j$ of image $H$.
If also $\ell_k$ is skew to $\ell_i$, the sheets $s_i-s_j$ and
$s_i-s_k$ are not opposite.
\end{lemma}

\begin{proof}
The planes $P_i$ and $P_j$ are complementary in $H$, since the lines
are disjoint and span $\PP(H)$. By Lemma~\ref{lem:descent}(3) the kernels
of $ds_i$ and $ds_j$ are the annihilators of $P_i$ and $P_j$, so
$ds_i-ds_j$ has rank four and image $H$. The point $s_i-s_j\ne0$ is
therefore a smooth point of $F-F$ whose tangent hyperplane is $H$, and
$s_i-s_j$ is an inverse branch of the Gauss map. For the last statement
put $M=ds_i$ and $D=M-ds_j$. Then $MD^{-1}$ is the projection of $H$
onto $P_i$ along $P_j$, of trace two. If $ds_i-ds_k=-D$, the same
computation with $ds_k$ would give trace two for $-MD^{-1}$.
\end{proof}

\subsection{A signed projection of rank two}
\begin{proposition}\label{prop:cubicpasses}
On $J(V)$ there is a signed projection of rank two with $m=6$ and
$L_\eps=6\,ds_{E_1}$ for a line $E_1$ of $V\cap\PP(H)$. In particular
$\mathcal G_{2,6}$ contains a dense subset of $F$.
\end{proposition}

\begin{proof}
The four lines below and the identity in the Picard group are those of
\cite[Section~17]{N2}; what is new here is their reading as a signed
projection. Write the cubic surface as the blowing up of $\PP^2$ in six
points, with exceptional lines $E_1,\dots,E_6$, the class $h$ of a line
of $\PP^2$, and the lines $L_{ij}=h-E_i-E_j$. The four lines
\[
E_2,\quad L_{23},\quad L_{24},\quad L_{56}
\]
are skew to $E_1$, and in the Picard group of the cubic surface
\[
4E_1-E_2-L_{23}-L_{24}-L_{56}=3E_1-\Bigl(3h-\sum_{i=1}^6E_i\Bigr).
\]
The class in parentheses is a hyperplane section of the cubic surface,
that is, the intersection of $V$ with a plane; its Abel--Jacobi image
does not depend on the plane. Differentiating, the four main
differentials $D_j=d(s_{E_1}-s_j)$, $j\in\{E_2,L_{23},L_{24},L_{56}\}$,
satisfy
\begin{equation}\label{eq:foursheets}
\textstyle\sum_jD_j=3\,ds_{E_1}.
\end{equation}
By Lemma~\ref{lem:skew} the four sheets are distinct and no two of them
are opposite. Let $\eps$ give the sign $+1$ to these four sheets, $-1$
to their opposites, and $+1$ to all other sheets. Opposite sheets have
opposite differentials, so all other pairs cancel and
$L_\eps=2\sum_jD_j=6\,ds_{E_1}$. With $x=s_{E_1}-s_{E_2}$,
\[
6D_x-L_\eps=-6\,ds_{E_2},
\]
of rank two. As $E_1$ runs through the lines of $V$, the planes
$\im L_\eps=P_{E_1}$ are dense in $F$.
\end{proof}

\begin{remark}\label{rem:invariant24}
For a line $\ell_i$ of $V\cap\PP(H)$, give the sign $-1$ to the sixteen
sheets $s_j-s_i$ with $\ell_j$ skew to $\ell_i$, and $+1$ to all other
sheets. The sixteen lines skew to $E_1$ have classes adding up to
$4(H_V+E_1)$, where $H_V$ is the hyperplane class, and as above
$L_\eps=24\,ds_i$; with $x=s_i-s_j$ this is a signed projection with
$m=24$. This sign vector depends only on $\ell_i$. Along the
hyperplanes containing $\ell_i$ the line is fixed and its sixteen skew
lines are permuted, so these signs are invariant under continuation
along these hyperplanes.
\end{remark}

\subsection{Rank two}
\begin{theorem}\label{thm:planes}
Let $g=5$.
\begin{enumerate}
\item $\rho=2$ if and only if $(A,\Th)$ is the intermediate Jacobian
of a smooth cubic threefold $V$. In that case
$\mathcal G_2=\mathcal G_{2,6}=F$ under the identification of
Section~\ref{subsec:cubic}.
\item There is a signed projection of rank two with a multiplier
$m\equiv2\pmod4$ if and only if $(A,\Th)$ is the intermediate Jacobian
of a smooth cubic threefold.
\end{enumerate}
\end{theorem}

\begin{proof}[Proof of {\rm(1)}]
On $J(V)$ there is no signed projection of rank one, by
Theorem~\ref{thm:rankone}, since $J(V)$ is not a Jacobian; and there is
one of rank two by Proposition~\ref{prop:cubicpasses}. So $\rho=2$.
Conversely, if $\rho=2$, Lemma~\ref{lem:split} gives $\Th=S+T$ with
surfaces $S,T$. A Jacobian has $\rho=1$, so there is no curve summand
(Theorem~\ref{thm:summand}), and Theorem~\ref{thm:surfaces} gives
$(A,\Th)\cong J(V)$.

On $J(V)$ let $(\eps,x,m)$ be any signed projection of rank two, and
$\Th=S+T$ as in Lemma~\ref{lem:split}. There is no curve summand, by
Theorem~\ref{thm:summand}, so Theorem~\ref{thm:surfaces} gives a point
$e$ whose projectivized tangent cone is a smooth cubic threefold
containing the lines $\PP(T_sS)$. The only singular point of $F-F$ is
the origin, with tangent cone $V$ (Section~\ref{subsec:cubic}); so
$\PP(\im L_\eps)$ is a line of $V$, and $\mathcal G_2\subset F$. With
Proposition~\ref{prop:cubicpasses} and irreducibility of $F$ this gives
$\mathcal G_{2,6}=\mathcal G_2=F$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:planes}{\rm(2)}]
On $J(V)$, Proposition~\ref{prop:cubicpasses} gives $m=6$. Conversely,
let $(\eps,x,m)$ be a signed projection of rank two with
$m\equiv2\pmod4$. By Corollary~\ref{cor:mod4}, $(A,\Th)$ is not a
Jacobian. Lemma~\ref{lem:split} gives $\Th=S+T$ with
surfaces. There is no curve summand, since $(A,\Th)$ is not a Jacobian
(Theorem~\ref{thm:summand}), so Theorem~\ref{thm:surfaces} gives
$(A,\Th)\cong J(V)$.
\end{proof}

The qualification on $m$ is necessary (Remark~\ref{rem:m4}).

\begin{corollary}[Four sheets {\cite[Theorem~10.1]{N2}}]\label{cor:four}
Let $g=5$ and let $x$ be a main sheet. Then $(A,\Th)$ is the
intermediate Jacobian of a smooth cubic threefold if and only if there
are main sheets $x_1,x_2,x_3$ such that $x,x_1,x_2,x_3$ are distinct, no
two of them are opposite, and
\[
B=D_x+D_{x_1}+D_{x_2}+D_{x_3},\qquad\rank B=\rank(3D_x-B)=2 .
\]
In this case the closure of the planes $\im B$ is $F$.
\end{corollary}

\begin{proof}
On $J(V)$ take the four sheets of Proposition~\ref{prop:cubicpasses},
with $x=s_{E_1}-s_{E_2}$; by \eqref{eq:foursheets}, $B=3\,ds_{E_1}$ and
$3D_x-B=-3\,ds_{E_2}$. By transitivity of the monodromy on the main
sheets, $x$ may be prescribed. Conversely, give the opposites of the
four sheets the sign $-1$ and all other sheets the sign $+1$. The sum of
all main differentials vanishes, the sheets coming in opposite pairs,
so $L_\eps=2B$ and $6D_x-L_\eps=2(3D_x-B)$. This is a signed projection
of rank two with $m=6$, and Theorem~\ref{thm:planes}(2) applies. The
last statement follows from Theorem~\ref{thm:planes}(1) and
Proposition~\ref{prop:cubicpasses}.
\end{proof}

In \cite{N2} this criterion is proved directly, for $g\ge5$; here it
appears as the special case of Theorem~\ref{thm:planes}(2) in which the
signs are $-1$ on the opposites of four sheets.

\begin{remark}\label{rem:m4}
Without the least rank or the condition on $m$, rank two does not
separate. On a hyperelliptic Jacobian of genus five give the sign $-1$
only to the sheets $(-1,-1,1,1)$ and $(-1,-1,-1,-1)$; then
$L_\eps=4(M_1+M_2)$, and the sheet $(1,1,1,1)$ gives a signed
projection with $m=4$. On a nonhyperelliptic Jacobian give the sign $-1$
only to the complements of $\{1,2,3,4\}$, $\{1,2,5,6\}$ and
$\{1,2,7,8\}$; then again $L_\eps=4(M_1+M_2)$, and the sheet
$\{1,2,3,4\}$ gives one with $m=4$.
\end{remark}

\section{Coherent signs and curvature}\label{sec:coherent}

The direction criterion tests one direction against all sheets; a
signed projection tests a signed sum against one sheet. Here both are
seen as instances of one condition, and the second condition of
\ref{eq:UA} is identified with a property of the second fundamental
form of $\Th$.

\subsection{Curvature}
For a main sheet $\zeta$ the map $D_\zeta^{-1}=d\gamma_\zeta\colon H\to H^*$
is the differential of the Gauss map at the point $\zeta$ of $\Th$, that
is, the second fundamental form $\mathrm{II}_\zeta$ of $\Th$ at $\zeta$,
normalized by the lift of $\xi$. So the second condition of
\ref{eq:UA} says $\mathrm{II}_\zeta(u,h)=\eps_\zeta$ for all main sheets
over $[\xi]$. On a Jacobian a multiple of $u$ serves as $h$
(Section~\ref{sec:jacobians}), and the signs are then those of the
normal curvatures $\mathrm{II}_\zeta(u,u)$.

\begin{proposition}\label{prop:curvature}
Let $\cE_{\mathrm{II}}$ be the set of $[u]\in\PP(W)$ with $U_u\ne\varnothing$
for which there is a nowhere vanishing function $c$ of the lift of
$[\xi]\in U_u$, homogeneous of the same degree as $\mathrm{II}_\zeta$ and
invariant under continuation, such that at a general $[\xi]\in U_u$
\begin{enumerate}
\item $\mathrm{II}_\zeta(u,u)=\pm c$ for every main sheet $\zeta$ over $[\xi]$, and
\item $\sum_\zeta\mathrm{II}_\zeta(u,u)\,D_\zeta\ne0$.
\end{enumerate}
Then $\cE_{\mathrm{II}}\subset\cE$. So $\cE_{\mathrm{II}}$ is infinite only
on a Jacobian, and there its closure is the canonical image.
\end{proposition}

\begin{proof}
Put $\eps_\zeta=\mathrm{II}_\zeta(u,u)/c$. These signs are invariant
under continuation, since $c$ is and $\zeta\mapsto\mathrm{II}_\zeta(u,u)$ is
continuous on the \'etale cover. Condition~\ref{eq:UA} holds with
$h=u/c$, and $L_\eps=c^{-1}\sum_\zeta\mathrm{II}_\zeta(u,u)D_\zeta\ne0$. So
$\cE_{\mathrm{II}}\subset\cE$, and an infinite $\cE_{\mathrm{II}}$ gives a
Jacobian. Conversely, on a Jacobian, at a general point of the
canonical image, Section~\ref{sec:jacobians} gives
$\mathrm{II}_\zeta(u,u)=\tr(D_\zeta^{-1}M_i)/c_i=\eps_\zeta/c_i$, where
$M_i=c_iuu^t$, and $\sum_\zeta\mathrm{II}_\zeta(u,u)D_\zeta=L_\eps/c_i\ne0$; so
the general point of the canonical image lies in
$\cE_{\mathrm{II}}$, and its closure is the canonical image since that
of $\cE$ is.
\end{proof}

Thus the principle can be stated without signs: a direction $[u]$
belongs to $\cE_{\mathrm{II}}$ when the normal curvatures of $\Th$ in the
direction $u$, at the points where the tangent hyperplane is a given
general hyperplane through $u$, agree up to sign, and the curvature
weighted sum of the differentials of the sheets does not vanish.

The condition has a meaning on the conormal variety. Recall that
$\cN\subset A\times\PP(W^*)$ is the closure of the graph of $\gamma$, the
support of the component of the characteristic cycle of $\Th$ with
dominant Gauss map, with the involution $\iota(\zeta,[\xi])=(-\zeta,[\xi])$.
For $[u]\in\PP(W)$ let $\cN_u$ be the part of $\cN$ over $U_u$, and
$\varphi_u(\zeta)=\mathrm{II}_\zeta(u,u)$, a function on $\cN_u$ with
$\varphi_u\circ\iota=-\varphi_u$.

\begin{proposition}\label{prop:split}
Condition (1) of Proposition~\ref{prop:curvature} holds if and only if
$\varphi_u^2$ is the pullback of a nowhere vanishing function on $U_u$
whose square root
is invariant under continuation. Then $\cN_u=\cN_u^+\sqcup\iota\cN_u^+$
with $\cN_u^+=\{\varphi_u=c\}$, a union of components; in
particular $\cN_u$ is reducible. More generally, for every
$[u]\in\cE$ the invariant signs split $\cN_u$ into two unions of
components exchanged by $\iota$. On a Jacobian, for $[u]$ the image of a
point $p$ of the curve, $\cN_u^+$ is the set of main sheets whose
half of the canonical divisor contains $p$.
\end{proposition}

\begin{proof}
The first two statements are a restatement, as $\varphi_u$ is continuous
on the \'etale cover and takes the values $\pm c$. For $[u]\in\cE$ the
signs are invariant under continuation in $U_u$, so $\{\eps=1\}$ and
$\{\eps=-1\}$ are unions of components of $\cN_u$; they are
exchanged by $\iota$, because $D_{-\zeta}=-D_\zeta$ and the second
condition of \ref{eq:UA} give $\eps_{-\zeta}=-\eps_\zeta$. The last
statement is Section~\ref{sec:jacobians}.
\end{proof}

So a direction of $\cE$ is one over whose hyperplanes the conormal
variety breaks into two halves exchanged by $-1$, the analogue of
deciding whether a half of a canonical divisor contains a given point;
the remaining conditions fix how the differentials of the two halves
compare.

\subsection{Splitting without the linear system}\label{subsec:untwisted}
The variety $\cN$ is irreducible of dimension $g-1\ge3$ and generically
finite over $\PP(W^*)$. By Bertini's theorem its part $\cN_u$ over the
hyperplanes through a general $[u]$ is irreducible, so the splitting of
Proposition~\ref{prop:split} is an exceptional event. For
nonhyperelliptic Jacobians it suffices by itself.

Let $Y\subset\PP(W)$ be an integral curve with normalization $B$ and
induced map $u\colon B\to\PP(W)$, such that $U_{u(b)}\ne\varnothing$ for
general $b\in B$. Let $I_B=\{(b,[\xi]):\ \xi(u(b))=0\}\subset
B\times\PP(W^*)$ be the incidence and $I_B^\circ=I_B\cap(B\times U)$.
Over $I_B^\circ$ the pullback $\cN_{I}$ of $\cN$ is a finite \'etale
cover with the involution $\iota$. Say that $Y$ \emph{splits $\cN$
without twist} if $\cN_I=\cN_I^+\sqcup\iota\cN_I^+$ for an open and
closed subset $\cN_I^+$, and the morphism
$\sum_{\zeta\in\cN_I^+}\zeta-\sum_{\zeta\in\iota\cN_I^+}\zeta$ from
$I_B^\circ$ to $A$, a difference of traces of the cover, is not
constant. Say that $Y$ splits $\cN$ \emph{with a twist} if no such
splitting exists over $I_B^\circ$ but one exists after the base change
by a connected double cover $B'\to B$ whose involution exchanges the
two halves.

\begin{theorem}\label{thm:untwisted}
If a curve $Y\subset\PP(W)$ splits $\cN$ without twist, then
$(A,\Th)$ is the Jacobian of a nonhyperelliptic curve and $Y$ is its
canonical image. Conversely, on the Jacobian of a nonhyperelliptic
curve the canonical image splits $\cN$ without twist, and on a
hyperelliptic Jacobian the canonical image splits $\cN$ with a twist.
\end{theorem}

\begin{proof}
Give the sheets of $\cN_I^+$ the sign $+1$ and those of $\iota\cN_I^+$
the sign $-1$; then $\eps_{-\zeta}=-\eps_\zeta$. The signed sum is a
morphism $I_B^\circ\to A$. Its restriction to a fibre of $I_B^\circ\to B$,
an open subset of the projective space of hyperplanes through $u(b)$,
is constant, so it comes from a morphism $S\colon B\to A$, as in
Section~\ref{sec:curve} with $T=B$. Since $I_B\to B$ is smooth and
$I_B\to\PP(W^*)$ is generically \'etale, $L_\eps\ne0$ exactly when $S$
is not constant, and then \eqref{eq:dS} holds by the argument given
there. The monodromy group $K$ of $T\to B$ is trivial, every block of
Section~\ref{sec:rep} consists of one lift, and the block sums are the
nonzero differentials $dS$. So the case of Section~\ref{subsec:blocks}
applies. It uses Lemma~\ref{lem:irreducible},
Section~\ref{subsec:monodromy}, Lemma~\ref{lem:descent} and the symmetry
of $\Th$, but not the second condition of \ref{eq:UA}, which enters
Part~\ref{part:principle} only through \eqref{eq:U1}, in
Proposition~\ref{prop:mN} and Section~\ref{subsec:zero}. It gives
$D_\zeta=\kappa\sum_{i\in I}db_i$ with each $N$-subset $I$ of the
$2N$ points of a hyperplane section occurring once, and shows that $B$
has genus $g$ and that $u$ is the canonical map of $B$, birational onto
$Y$. Hence $\deg Y=2N=2g-2$ and $B$ is not hyperelliptic.
Section~\ref{sec:integration}, in the case of nonzero block sums, shows
that $(A,\Th)$ is the Jacobian of $B$.

Conversely, let $(A,\Th)$ be the Jacobian of a nonhyperelliptic curve
$C$, with the sheets labelled as in Section~\ref{sec:jacobians}. Here
$B=C$. Over a point $(p,H)$ of $I_B^\circ$ the $2N$ points of $H\cdot C$
are distinct and $p$ is one of them; let $\cN_I^+$ consist of the
sheets whose half of $H\cdot C$ contains $p$. It is open and closed,
and $\iota$ exchanges a half with its complement. By
Section~\ref{sec:jacobians} the signed sum is
$2\binom{2N-2}{N-1}$ times the Abel image of $p$, up to translation,
so it is not constant.

Let $(A,\Th)$ be the Jacobian of a hyperelliptic curve $C$ with double
cover $\pi\colon C\to\PP^1$. Then $Y$ is the rational normal curve,
$B=\PP^1$, and a main sheet over $(b,H)$ is a choice of one of the two
points of $C$ over each of the $N$ points of $H\cap Y$. After the base
change by $\pi$, the sheets containing the chosen point $p$ over $b$
form a splitting as above, and the involution of $C$ exchanges $p$
with its conjugate point and hence the two halves. Over $I_B^\circ$ itself
there is no splitting, because the monodromy of $\cN_I$ is transitive:
a loop of $b$ around a branch value of $\pi$ changes the choice at the
marked point, and, by the argument of Lemma~\ref{lem:doublecover}(2),
loops of the hyperplane change the choice at any other single point.
\end{proof}

The proof gives more. In Part~\ref{part:principle} the second condition
of \ref{eq:UA} serves only to exclude zero block sums, and any choice
of signs over a finite cover $T\to B$ with nonconstant signed sum and
nonzero block sums yields a nonhyperelliptic Jacobian. A splitting
which exists only after a double cover exchanging the halves has zero
block sums; this is the hyperelliptic case, where the second condition
is used, and it is used as well for splittings found only after larger
covers.

\subsection{Coherence}
\begin{definition}\label{def:coherent}
Let $\eps$ be a sign vector and $m$ a positive integer. The pair
$(\eps,m)$ is \emph{coherent of rank $r$ at} a main sheet $\zeta$ if
$\eps_\zeta L_\eps(mD_\zeta)^{-1}$ is an idempotent of rank $r$. Let
$\Omega_r(\eps,m)$ be the set of main sheets at which it is coherent of
rank $r$, at a general point of $X$.
\end{definition}

\begin{lemma}\label{lem:coherent}
\begin{enumerate}
\item For $r\le N/2$, $(\eps,m)$ is coherent of rank $r$ at $x$ if and only if
$(\eps_x\eps,x,m)$ is a signed projection of rank $r$.
\item $\Omega_1(\eps,m)$ consists of all main sheets if and only if
$L_\eps=\mu\,uu^t$ for some $u\in H$ and $\mu\ne0$, and
$\mathrm{II}_\zeta(u,u)=(m/\mu)\,\eps_\zeta$ for every main sheet $\zeta$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $L_{\eps_x\eps}=\eps_xL_\eps$; apply Lemma~\ref{lem:projection}.
(2) Coherence of rank one at some sheet forces $\rank L_\eps=1$, so
$L_\eps=\mu\,uu^t$ by symmetry. Then
$E_\zeta=\eps_\zeta L_\eps(mD_\zeta)^{-1}=(\eps_\zeta\mu/m)\,u\,(D_\zeta^{-1}u)^t$,
and $E_\zeta^2=(\eps_\zeta\mu/m)\,\mathrm{II}_\zeta(u,u)\,E_\zeta$. So $E_\zeta$
is an idempotent exactly when $\mathrm{II}_\zeta(u,u)=(m/\mu)\eps_\zeta$.
\end{proof}

So coherence of rank one at all sheets is condition (1) of
Proposition~\ref{prop:curvature} at one fibre, with $u$ the image of
$L_\eps$, while a signed projection is coherence at one sheet. The two
conditions on all sheets are not the same. Condition \ref{eq:UA} allows
any vector $h$, and coherence of rank one at all sheets is the case
$h\in\C u$; only after the identification with a Jacobian
(Section~\ref{sec:jacobians}) does it follow that $h$ can be taken in
$\C u$. Proposition~\ref{prop:curvature} gives one inclusion, and the
principle is common to the two tests in this sense. In
Part~\ref{part:principle} the rank of $L_\eps$ is not assumed but
derived, by \eqref{eq:dS}.

\begin{theorem}\label{thm:coherent}
\begin{enumerate}
\item $(A,\Th)$ is a Jacobian if and only if there is $(\eps,m)$ with
$\Omega_1(\eps,m)$ equal to the set of all main sheets, if and only if
there is $(\eps,m)$ with $\Omega_1(\eps,m)\ne\varnothing$.
\item Let $(A,\Th)$ be the Jacobian of a curve $C$, let
$1\le r\le N/2$, let $(\eps,m)$ be coherent of rank $r$ at some sheet
$x$, and let $R$ be the set of positions given by
Theorem~\ref{thm:secant}(1) for $(\eps_x\eps,x,m)$. In the
nonhyperelliptic case
\[
\Omega_r(\eps,m)\subset\{I:\ R\subset I\ \text{or}\ R\cap I=\varnothing\},
\]
and in the hyperelliptic case $\Omega_r(\eps,m)$ is contained in the
set of sheets $e$ with $e|_R=\pm e^x|_R$, where $e^x$ is the sign
vector of $x$. Equality holds for the sign vectors of
Theorem~\ref{thm:secant}(2). These sets are all main sheets if and only
if $r=1$; in rank one the sign vectors with $\Omega_1$ equal to all
main sheets are exactly the membership signs of
Section~\ref{sec:jacobians} and their negatives.
\item On $J(V)$ let $(\eps,m)$ be coherent of rank two at some sheet.
Then $L_\eps=\pm m\,ds_i$ for a line $\ell_i$ of $V\cap\PP(H)$, and
$\Omega_2(\eps,m)$ is contained in the set of the $32$ sheets
$s_i-s_j$ and $s_j-s_i$, for the sixteen lines $\ell_j$ skew to $\ell_i$;
equality holds for the sign vector of Remark~\ref{rem:invariant24}. In
particular $\Omega_2(\eps,m)$ contains at most $32$ of the $72$ main
sheets.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) If $\Omega_1(\eps,m)\ne\varnothing$, Lemma~\ref{lem:coherent}(1)
gives $\rho=1$, and $(A,\Th)$ is a Jacobian by
Theorem~\ref{thm:rankone}. On a Jacobian take the membership signs of
Section~\ref{sec:jacobians} for a point $i$ and $m$ with $L_\eps=mM_i$.
Then $\eps_\zeta L_\eps(mD_\zeta)^{-1}=\eps_\zeta M_iD_\zeta^{-1}$ has rank
one and trace $\eps_\zeta\tr(D_\zeta^{-1}M_i)=\eps_\zeta^2=1$, so it is an
idempotent, at every sheet.

(2) Nonhyperelliptic case. By Theorem~\ref{thm:secant}(1),
$L_\eps=\pm m\sum_{i\in R}M_i$. If $I\in\Omega_r(\eps,m)$, the same
theorem applied to the signed projection $(\eps_I\eps,I,m)$ gives a set
$R'$ with $R'\subset I$ or $R'\cap I=\varnothing$ and
$\sum_{i\in R}M_i=\pm\sum_{j\in R'}M_j$. The only linear relation with
constant coefficients among the $M_i$ is $\sum_iM_i=0$, by
Lemma~\ref{lem:sparse} with $r=1$ and the remark after it (a relation
$\beta M_j=0$ forces $\beta=0$); so
$\mathbf 1_R\mp\mathbf 1_{R'}$ is constant, and since $r\le N/2<N$ this
forces $R'=R$. For the sign vector of Theorem~\ref{thm:secant}(2), at a
sheet $I\supset R$ one has $\eps_I=1$ and
$L_\eps(mD_I)^{-1}=\sum_{i\in R}M_iD_I^{-1}$, the projection onto the span
of the $u_i$, $i\in R$, along that of the $u_j$, $j\in I\setminus R$;
at a sheet $I$ disjoint from $R$ one has $\eps_I=-1$ and $D_I=-D_{I^c}$
with $R\subset I^c$, and the same computation applies.

Hyperelliptic case. Since $\Omega_r(-\eps,m)=\Omega_r(\eps,m)$ we may
take $\eps_x=1$. By Theorem~\ref{thm:secant}(1),
$L_\eps=m\sum_{i\in R}e^x_iM_i$, the images of the $M_i$ form a basis,
and $L_\eps(mD_e)^{-1}=\sum_{i\in R}e^x_ie_i\,\mathrm{pr}_i$ with $\mathrm{pr}_i$
the projections onto the basis lines. So $\eps_eL_\eps(mD_e)^{-1}$ is an
idempotent exactly when $\eps_ee^x_ie_i=1$ for all $i\in R$; this gives
the inclusion, and equality for the sign vector of
Theorem~\ref{thm:secant}(2).

For $r\ge2$ there are sheets meeting $R$ without containing it, and
sheets $e$ with $e|_R\ne\pm e^x|_R$; for $r=1$ every sheet contains the
point or not. In rank one, $\Omega_1$ equal to all sheets forces
$\eps_I=\pm1$ according as $I$ contains the point or not, for one
global sign; these are the membership signs.

(3) Let $x\in\Omega_2(\eps,m)$, and let $\Th=S+T$, $s$ and $t$ be as in
Lemma~\ref{lem:split} for the signed projection $(\eps_x\eps,x,m)$. On
$J(V)$ the only decomposition of $\Th$ into two positive-dimensional
summands is $F+(-F)$, up to translation \cite[Theorem~1.2]{Kra}. A point of
$\pm F$ is determined by its tangent plane, which is the plane of the
corresponding line (Section~\ref{subsec:cubic}). The tangent plane of
$S$ at $s$ is $\im L_\eps\subset H$, so $s=\pm s_i+c$ for the line
$\ell_i$ of $V\cap\PP(H)$ with this plane, and $L_\eps=\pm m\,ds_i$. In
the same way $t=x-s$ is $\mp s_k+c'$ for a line $\ell_k$ of $V\cap\PP(H)$,
whose plane is $\im dt$. Since $H=\im ds+\im dt=P_i\oplus P_k$, the line
$\ell_k$ is skew to $\ell_i$; hence $\pm(s_i-s_k)$ is a main sheet, and
$x=\pm(s_i-s_k)$ up to a constant, which vanishes since both are main
sheets. Conversely, for the sign vector of
Remark~\ref{rem:invariant24}, $m=24$ and $L_\eps=24\,ds_i$; at $x=s_i-s_j$
one has $\eps_x=1$ and $L_\eps(24D_x)^{-1}=ds_i(ds_i-ds_j)^{-1}$, the
projection of $H$ onto $P_i$ along $P_j$, as in the proof of
Lemma~\ref{lem:skew}; at $x=s_j-s_i$ one has $\eps_x=-1$ and $D_x$ changes
sign. The $32$ sheets are distinct: if $s_i-s_j=s_k-s_i$, put
$D=ds_i-ds_j=ds_k-ds_i$ and $E=ds_i\,D^{-1}$, the projection onto $P_i$;
then $ds_k\,D^{-1}=1+E$ has rank four, while $ds_k$ has rank two.
\end{proof}

In the nonhyperelliptic case the fraction of coherent sheets is at most
$2\binom{2N-r}{N-r}/\binom{2N}{N}$, with equality for the sign vectors of
Theorem~\ref{thm:secant}(2); it is one exactly for $r=1$.
A signed sum of rank one, the
differential of a moving point of the canonical curve, is seen
coherently by every sheet, and the condition on all sheets of
Part~\ref{part:principle} detects it. A signed sum of higher rank is
seen on a Jacobian by a proper subset of the sheets only, the sheets
compatible with its secant plane; on $J(V)$ a signed sum of rank two is
seen by at most the $32$ of the $72$ sheets which have a presentation
through its line, the fraction $4/9$. Such a sum cannot be detected by a
condition on all sheets, and Part~\ref{part:planes} tests it one sheet
at a time. The two tests are the two extremes, $\Omega$ equal to all
sheets and $\Omega\ne\varnothing$, of one condition.

\section{Questions}\label{sec:questions}

The direction criterion separates the construction of a moving family
from the reconstruction of the curve. For curves in $A$, for the
Tannaka group and for the graph, the removal of a summand of rank one
determines the signs. The quartic criterion enters through a curve in
$A$ when the theta divisor is not too singular, and through base points
otherwise. By Corollary~\ref{cor:vertex}, on a nonhyperelliptic
Jacobian of genus four with a vanishing theta-null the vertex of the
tangent cone is an isolated point of $B_4$, outside its moving part. So
the conclusions concern the existence of a moving family of
directions, not individual points of $B_4$.

\begin{question}
Can signs satisfying \ref{eq:UA} be read off directly from the quadrics
attached to a curve of base points of $\G$ \cite[Section~2]{GS},
without the curve summand of Section~\ref{sec:basecurve}?
\end{question}

\begin{question}
Can a single trisecant be brought to $\cE$ without the formal wave
function of \cite{Kr} in the remaining case of
Theorem~\ref{thm:debarre}, where the differences of the three points
generate a proper algebraic subgroup $B$ and a subvariety of
codimension two has all its $B$-translates in one translate of $\Th$?
\end{question}

\begin{question}
What is $\rho$ for other principally polarized abelian varieties? Is
$\rho\in\{1,2,\infty\}$, with $\rho=2$ only for intermediate Jacobians
of cubic threefolds? For $g=6$ the case $\rho=2$, with a surface and a
threefold as summands, is not excluded by our results. The first
dimension in which $\rho=3$ is possible is $g=7$, where
$\Th=S+T$ with threefolds and the addition map has degree
$\binom63=20=\dim\bigwedge^3\C^6$, as six presentations matched
$\dim\bigwedge^2\C^4$ in rank two; the pairing on $\bigwedge^3$ is
alternating instead of symmetric.
\end{question}

\begin{question}
Can the bound \cite[Theorem~3]{CM} in Theorem~\ref{thm:surfaces} be
avoided?
\end{question}

\begin{question}
By Theorem~\ref{thm:untwisted}, a curve of directions which splits the
conormal variety without twist characterizes nonhyperelliptic
Jacobians. Does a curve which splits it with a twist characterize
hyperelliptic Jacobians, without the second condition of \ref{eq:UA}?
On $J(V)$, is there a direction for which $\cN_u$ splits?
\end{question}

\end{document}